\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[margin=28mm,headheight=15pt]{geometry}
\usepackage{booktabs,array,longtable,enumitem,xcolor,fancyhdr}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Eo}{E^{\circ}}

\newcommand{\kk}{\mathfrak k}
\newcommand{\D}{\mathbb D}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\av}{\operatorname{av}}
\newcommand{\var}{\mathrm{var}}
\newcommand{\crad}{\operatorname{crad}}

\setlist{itemsep=3pt,topsep=5pt,leftmargin=22pt}
\allowdisplaybreaks[2]
\hypersetup{pdfauthor={Alberto Gandolfi},pdftitle={Towards a conformal field theory of critical percolation. III. Quantitative mixed fusion and subleading fields},pdfsubject={Complete connectivity records, scalar fusion, and logarithmic collision limits}}
\begin{document}
\hypersetup{pageanchor=false}
\begin{titlepage}
\centering
\vspace*{10mm}
{\Large Towards a conformal field theory\par of critical percolation. III.\par}
\vspace{4mm}
{\LARGE\bfseries Quantitative mixed fusion\par}
\vspace{2mm}
{\LARGE\bfseries and subleading fields\par}
\vspace{8mm}
{\large Alberto Gandolfi\textsuperscript{1,2}\par}
\vspace{5mm}
\begin{minipage}{0.96\textwidth}
\centering\small
\textsuperscript{1}Division of Science, New York University Abu Dhabi,\\
PO Box 129188, Abu Dhabi, United Arab Emirates.\par
\vspace{3mm}
\textsuperscript{2}NYUAD Center for Interdisciplinary Data Science \& AI (CIDSAI),\\
NYUAD Research Institute, New York University Abu Dhabi,\\
PO Box 129188, Abu Dhabi, UAE.\par
\vspace{3mm}
Email: \href{mailto:ag189@nyu.edu}{ag189@nyu.edu}\par
\end{minipage}\par
\vspace{6mm}
{December 19, 2026\par}\vspace{5mm}
\begin{minipage}{0.93\textwidth}
\begin{abstract}
We continue the construction of the conformal field theory of critical site percolation on the triangular lattice. In Paper~II we obtained a scalar field of dimension $5/4$ by studying how closing a small disk affects the probability of a connection. Here we show how the same field arises from the product of two density fields.

We first take the scaling limit at fixed separation and then let the two points approach each other. Summing over the scales at which the two marked sites first become connected, we obtain a logarithmic term in the centered and rescaled product of the two densities. Its coefficient is a strictly positive multiple of the scalar field. Subtracting this term, we construct a logarithmic partner of the scalar field and derive the conformal Ward identities for their joint correlations.

We then consider the microscopic energy field introduced by Camia and Feng, for which the distance between the two sites is twice the lattice mesh. We prove that its correlations converge to those of a strictly positive multiple of the scalar field, settling a question left open in Paper~II.

Finally, we study the fusion of the density field with the scalar field and with its logarithmic partner. In both cases we determine the coefficient of the field of dimension $77/48$ constructed in Paper~II. The error bounds apply to any event determined by which sites on a surrounding circle are connected inside it.
\par\smallskip
{\bf Status of this version.} This is a preliminary preprint. The detailed verification of the mathematical arguments and their dependencies is ongoing and is not yet complete. The manuscript is being made public to make the arguments available for scrutiny and discussion while this verification continues. Its mathematical claims should therefore be regarded as provisional.
\end{abstract}
\end{minipage}
\vfill
\end{titlepage}
\hypersetup{pageanchor=true}
\pagenumbering{roman}
\begingroup
\small
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\clearpage
\pagenumbering{arabic}

\section{Introduction}\label{sec:introduction}

In Paper~II~\cite{PaperII} we constructed a scalar field $\Eo$ of dimension $5/4$ by studying how the probability of an open connection between two distant sites $u$ and $v$ changes when all sites in a small disk centered at $z$ are closed. Here we show that the same field can be obtained by marking two further sites near $z$ and studying their connections with each other and with $u$ and $v$.

Recall that Camia~\cite{Camia} introduced the density field $\Phi$ of critical percolation by assigning to each open cluster an independent random sign, equally likely to be $+1$ or $-1$. Closed sites are assigned the value zero. Thus the expectation of the product of the signs at two sites is the probability that they are connected. For four sites, the same average gives the probability that all four belong to one open cluster or that they belong in pairs to two distinct open clusters.

Denote by $z_-$ and $z_+$ the two points near $z$, with midpoint $z$ and separation $r$. We consider two ways of letting $r$ and the lattice mesh $a$ tend to zero.

We first let $a$ tend to zero keeping the four points distinct, and then let $r$ tend to zero. Camia and Feng~\cite{CamiaFengLog,CamiaFengOPE} studied the logarithmic term in the resulting expansion of the four-point function
\[
 \langle\Phi(z_-)\Phi(z_+)\Phi(u)\Phi(v)\rangle .
\]
Here we identify both the coefficient of the logarithm and the finite part in the product of the two nearby densities. In correlations with other fields at distinct points we obtain
\[
 \frac{\Phi(z_-)\Phi(z_+)}{\langle\Phi(z_-)\Phi(z_+)\rangle}
 =\mathbf1+r^{5/4}\left[\kappa\log(\ell/r)\Eo(z)+L_\ell(z)+o(1)\right],
 \qquad \kappa>0,
\]
where $\mathbf1$ is the identity field and $\ell$ is a fixed reference length. In particular, the coefficient of $r^{5/4}\log(\ell/r)$ in the four-point function divided by $\langle\Phi(z_-)\Phi(z_+)\rangle$ is $\kappa\langle\Eo(z)\Phi(u)\Phi(v)\rangle$. Thus, up to the constant $\kappa$, we can measure this coefficient by closing a small disk at $z$ as in Paper~II.

To see how the logarithm arises, notice that even when $z_-$ and $z_+$ are very close, every open path joining them may have to leave a disk of much larger radius than $r$. Consider concentric disks centered at $z$ and double the radius at each step. We distinguish the configurations according to the first disk in which the two sites are connected (Figure~\ref{fig:merger}). At scales large compared to $r$ and small compared to the distances from $z$ to $u$ and $v$, each doubling of the radius gives, to leading order, the same contribution proportional to $\Eo$. Summing over these scales gives the logarithm. By estimating the covariance of the events that $z_-$ is connected to $z_+$ and that $u$ is connected to $v$, we prove that the coefficient $\kappa$ is strictly positive.

Subtracting the logarithmic term from the centered and rescaled product of the two densities, we obtain $L_\ell$. Notice that changing the reference length $\ell$ adds a multiple of $\Eo$ to $L_\ell$. Under a dilation by a factor $\lambda>0$, we have, in correlations,
\[
 L_\ell(\lambda z)=\lambda^{-5/4}
 \bigl[L_\ell(z)+\kappa\log\lambda\,\Eo(z)\bigr].
\]
In this sense $L_\ell$ is a \emph{logarithmic partner} of $\Eo$ (see also~\cite{CamiaFengEnergy,Gurarie}). We construct the joint correlations of these two fields with the density field and the stress tensor of Paper~I~\cite{StressPaper} and derive the corresponding conformal Ward identities.

In the second limit we take $r=2a$ and let $a$ tend to zero. Centering and normalizing the product of the two signs gives the microscopic energy field introduced by Camia and Feng~\cite{CamiaFengEnergy}. In Paper~II we showed that, up to a vanishing error, each insertion of this field in the correlations considered there can be replaced by $k_a\Eo$. Here we prove that $k_a$ converges to a strictly positive constant. In particular, the change of sign found in Paper~II for the joint effect of two circular obstacles on a connection also occurs in the limiting correlation of two microscopic energies and two densities.

Finally, we let a third density approach the pair. In Paper~II, by averaging over the direction in which a density approaches $\Eo$ and subtracting the leading density term, we obtained a further primary field $\Psi$ of dimension $77/48$. We now determine the coefficient of $\Psi$ when the density approaches $L_\ell$, taking $\ell$ equal to the distance between the two insertions. In this case we leave open whether a further term precedes the contribution of $\Psi$. In both cases we estimate the error before specifying how the clusters reaching a surrounding circle are connected outside it. Thus the same estimate applies, for instance, whether two such clusters remain distinct or are joined by an exterior path.

\section{Related work}\label{sec:previous}
Camia introduced the cluster-sign density field and studied its conformal covariance \cite[Section~1.2]{Camia}. Camia's proof conditions on one arm from each marked site. Lemma~11.1 of Paper~I completes the derivation of the fixed-root limit in \cite[proof of Theorem~1.5, (2.46)--(2.48)]{Camia} by coupling the exact partitions at the marked sites and at their surrounding disks. Here we take the even-block sum of those partition weights \cite[Theorem~10.1 and Lemma~11.1]{StressPaper}. The full interface scaling limit and convergence of a single exploration are due to Camia and Newman \cite{CamiaNewman,Exploration}. The arm exponents used here are those of Lawler, Schramm and Werner and of Smirnov and Werner \cite{OneArm,SmirnovWerner}. Garban, Pete and Schramm coupled configurations conditioned on four arms and a specified crossing state \cite[Section~3, Proposition~3.1]{GPS}. Our use of this coupling must control the error even for an incoming state of arbitrarily small probability. Zhan's two-curve Green function and radial transition law enter the analysis of the quadrilateral \cite[Theorem~1.1 and Sections~4--5]{Zhan}.

Camia and Feng studied logarithmic percolation correlations \cite{CamiaFengLog,CamiaFengOPE} and defined a centered microscopic energy and a logarithmic partner \cite[(1.8), (1.15), (1.23)]{CamiaFengEnergy}. Our scalar is the response to closing a disk, constructed in Paper~II \cite[Theorems~4.3--4.4]{PaperII}. For the finite part $L_\ell$, we first take the mesh limit at fixed positive separation, in the unit density two-point normalization. For the microscopic energy, the pair stays two lattice spacings apart. Theorem~\ref{thm:micro-full-sequence} identifies its normalization by combining the square-crossing identities of Paper~II with the annular estimates proved here. This gives an independent proof of the one-energy, two-density limit in \cite[Theorem~1.4, (1.9)]{CamiaFengEnergy}. For two energies and two densities the signed two-obstacle formula takes both signs, as explained in \cite[Theorems~4.8--4.9 and Sections~10.6--10.7]{PaperII}. The triangular Ward action is familiar from logarithmic conformal field theory \cite[(17)--(22)]{Gurarie}. The null-vector method and the scalar block ratio have precedents in \cite{BPZ} and \cite[Appendix~A.1]{He}.

In probabilistic Liouville theory, local Ward identities and four-point fusion asymptotics are obtained from collision estimates \cite[Theorems~2.1--2.3]{KRVLocal}\cite[arXiv v1, Theorem~1.1]{BWFusion}. Here we measure the error before attaching the exterior percolation configuration. This allows us to use a single local estimate for different surrounding clusters.

\section{Main results}\label{sec:results}

\paragraph{The finite part of a density pair.}
We normalize the density field by $\langle\Phi(u)\Phi(v)\rangle=|u-v|^{-5/24}$. With this normalization Theorem~\ref{log:construction} gives, for every $\ell>0$,
\[
 L_\ell(z)=\lim_{r\downarrow0}\left\{
 r^{-25/24}\big[\Phi(z-r/2)\Phi(z+r/2)-r^{-5/24}\mathbf1\big]
       -\kappa\log(\ell/r)\Eo(z)\right\}.
\]
The limit is independent of the direction of approach. We can take any fixed finite number of such limits simultaneously at distinct points, with the separations tending to zero at arbitrary relative rates.

To estimate the error we surround the pair by a circle of radius $d$ and record which sites on the circle are open, which of them are connected inside the disk and how many marked sites belong to each of the resulting clusters, modulo two. For $\ell=d$ the error is at most $Cd^{-5/4}(r/d)^\eta[1+\log(d/r)]$ for some $\eta>0$, uniformly over all functions of this information bounded in absolute value by one.

The two marked clusters may reach the circle separately or first join in an intervening annulus. The amplitude $b_\Phi$ in \eqref{log:eq:chargedalign} describes their separate propagation, while $\chi$ in \eqref{log:eq:gammalog} measures the contribution of their first connection per unit of logarithmic scale. We obtain $\kappa=b_\Phi\chi>0$ (Section~\ref{log:sec:conclusion}). The coefficient of the logarithm in the four-density correlation is $C_{\log}=\kappa C_\circ$, where $C_\circ$ is the constant in $\langle\Eo(z)\Phi(u)\Phi(v)\rangle$ (see \eqref{eq:scalar-threepoint}).

Notice that, although $\langle\Eo(z)\Eo(w)\rangle=0$ for $z\ne w$, we have
\[
 \langle L_\ell(z)\Eo(w)\rangle=\frac{C_\circ}{|z-w|^{5/2}},
 \qquad
 \langle L_\ell(z)L_\ell(w)\rangle
 =\frac{C_{LL}+2\kappa C_\circ\log(|z-w|/\ell)}{|z-w|^{5/2}} .
\]
With the above choice of $L_\ell$, the same constant $C_{LL}$ occurs in the three-point function $\langle L_\ell(z)\Phi(u)\Phi(v)\rangle$ (Proposition~\ref{log:calibration}). In the Ward identity for $T$, each insertion of $L_\ell$ gives an additional double pole with coefficient obtained by replacing that insertion by $-\kappa\Eo/2$. The conjugate identity holds for $\bar T$ (Theorem~\ref{log:ward:thm:Ward}).

\paragraph{The microscopic energy.}
Let $S_a$ denote the cluster sign at mesh $a$, with value zero at closed sites. The microscopic energy of Camia and Feng~\cite{CamiaFengEnergy} at the origin is
\[
 \phi_a(0)=\frac{S_a(-a)S_a(a)-\Prob_a(-a\leftrightarrow a)}
                    {a^{5/4}|\log a|}.
\]
Theorem~\ref{thm:micro-full-sequence} gives $\phi_a\to k\Eo$ in the sense of the observations on a surrounding circle described above. In the joint correlations of that theorem, each of the $m$ separated microscopic energy insertions therefore contributes a factor $k$ when replaced by $\Eo$.

To determine $k$ we consider an open left--right crossing of a square. The central site is \emph{pivotal} if opening it creates a crossing and closing it destroys the crossing. The comparison with closing a small disk at the center gives
\[
 k=\frac{\chi\theta P_\square}{2H_0}>0,
\]
where $P_\square$ is the pivotal amplitude and $H_0$ the response to closing the disk for the same crossing. Given that the central site is pivotal, $\theta$ is the limiting probability that, with this site forced closed, its two marked neighbors belong to distinct clusters reaching opposite vertical sides of the square (Lemma~\ref{lem:micro-pivotal-neighbors}).

\paragraph{Further density collisions.}
When a third density approaches a pair, there are two distances to consider, the separation within the pair and the distance of the third point from its midpoint. Theorem~\ref{app:thm:nested} estimates the error when both distances tend to zero and the first is of smaller order than the second. For two disjoint pairs, a small change in the geometry of one pair can be amplified by the logarithm of the separation within the other. Retaining this correction allows us to recover $C_{LL}$ at arbitrary relative rates of approach (Proposition~\ref{app:prop:two-pair}).

\paragraph{Mixed fusion on the observation circle.}
Let a density approach $\Eo$ or $L_\ell$ at $z$ and take $\ell$ equal to the separation $r$. Denoting by $\av_\phi$ the average over $0\le\phi<2\pi$ and subtracting the leading terms obtained in Paper~II and Theorem~\ref{app:thm:leading-L}, respectively, we write
\[
\begin{aligned}
 M_r(z)&=r^{5/4}\av_\phi\,\Eo(z)\Phi(z+r\mathrm e^{i\phi})-C_\circ\Phi(z),\\
 N_r(z)&=r^{5/4}\av_\phi\,L_r(z)\Phi(z+r\mathrm e^{i\phi})-C_{LL}\Phi(z).
\end{aligned}
\]
For a fixed observation radius $d$, Theorem~\ref{thm:identified-two-term} gives
\[
\begin{aligned}
 M_r &= r^{3/2}\Psi+O_{d,*}(r^{61/40}),\\
 N_r &= r^{55/48}\Omega+
 \left(\frac{C_{LL}}{C_\circ}-\frac{18\kappa}{5}\right)r^{3/2}\Psi
       +O_{d,*}(r^{61/40}).
\end{aligned}
\]
The errors are uniform over the same bounded observations as for the density pair. We determine the coefficient of $\Psi$ in the second expansion by computing $\langle L_\ell(z)\Phi(u)\Psi(v)\rangle$ from the scalar null equation (Section~\ref{sec:calibration}).

The power $55/48$ arises when two interfaces in a domain with four alternating boundary arcs approach the marked point together (Figure~\ref{fig:fourtip}). The scalar null identity implies that the corresponding term vanishes in $M_r$ (Proposition~\ref{prop:critical-cancellation}). In $N_r$ its coefficient $\Omega$ has scaling dimension $5/4$. Whether $\Omega$ vanishes remains open in this paper.

\paragraph{Interior marks and boundary arcs.}
An open cluster may reach one side of a slit left by an exploration, the other side or both. We therefore give each open boundary arc a separate label. For every partition in which each interior mark is connected to another mark or to a labeled arc, Theorem~\ref{thm:marked} establishes the scaling limit of its probability after density normalization at each interior mark. The limiting weights are conformally covariant under the maps specified there, also in the presence of closed holes. Convergence is uniform on compact families of separated configurations, allowing us to apply the estimates after conditioning on the explored exterior.

\section{Local fields and connectivity records}\label{sec:setting}
An observer on a circle must distinguish clusters that have joined inside the circle from clusters that may still join outside. We describe this observation first at lattice mesh $a$ and normalize the two local fields, the density and the response to closing a disk. We then give the norm that measures the largest change visible on the circle. Finally we recall the exploration rule and the scalar null identity of Paper~II, which we will use in Section~\ref{sec:calibration}. References to numbered results in Papers~I and~II follow the second versions of the Hexagon preprints cited below.

\subsection{Boundary records and normalization}
On the triangular lattice $a\mathbb T$ of mesh $a$, each site is open or closed independently with probabilities $1/2$. A site is represented by its hexagonal cell. We use the inner-cell convention of \cite[Section~4.1 and Appendix~D]{StressPaper}. For a disk $D=B_d(z)$ the frontier consists of its cells adjacent to the exterior. A \emph{record} specifies their colors, the partition of the open frontier cells according to connection inside $D$, and for each block the parity of the number of marked sites in its cluster. A \emph{row} is a signed measure on these records. Integrating over the inside colors leaves a row on which the exterior can act. We call the places where a connection meets the cut its ports. A frontier word lists the colors in boundary order. The two sides of an explored slit are separate boundary arcs, called its banks. Joining inner and outer blocks adds their parities modulo two. When a block disappears, summing its symmetric cluster sign assigns zero weight if its parity is odd and erases the block if its parity is even. This is the cluster-sign average of \cite[(1.8)--(1.9)]{Camia} and the marked completion of \cite[Section~4.2, Lemma~4.1]{PaperII}.

Give each open cluster an independent symmetric sign, and a closed site value zero. A density root is a marked site carrying this variable, multiplied by a fixed constant divided by $\pi_a$, the probability of an open path from a site to distance one \cite[(10.2)]{StressPaper}. The one-arm ratio at a fixed positive radius is given in \cite[(11.3)]{StressPaper}. We choose the constant by the plane two-point function in \eqref{eq:density-normalization} below. An arm crosses an annulus from its inner to its outer boundary. We write $\alpha_k^a(s,t)$ for the probability of $k$ disjoint alternating arms between scales $s<t$ for even $k$, and $\alpha_1^a$ for an open arm. For mixed sequences we specify the colors as needed. We use the arm events of \cite[Section~2.1]{GPS} and the separation and quasi-multiplicativity estimates of \cite[Theorem~11 and Proposition~17]{Nolin}. Quasi-multiplicativity compares the arm probability to the product of its probabilities on the two sides of an intermediate cut.

The bulk dimensions of the density and scalar are $x$ and $y$. We denote the relative subleading fusion exponent of Paper~II by $p$ and the holomorphic weights by $h_\Phi,h_E$. Thus
\begin{equation}\label{eq:dimensions}
 x=\frac5{48},\qquad y=\frac54,\qquad p=\frac32,
 \qquad h_\Phi=\frac{x}{2},\qquad h_E=\frac{y}{2}.
\end{equation}
We denote by $\Eo$ the scalar field of Paper~II obtained by closing a disk. We recall its lattice definition after \eqref{eq:scalar-threepoint}. We use $\mathbf1$ for the identity insertion and angle brackets for continuum correlations, with a subscript for boundary conditions. In the plane, the density normalization and the scalar--density
three-point function are
\begin{align}
 \langle\Phi(u)\Phi(v)\rangle&=|u-v|^{-2x},\label{eq:density-normalization}\\
 \langle\Eo(z)\Phi(u)\Phi(v)\rangle
 &=C_\circ\frac{|u-v|^{y-2x}}{|z-u|^y|z-v|^y},
 \qquad C_\circ>0.\label{eq:scalar-threepoint}
\end{align}
Equation \eqref{eq:density-normalization} follows by setting $c_\Phi=C_\Phi^{-1/2}$ using the positive plane pair coefficient of \cite[Corollary~14.2]{StressPaper}. Equation \eqref{eq:scalar-threepoint} and the construction of $\Eo$ are proved in \cite[Theorems~4.3--4.5]{PaperII}. Its lattice regulator of radius $r$ uses the cells entirely contained in $B_r(z)$, denoted by $B_r(z)^a$. It is the source $r^{-y}(1-H^a_{B_r(z)})$, where $H^a_{B_r(z)}=2^{N_a(r,z)}\mathbf1_{\{B_r(z)^a\text{ closed}\}}$ and $N_a(r,z)$ counts the sites in $B_r(z)^a$. Thus its pairing is the ordinary expectation minus the expectation with that disk forced closed, divided by $r^y$. This is the normalization used in \cite[Sections~4.4--4.5]{PaperII}.

The holomorphic stress $T$ is the normalized second angular coefficient of a small closed ellipse \cite[(4.8)--(4.10), Theorems~9.1 and~17.1]{StressPaper}. We write $\bar T$ for its conjugate. Separated sources have disjoint closed neighborhoods. We write $O_{\mathcal D'}(r^b)$ when each compactly supported smooth test on the configurations of distinct source coordinates gives an error bounded by $Cr^b$, with the test seminorms and fixed separation included in $C$.

\subsection{The norm at a fixed cut}
We measure the largest change that any bounded observation on the cut can detect.

For a signed row $\nu$ on a finite record space this is its variation norm,
\begin{equation}\label{eq:finite-norm}
 \|\nu\|_{\var}=\sup_{|f|\le1}|\nu(f)|.
\end{equation}
The test in \eqref{eq:finite-norm} can depend on the mesh.  Different
annulus fillings and different merger histories may cancel if they
give the same final record.  

For separated fields, \(\|\cdot\|_{d,*}\) denotes
the upper variation norm obtained by first taking the mesh upper
limit at fixed positive source regulators and then removing those
regulators.  Every difference uses one common mesh and one common
outer cut before either operation.  This is the convention of
\cite[Section~9.2]{StressPaper} and \cite[Section~4.2]{PaperII}.

When a limiting row is constructed below, completion means the norm
completion of these admissible same-mesh row families after quotienting
by zero upper seminorm.  
An exterior completion is a Markov kernel or a deterministic
push-forward, and therefore has norm at most one in
\eqref{eq:finite-norm}.

The earlier source estimates give
\begin{equation}\label{eq:old-row-bounds}
 \|\Phi\|_{d,*}\le Cd^{-x},\qquad
 \|\Eo\|_{d,*}\le Cd^{-y},\qquad
 \|T\|_{d,*}+\|\bar T\|_{d,*}\le Cd^{-2}.
\end{equation}
The scalar regulator is Cauchy with normalized rate \(11/15\), and
the stress regulator with rate \(1/4\)
\cite[Theorems~4.3--4.4]{PaperII}\cite[Theorem~9.1 and Section~9.3]{StressPaper}.
Disjoint local rows can be glued before their regulators are removed.
This constructs each finite separated stress word, that is, a product of stress insertions at distinct points.

Writing \(\av_\phi=(2\pi)^{-1}\int_0^{2\pi}d\phi\) for the circular average, the leading fusion estimate and weak subleading expansion of Paper~II read, for \(0<\gamma<x\),
\begin{align}
 \|r^y\Eo(z)\Phi(z+re^{i\phi})-C_\circ\Phi(z)\|_{d,*}
 &\le Cd^{-x}(r/d)^\gamma,\label{eq:leading-E}\\
 \av_\phi r^y\Eo(z)\Phi(z+re^{i\phi})
 &=C_\circ\Phi(z)+r^p\Psi(z)
  +25C_\circ r^2\partial_z\partial_{\bar z}\Phi(z)
  +O_{\mathcal D'}(r^{2+\gamma}).\label{eq:weak-E}
\end{align}
The first bound is uniform in \(\phi\), whereas the second is a
source-distribution statement against separated field words
\cite[Theorems~4.5 and~4.10, Section~12]{PaperII}.  The field \(\Psi\) has weights \((77/96,77/96)\),
and its finite separated products are constructed in
\cite[Theorem~4.11 and Sections~13.6--13.7]{PaperII}. With the positive block constant $\kk$ of Paper~II, the two-point normalization takes the form \cite[(4.20) and Section~14.2]{PaperII}
\begin{equation}\label{eq:psi-two-point}
 \langle\Psi(z)\Psi(w)\rangle=-\kk^2 C_\circ^2 |z-w|^{-77/24},
 \qquad
 \kk=\frac5{12}\left[\frac{\Gamma(1/4)}{\Gamma(3/4)}\right]^2,
 \qquad z\ne w .
\end{equation}

\subsection{Exploration and the scalar null identity}\label{input:exploration}
A finite-tip domain is a simply connected domain with a cyclically ordered even number of boundary prime ends, called tips, and alternating open and closed boundary arcs. A wired open arc is one connected open boundary class. A quadrilateral, or quad, has four tips. The interfaces pair the tips without crossing, and we call this pairing their link pattern. We use the separate slit banks, lattice approximations and disk coordinates of \cite[Sections~7.1--7.2, 8.1--8.4]{StressPaper} and \cite[Sections~4.7 and~7.1]{PaperII}. A protected disk is a disk which the exploration leaves unqueried. After a transcript (the list of queries, answers and resulting boundary labels) is fixed, the remaining colors have their product law. The saved labels determine a contraction from the remaining partition to the original record \cite[Lemma~8.1 and Theorem~8.4]{StressPaper}.

The local descendant $L_{-2}E^\circ(z)$ is defined by inserting $(2\pi i)^{-1}\oint T(w)\,dw/(w-z)$ on a positively oriented circle enclosing only $z$. The conjugate contour defines $\bar L_{-2}$. Paper~II proves
\begin{equation}\label{eq:E-null}
 (L_{-2}-\tfrac23\partial_z^2)E^\circ(z)=
 (\bar L_{-2}-\tfrac23\partial_{\bar z}^2)E^\circ(z)=0
\end{equation}
as source distributions against fixed separated density, scalar and stress words \cite[Theorems~4.7 and~9.1]{PaperII}. The coordinatewise scalar identity for four and six boundary tips is \cite[Propositions~8.2--8.3]{PaperII}.

\section{The finite part of the density pair}
\label{sec:log-construction}

As we enlarge a disk around the two marks, we ask at which scale their clusters first connect (Figure~\ref{fig:merger}). Before that scale the boundary sees two distinct marked clusters. After it, their common cluster carries even parity. Sections~\ref{log:sec:propagation}--\ref{log:sec:mixing} describe how these two kinds of records pass through an annulus. We then use $\Eo$ and distant density marks to normalize the leading terms. In Sections~\ref{log:sec:endpoint}--\ref{log:sec:alignment} we sum over the annulus of first connection and compare two initial separations at the same observation circle. The sum produces the logarithm. Its coefficient is identified in Section~\ref{log:sec:conclusion}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[orange!19,even odd rule] (0,0) circle (1.65) (0,0) circle (1.02);
\draw[black!52] (0,0) circle (1.02) (0,0) circle (1.65);
\draw[black!65,dashed] (0,0) circle (2.12);
\draw[blue!58!black,line width=1.35pt] (-.25,.19) .. controls (-.37,.61) and (.05,.72) .. (.39,.93) .. controls (.72,1.12) and (1.02,.85) .. (1.30,.44);
\draw[blue!58!black,line width=1.35pt] (.22,-.18) .. controls (.58,-.50) and (.71,-.41) .. (1.02,-.29) .. controls (1.33,-.19) and (1.36,.17) .. (1.30,.44);
\draw[blue!58!black,line width=1.35pt] (1.30,.44) .. controls (1.49,.51) and (1.74,.79) .. (1.94,.85);
\fill[blue!65!black] (-.25,.19) circle (.065) (.22,-.18) circle (.065);
\fill[black] (1.30,.44) circle (.055);
\draw[black!60] (1.31,.44) -- (2.4,.23) -- (2.65,.23) node[right,black]{First connection};
\draw[black!60] (.65,-1.16) -- (2.38,-1.06) -- (2.65,-1.06) node[right,black]{Annulus of first connection};
\draw[black!60] (1.33,1.65) -- (2.38,1.62) -- (2.65,1.62) node[right,black]{Observation circle};
\end{tikzpicture}
\caption{The two inner dots mark the density sites. The blue paths are open. Inside the smaller circle the two marks belong to different clusters. Filling the shaded annulus joins them. If the two clusters remain distinct all the way to the observation circle, their contribution is counted separately.}
\label{fig:merger}
\end{figure}

For a fixed center $z$, direction $\theta$, radius $r$, and cut
$D=B_d(z)$, put $z_\pm=z\pm re^{i\theta}/2$ and let $z_\pm^a$ be their nearest lattice sites, with a fixed tie rule. Write $p_a=\Prob_a(z_-^a\leftrightarrow z_+^a)$ for their full-plane connection probability. A neutral record has even parity on every block. In the augmented record we also retain the possible pair of odd blocks. Let $\mathsf M_r^{a,D}$ be the following positive row, divided by $p_a$. A closed root gives zero weight. If the roots have joined, their record is neutral. If both reach the cut separately, their two blocks are odd. A configuration in which one of those blocks disappears contributes zero.  Write $\iota$ for
embedding neutral rows in the augmented space, $\mu_d^a$ for the unforced
neutral row, and $\nu_{B_r}^{a,D}$ for the row obtained with all cells of the smaller disk forced closed.  Define
\begin{align}
 \mathsf Q_r^{a,D}&=r^{-y}(\mathsf M_r^{a,D}-\iota\mu_d^a),
       \label{log:eq:Qrow}\\
 R_r^{a,D}&=r^{-y}(\mu_d^a-\nu_{B_r}^{a,D}),
       \label{log:eq:Rrow}\\
 \mathsf D_{r,b}^{a,D}&=\mathsf Q_{br}^{a,D}-\mathsf Q_r^{a,D}
           -\kappa\log(1/b)\,\iota R_r^{a,D},\qquad 1/2\le b\le1.
       \label{log:eq:target}
\end{align}
Let $\Pi_2$ project an augmented row onto its two-odd-block summand.
All differences in this section are at the same mesh and cut.  The
normalization by $p_a$ has the continuum density-pair
normalization after the mesh limit by the plane pair formula of \cite[Corollary~14.2]{StressPaper}.
Here $\kappa$ denotes the coefficient of the logarithmic subtraction in the theorem below.

For the circular source, \cite[Theorem~4.3]{PaperII} gives
\begin{equation}
 \sup_{0<s\le\epsilon}\limsup_{a\downarrow0}
 \|R_s^{a,D}-R_\epsilon^{a,D}\|_{\var}
 \le Cd^{-y}(\epsilon/d)^{11/15}.
 \label{log:eq:RCauchy}
\end{equation}
We will use its three-point normalization \eqref{eq:scalar-threepoint} to identify the coefficient of the logarithm.

\begin{theorem}[The finite part of the density pair]
\label{log:construction}\label{log:thm:construction}
Let $b_\Phi$ be the charged amplitude of the density pair in \eqref{log:eq:chargedalign} and $\chi$ the signed conversion coefficient in \eqref{log:eq:gammalog}. Then $\kappa:=b_\Phi\chi$ is strictly positive.
Let $\delta_C,\delta_E$ be the positive exponents for propagation of two marked blocks and of a neutral difference in Theorem~\ref{log:propagation} below. With
$\eta=\tfrac14\min\{\delta_C,\delta_E,11/15\}>0$, we have
\begin{equation}
 \sup_{1/2\le b\le1}\limsup_{a\downarrow0}
 \|\mathsf D_{r,b}^{a,D}\|_{\var}
 \le Cd^{-y}(r/d)^\eta[1+\log(d/r)].
 \label{log:eq:main}
\end{equation}
The surviving two-odd-block endpoint separately satisfies
\begin{equation}
 \sup_{1/2\le b\le1}\limsup_{a\downarrow0}
 \|(br)^{-y}\Pi_2\mathsf M_{br}^{a,D}-r^{-y}\Pi_2\mathsf M_r^{a,D}\|_{\var}
 \le Cd^{-y}(r/d)^{\delta_C}.
 \label{log:eq:oddmain}
\end{equation}
For every fixed $\ell>0$, the mesh-first collision therefore defines
\begin{equation}
 L_\ell(z)=\lim_{r\downarrow0}\left\{
 r^{-25/24}[\Phi(z-re^{i\theta}/2)\Phi(z+re^{i\theta}/2)
                -r^{-5/24}\one]
 -\kappa\log(\ell/r)\Eo(z)\right\}.
 \label{log:eq:L-definition}
\end{equation}
The collision estimate is uniform for $0\le\theta\le2\pi$ and $1/2\le b\le1$, with the mesh removed first. The limit is independent of $\theta$ and exists jointly for every fixed finite
separated word of densities, scalars, stresses, and such logarithmic
fields.  With $Q_r$ denoting the first term in braces,
\begin{align}
 \|Q_r-\kappa\log(d/r)\Eo-L_d\|_{d,*}
 &\le Cd^{-y}(r/d)^\eta[1+\log(d/r)],
                  \label{log:eq:L-rate}\\
 \|L_\ell\|_{d,*}&\le Cd^{-y}(1+|\log(\ell/d)|).
                  \label{log:eq:L-row}
\end{align}
The bounds are uniform over bounded tests of the entire outgoing record at each mesh.
\end{theorem}
The first-merger expansion constructs the finite part with coefficient $b_\Phi\chi$. Section~\ref{log:sec:conclusion} determines its sign by a covariance lower bound.
For the proof, define $Z_r^{a,D}=\mathsf Q_r^{a,D}
-\kappa\log(\ell/r)\iota R_r^{a,D}$.  Subtracting the expressions at the two radii, we obtain
\begin{equation}
 Z_{br}-Z_r=\mathsf D_{r,b}
  -\kappa\log(\ell/(br))\iota(R_{br}-R_r).
 \label{log:eq:counter}
\end{equation}
By \eqref{log:eq:RCauchy}, the second term has a summable bound
$Cd^{-y}(r/d)^{11/15}[1+\log(d/r)]$ for fixed $\ell/d$.
It remains to control the centered first-merger row.

\subsection{Marked clusters in an annulus}
\label{log:sec:propagation}
We call a state with two odd blocks \emph{charged}. A collar is the annulus between two nested cuts. Its through-components are its open clusters adjacent to the inner cut that also meet the outer frontier.
A state is realizable if it can be obtained by an inner coloring with the designated marks. We write $\|\cdot\|_1=\|\cdot\|_{\mathrm{var}}$ on these finite state spaces. Operator norms are induced by variation, and $h\otimes\nu$ sends a row $v$ to $v(h)\nu$.  For the linear algebra only, allow also formal joined
neutral partitions when joining two blocks would not be planar.  No extra
randomness or probability weight is assigned to that formal join.  Let $V_s^0$ and $V_s^2$ denote signed neutral rows and signed rows on realizable charged states,
respectively, and let $V_s^{0,*}=\{v\in V_s^0:v\one=0\}$ be the
zero-total-mass neutral rows in this auxiliary space. For deterministic nested cuts $s<t$, independent filling acts on the two kinds of records by the block kernel
\begin{equation}\label{log:eq:block}
 \mathcal K_{s,t}^a=
 \begin{pmatrix}P_{s,t}^a&0\\ B_{s,t}^a&Q_{s,t}^a\end{pmatrix}.
\end{equation}
The neutral kernel $P$ also acts on a formal joined partition. For each filling we take the equivalence relation generated by the incoming blocks and the open collar connections, then restrict it to the outgoing frontier. This operation is defined for every incoming partition, and averaging it over the collar colors makes $P$ stochastic. The kernel $Q$ records separate survival of both odd blocks, and $B$ records their merger. Hence $B\one+Q\one\le1$. 

Let $J_s$ send a charged state to the neutral record with its two designated blocks joined minus the neutral record with their marks erased but their blocks separate. Then
\begin{equation}\label{log:eq:intertwine}
 \|J_s\|\le2,\qquad J_sP_{s,t}=Q_{s,t}J_t.
\end{equation}
For each fixed collar filling, a merger in the collar makes both neutral outputs equal. Disappearance of one odd block does the same. If both survive distinctly, their difference is precisely the join-minus-separate output at $t$. This proves the identity before averaging. The map $J_s$ can have a kernel when further boundary blocks are present.  The ensuing bounds are valid on the auxiliary neutral space
and hence on the rows from lattice colorings. 

Let $w_s(c)$ be the probability that the two odd blocks eventually merge in a fresh exterior. Then
\begin{equation}\label{log:eq:harmonicw}
 \mu_sP_{s,t}=\mu_t,\qquad
 w_s=B_{s,t}\one+Q_{s,t}w_t,\qquad 0\le w_s\le1.
\end{equation}
Define the centered conversion
\begin{equation}\label{log:eq:Bhat}
 \widehat B_{s,t}=B_{s,t}-(B_{s,t}\one)\otimes\mu_t.
\end{equation}
Its output has mass zero, and, rowwise,
\begin{equation}\label{log:eq:Bnorm}
 \|\widehat B_{s,t}(c,\cdot)\|_{\var}
 \le2B_{s,t}\one(c),\qquad \|\widehat B_{s,t}\|\le2.
\end{equation}
Block multiplication and \eqref{log:eq:harmonicw} give
\begin{equation}\label{log:eq:cocycle}
 \widehat B_{s,u}
 =\widehat B_{s,t}P_{t,u}+Q_{s,t}\widehat B_{t,u}.
\end{equation}

\subsubsection{Clusters crossing a collar}
For a single collar, denote its cuts by $D_i,D_j$, with
radii $R_i<R_j$.  For one fixed collar configuration $\omega$, delete the incoming region and examine the open components of the collar alone. Let $k(\omega)$ be the number of its components that meet both the incoming and outgoing frontiers. Boundary sites and buffers can be allocated so these components depend only on the sampled collar variables. The argument applies also to the formal neutral partitions just defined.

\begin{lemma}[At most two through-components]
\label{log:lem:Kthrough}
Fix the colors in the collar.
\begin{enumerate}[label=(\roman*)]
\item If $k\le1$, the outgoing neutral state is independent of every incoming neutral state, and no charged state survives.
\item If $k=2$, write $H_1,H_2$ for the two through-components. Every outgoing neutral state is either the collar's separate outer partition $n_{\rm sep}$ or the partition $n_{\rm join}$ obtained by joining the two outer blocks of $H_1,H_2$. Every surviving charged output is the same state $c_\omega$, with those two blocks odd and all other blocks even.
\item Let $J$ denote join-minus-separate. If $\xi J_i=0$, then $\xi Q_\omega=0$ whenever $k\le2$.
\end{enumerate}
\end{lemma}
\begin{proof}
An incoming identification can change outgoing connectivity only by joining distinct collar components that both reach the outgoing frontier and both touch the incoming frontier. There are no such pairs if $k\le1$. Two odd components cannot then reach the outgoing frontier separately.

When $k=2$, the collar fixes every outgoing component that misses the incoming frontier, so an incoming connection can change the output only by joining $H_1$ to $H_2$. For a charged state to survive, its two odd blocks must reach these through-components separately. Any further identification through an even block would join them and destroy survival. Thus every surviving state has the same charged output $c_\omega$.

Thus $\xi Q_\omega=t c_\omega$ for some scalar $t$ when $k=2$. Applying the intertwining identity to this row, we find
\[
 (\xi Q_\omega)J_j=(\xi J_i)P_\omega=0.
\]
Since $c_\omega J_j=n_{\rm join}-n_{\rm sep}\ne0$, one has $t=0$. The case $k\le1$ follows from the first assertion.
\end{proof}

\subsubsection{Transmission of boundary connections}
Put
\[
 \beta_2^a(i,j)=\Prob_a[k(\omega)\ge2],\qquad
 \beta_3^a(i,j)=\Prob_a[k(\omega)\ge3].
\]
For concentric deterministic disk collars, two distinct open components crossing the annulus force four alternating arms, and three force six. One may use fixed inner and outer buffers to avoid conventions on the cut layers. Hence, for universal fixed $c_0>1$ and $R_j/R_i$ sufficiently large,
\begin{equation}
 \beta_2^a(i,j)\le C\alpha_4^a(c_0R_i,R_j/c_0),\qquad
 \beta_3^a(i,j)\le C\alpha_6^a(c_0R_i,R_j/c_0).
 \label{log:eq:KarmBeta}
\end{equation}
The planar implication uses closed radial separators between consecutive distinct open crossing clusters. It is the cluster interpretation of alternating even-arm events recorded in \cite[Theorem~4 and the paragraph following it]{SmirnovWerner}. We count the components in the collar before any boundary identifications.

\begin{proposition}[Unnormalized propagation]
\label{log:prop:Kpropagation}
On the full finite state spaces,
\begin{align}
 \|Q_{i,j}\|_{1\to1}&\le\beta_2^a(i,j),\label{log:eq:KQbound}\\
 \|\nu P_{i,j}\|_1&\le\beta_2^a(i,j)\|\nu\|_1,
           \qquad \nu\in V_i^{0,*},\label{log:eq:KPbound}\\
 \sup_x\|P_{i,j}(x,\cdot)-\mu_j\|_1&\le2\beta_2^a(i,j).
 \label{log:eq:Kvacbound}
\end{align}
\end{proposition}
\begin{proof}
Couple all incoming states with the same unconditioned collar. Charged survival is impossible on $k\le1$, proving \eqref{log:eq:KQbound}. On that same event every neutral input produces the same output, so a zero-mass signed combination vanishes. On $k\ge2$, stochasticity is a variation contraction. Integrating proves \eqref{log:eq:KPbound}. Couple input $x$ and an independent input of law $\mu_i$ with the same collar. Their outputs agree on $k\le1$, and the second output has law $\mu_j$. This proves \eqref{log:eq:Kvacbound}.
\end{proof}

Write $y=5/4$. Two distinct open through-components require two open crossings with closed separators in the two intervening sectors. Thus their probability is bounded by an alternating four-arm probability after fixed changes of the endpoint radii. For $Ca\le s<t/C$, scaling the triangular lattice to mesh one and applying quasi-multiplicativity gives
\[
 \alpha_4^a(s,t)\asymp P_4(t/a)/P_4(s/a)\asymp(s/t)^y .
\]
Here $P_4(n)$ is the alternating four-arm probability from one hexagon to radius $n$. Theorem~1.3 of \cite{DGLZ} gives $P_4(n)\asymp n^{-5/4}$, and fixed endpoint shapes and buffers are covered by arm separation \cite[Theorem~11 and Propositions~16--17]{Nolin}. A bounded inner radius in lattice units has a denominator of constant order. For comparable radii RSW gives the requisite fixed constants. In particular,
\begin{equation}
 \limsup_{a\downarrow0}\beta_2^a(i,j)\le C(R_i/R_j)^y .
 \label{log:eq:K4continuum}
\end{equation}
The bounds on the kernels above are uniform over incoming rows, since the arm event is read in the fresh collar before any wiring is imposed.

\subsubsection{Six arms and the kernel of the joining map}
\begin{theorem}[The intertwiner kernel propagates at the six-arm scale]
\label{log:thm:Kkernel}
For every finite-mesh signed charged row $\xi$ satisfying $\xi J_i=0$,
\begin{equation}
 \|\xi Q_{i,j}\|_1\le\beta_3^a(i,j)\|\xi\|_1.
 \label{log:eq:KkernelSix}
\end{equation}

\end{theorem}
\begin{proof}
Lemma~\ref{log:lem:Kthrough}(iii) makes the integrand zero whenever $k\le2$. On the remaining configurations $Q_\omega$ is substochastic and hence a variation contraction. Integrate the resulting bound.
\end{proof}

The polychromatic six-arm exponent is $(6^2-1)/12=35/12$ \cite[Theorem~4, including its continuum discussion]{SmirnovWerner}. We use only its consequence with an arbitrarily small loss. For every $\varepsilon>0$,
\[
 \limsup_{a\downarrow0}\beta_3^a(i,j)
   \le C_\varepsilon (R_i/R_j)^{35/12-\varepsilon}.
\]
Combining this with \eqref{log:eq:KkernelSix} gives
\begin{equation}
 \limsup_{a\downarrow0}
 \sup_{\substack{\xi J_i=0\\\|\xi\|_1\le1}}
 (R_j/R_i)^{5/4}\|\xi Q_{i,j}\|_1
 \le C_\varepsilon(R_i/R_j)^{5/3-\varepsilon}.
 \label{log:eq:Kgap}
\end{equation}
For $R_j/R_i=2^b$, the right side is summable over $b$ whenever $0<\varepsilon<5/3$.

\subsubsection{A representation by two marked clusters}
The same geometry controls the range of $\widehat B$. A long collar can carry a component outside $\operatorname{im}J$ only on the six-arm event.

\begin{theorem}[Two crossing clusters and the six-arm remainder]
\label{log:thm:Klift}
There are linear maps
\[
 L_{i,j}:V_i^{0,*}\longrightarrow V_j^2,
 \qquad E_{i,j}:V_i^{0,*}\longrightarrow V_j^{0,*}
\]
such that
\begin{equation}
 \nu P_{i,j}=(\nu L_{i,j})J_j+\nu E_{i,j},
 \quad
 \|L_{i,j}\|\le\tfrac12\beta_2^a(i,j),
 \quad \|E_{i,j}\|\le\beta_3^a(i,j).
 \label{log:eq:Klift}
\end{equation}
In particular, after any later collar,
\begin{align}
 \widehat B_{i,i+1}P_{i+1,j}
    &=V_{i,j}J_j+\mathcal E_{i,j},\label{log:eq:KliftConversion}\\
 V_{i,j}&:=\widehat B_{i,i+1}L_{i+1,j},
 &\|V_{i,j}\|&\le\beta_2^a(i+1,j),\notag\\
 \mathcal E_{i,j}&:=\widehat B_{i,i+1}E_{i+1,j},
 &\|\mathcal E_{i,j}\|&\le2\beta_3^a(i+1,j).
 \label{log:eq:KliftBounds}
\end{align}
Both maps use the unnormalized collar law.
\end{theorem}
\begin{proof}
Fix a collar configuration with $k=2$ and use the states in Lemma~\ref{log:lem:Kthrough}. For each incoming neutral state $x$, let $a_\omega(x)\in\{0,1\}$ indicate whether its output is $n_{\rm join}$ instead of $n_{\rm sep}$. Since $\nu\one=0$,
\[
 \nu P_\omega=\nu(a_\omega)(n_{\rm join}-n_{\rm sep})
             =\bigl(\nu(a_\omega)c_\omega\bigr)J_j.
\]
Moreover $|\nu(a_\omega)|\le\|\nu\|_1/2$. Define
\[
 \nu L_{i,j}=\E_a[\one_{\{k=2\}}\nu(a_\omega)c_\omega],\qquad
 \nu E_{i,j}=\E_a[\one_{\{k\ge3\}}\nu P_\omega].
\]
On $k\le1$ the output is zero. This proves the identity and the two bounds. The range of $E$ has zero mass because each neutral $P_\omega$ is stochastic. Compose with $\widehat B$, whose range has zero mass and whose norm is at most two by \eqref{log:eq:Bnorm}, to obtain the remaining statements.
\end{proof}

\subsection{The leading terms of the two annular kernels}
\label{log:sec:mixing}

Set $\alpha_a(r)=\alpha_4^a(a,r)$ and
$\lambda^a(s,t)=\alpha_a(t)/\alpha_a(s)$.  At an intermediate cut the two factors telescope.
Quasi-multiplicativity and the arm-ratio limit give
\begin{equation}
 \lambda^a(s,t)\asymp\alpha_4^a(s,t),\qquad
 \lim_{a\downarrow0}\lambda^a(s,t)=(s/t)^y
 \label{log:eq:lambdalimit}
\end{equation}
for fixed positive scales \cite[Proposition~4.9 and (4.28)]{GPS}. Equivalently, for a fixed one-hexagon seed the ratio limit follows by taking the quotient of the two sharp asymptotics in \cite[Theorem~1.3]{DGLZ}.
We sometimes write $\lambda^a_{s,t}$ for the same quantity.

\begin{theorem}[Leading terms of the charged and neutral annular kernels]
\label{log:propagation}
There is an absolute $C_0$ such that the following estimates hold for every mesh $a>0$ and all $C_0a\le s<t$, with constants independent of $a,s,t$. There are uniformly bounded columns $h_s^a,\ell_s^a$ and rows
$\nu_s^a,e_s^a$ such that $\nu_s^a\ge0$, $e_s^a=\nu_s^aJ_s$,
$e_s^a\one=0$, and, for positive $\delta_C,\delta_E$,
\begin{align}
 \|Q_{s,t}^a/\lambda^a(s,t)-h_s^a\otimes\nu_t^a\|_{1\to1}
     &\le C(s/t)^{\delta_C},\label{log:eq:Cmix}\\
 \|P_{s,t}^a|_{V_s^{0,*}}/\lambda^a(s,t)-\ell_s^a\otimes e_t^a\|_{1\to1}
     &\le C(s/t)^{\delta_E}.\label{log:eq:Emix}
\end{align}
The first estimate is on realizable charged inputs and their signed span.
Both estimates retain the entire outgoing partition, including even
blocks.  The exact normalizations and propagation rules are
\begin{gather}
 \nu_sh_s=1,\qquad e_s\ell_s=1,\qquad J_s\ell_s=h_s,
       \label{log:eq:normalizations}\\
 \nu_sQ_{s,t}=\lambda(s,t)\nu_t,\qquad
 Q_{s,t}h_t=\lambda(s,t)h_s,
       \label{log:eq:Ccompat}\\
 e_sP_{s,t}=\lambda(s,t)e_t,\qquad
 P_{s,t}\ell_t=\lambda(s,t)\ell_s\quad\text{on }V_s^{0,*}.
       \label{log:eq:Ecompat}
\end{gather}

\end{theorem}

We first take $D_r=[-r,r]^2$ centered at the source. We return to circular cuts at the end of this subsection.  Allocate every site to one region and use a buffered cut layer.
We use the Russo--Seymour--Welsh crossing bounds (RSW), positive association of increasing events under the product law (FKG), arm separation and extension,
and the constructive four-face coupling of
\cite[Proposition~3.1]{GPS}.  That coupling retains the internal crossing
bit and decides success before filling the final interior.

Write $\alpha_{5+}^a(u,v)$ for the probability of five or more disjoint arms with both colors represented across the annulus from $u$ to $v$. For every mesh $a$ and $C_0a\le u<v$,
\begin{equation}
 \alpha_{5+}^a(u,v)\le C\alpha_4^a(u,v)\alpha_1^a(u,v)
 \le C'(u/v)^{d_5}\alpha_4^a(u,v),\qquad d_5>0.
 \label{log:eq:O-extra}
\end{equation}
Indeed, prescribe four alternating arms followed in cyclic order by one open arm. Reimer's inequality bounds the probability of this pattern by $\alpha_4^a(u,v)\alpha_1^a(u,v)$ \cite[Remark~6, (4.2)]{Nolin}. Every mixed five-arm color order has probability at most a fixed multiple of this one at criticality \cite[Proposition~20, (5.2)]{Nolin}. Summing over the finitely many orders gives the first inequality. For the second, the one-arm bound in \cite[Theorem~11 and Proposition~14, (4.10)]{Nolin} gives $\alpha_1^a(u,v)\le C(u/v)^{\alpha'}$ uniformly in lattice units, so we take $d_5=\alpha'$. Six alternating arms contain five arms of mixed colors. Hence the same estimate gives the relative six-arm bound used below with $\zeta=d_5$.

\subsubsection{Comparison at the inner boundary}
A four-face domain is bounded by four alternating monochromatic lattice paths, as in \cite[Section~3, construction of faces preceding Proposition~3.1]{GPS}. The two open paths are its open faces. A row supported on a rare configuration needs an error proportional to the probability of that configuration. In a four-face domain containing $D_L$, let $W\ge0$ depend only on $D_{L/4}$ and write $p=\E_a W$. For the open-face crossing $U$, compare the two outside events $U^+$ and $U^-$ obtained by forcing the core entirely open and entirely closed. If $C$ is an open circuit in the buffered annulus $D_{3L/4}\setminus D_{L/2}$, then
\[
 U^+\cap C\subset U^-.
\]
An open connection using the forced core can be rerouted along $C$. Since the two events on the left are increasing functions of the outside variables,
\[
 \Prob(U^-)\ge\Prob(U^+\cap C)\ge c_{\rm scr}\Prob(U^+).
\]
For every deterministic filling of the core, its conditional crossing probability lies between these two extremes. Integration against $W$ proves
\begin{equation}
 c_{\rm scr}p\le\E(W\mid U=\tau)\le c_{\rm scr}^{-1}p,
 \qquad \tau\in\{0,1\};
 \label{log:eq:O-screen}
\end{equation}
for $\tau=0$ use the dual closed crossing and a closed circuit. The argument applies to arbitrary nonnegative $W$. The screening annulus lies strictly inside the unfilled domain.

We apply \cite[Proposition~3.1]{GPS} with inner radius $L$ and outer radius $T$. The event $\mathcal A_\Theta(L,T)$ requires four alternating arms from the indicated faces of $\Theta$ to the inner square. It is determined outside the open square $D_L$. The additional bit $U_\Theta$ says whether the two open faces connect inside $\Theta$. Two comparisons with the reference square in that proposition couple two laws with the same bit. In the sector $U_\Theta=0$, both comparisons reverse the colors relative to the reference, so the two resulting face colors agree.

To bound the error for a rare input, we first couple the outer configurations up to their induced faces at $L$, using the coupling of the induced-face histories in the proof of \cite[Proposition~3.1]{GPS}. On the event of agreement we fill their common remaining domain identically, conditional on the common crossing bit. For an unmatched history we may additionally reveal everything outside $D_L$ before sampling its interior. For each exterior that can occur, the arm event is then decided. The only remaining condition on the independent colors in $D_L$ is its specified value of $U_\Theta$. The circuit proof of \eqref{log:eq:O-screen} applies for each fixed exterior because the two endpoints lie outside the screening circuit, and every path through the core can be rerouted on the circuit. For a closed crossing we interchange the two colors. This bounds the conditional mean of $W$ by $Cp$ even when the unmatched boundary has more than four faces. Equivalently one may couple the outer configurations first by their induced-face data and resample conditional on those data. In that coupling the choice of success reveals no core color.

If $|f|,|f'|\leq1$ and the two tests agree on a common interior with the same face labels, their matched contributions cancel. The two unmatched contributions are bounded by $Cp$ times the unmatched probability. Consequently
\begin{equation}\label{log:eq:O-weighted}
 \left|\mathbb E_\Theta[Wf]-\mathbb E_{\Theta^\prime}[W'f']\right|\le Cp(L/T)^{\delta_{\rm f}}
\end{equation}
for some $\delta_{\rm f}>0$. Here $\E_\Theta$ and $\E_{\Theta^\prime}$ denote expectations for the two laws conditioned on the four arms and their common crossing value, and $W'$ is the same function of the second core.

For a realizable charged state $c$ at radius $r$, set $L=16r$. Let $W_c$ indicate its underlying unmarked state in a fresh product filling of $D_r$, and let $p_c=\Prob(W_c)>0$. Choose one fixed frontier representative in each designated block. With outer faces $\Theta$, put
\[
 E_\Theta=\mathcal A_\Theta(L,T)\cap\{U_\Theta=0\},\qquad
 z_\Theta=\Prob_a(E_\Theta).
\]
Let $p_a^{\rm att}(c,\Theta)$ be the probability, with input $c$ and independent exterior colors, of reaching different open faces distinctly. On distinct attachment, planar duality supplies a closed crossing between the two closed faces. It separates the two open paths from the designated representatives, so it intersects every connected set containing both representatives, in particular $D_L$. Its two end segments and the two open paths give the required alternating arms. Thus
\begin{equation}
 p_a^{\rm att}(c,\Theta)=\frac{z_\Theta}{p_c}\E[W_cf_c\mid E_\Theta].
 \label{log:eq:O-source}
\end{equation}
Here $f_c$ is the indicator of distinct attachment of the two designated representatives. Its value is determined by the common interior and induced faces. The two designated roots are exchangeable for this test, which counts both face assignments. Applying \eqref{log:eq:O-weighted} with mean $p_c$, \emph{then} dividing by $p_c$, gives a uniform Cauchy estimate for $p_a^{\rm att}(c,\Theta)/z_\Theta$. Comparing separated reference faces at radii tending to infinity defines a bounded $H_r^a(c)$ and yields
\begin{equation}
 |p_a^{\rm att}(c,\Theta)-H_r^a(c)z_\Theta|
 \le Cz_\Theta(r/T)^{\delta_{\rm f}},\qquad 0\le H_r^a(c)\le C.
 \label{log:eq:O-L1}
\end{equation}
To see the Cauchy assertion, compare the two conditional expectations in \eqref{log:eq:O-source} for reference circuits at $T$ and $T^\prime\ge T$. Equation~\eqref{log:eq:O-weighted} bounds their difference, after division by $p_c$, by $C(r/T)^{\delta_{\rm f}}$. The same comparison with a reference circuit at $T^\prime\to\infty$ gives \eqref{log:eq:O-L1} for every four-face boundary at $T$.

\subsubsection{Exploration of the outer partition}
Choose $r\ll u\ll v\ll R$, with fixed buffers. We reveal the interface pieces in a fixed order.

Reveal the product configuration between $D_v$ and $D_R$, including the cut layer. From every interface edge crossing the inner boundary of this revealed region, trace the interface piece in the annulus between $u$ and $v$, stopping at its first visit to the inner cut or to the outer cut. If it encounters previously queried hexagons, follow the determined interface without resampling until the piece is completed or reaches new unqueried sites. The trace stops at the inner boundary, leaving the protected square unqueried. We order the finitely many starting edges and trace each piece once.

Success requires a revealed four-face circuit $\Theta_H$ enclosing the protected square, with its interior $D_{\Theta_H}\subset D_v$ unqueried. Equivalently, the circuit separates the inner square from the outer cut with exactly two open boundary arcs, the remaining two arcs closed. Use the boundary of the unqueried central component, with the usual simple-face extraction and the lattice buffer. Once this is certified, fill every other unqueried component outside $D_{\Theta_H}$, retaining the whole outgoing partition.

The four-face construction of \cite[Section~3, construction of faces preceding Proposition~3.1 and proof of Proposition~3.6]{GPS} gives this separator on $\mathcal A_4(u,v)\setminus\mathcal A_{5+}(u,v)$. On this event there are four crossing interface pieces, and consecutive pieces have neighboring hexagons in common: a strip separating their adjacent hexagons would carry a fifth disjoint arm. Their revealed neighboring hexagons surround the protected inner square and its central complementary component has four alternating faces. Additional returning interface pieces cannot enter that central component because its monochromatic face arcs cannot be crossed by a percolation interface, and its four color-changing entrances belong to the four crossing pieces. An additional piece entering through the protected inner boundary would be an additional crossing piece. Thus tracing the other outer-started pieces does not reveal the unexplored interior on this event. Fixed one-layer discrepancies are covered by the protected-square buffer.

\paragraph{The conditional filling law.}
Every next query and every stopping decision depends on the observed answers. For each history $H$, every filling of the remaining unqueried region gives the same history. Under a Bernoulli product law, the conditional law of that remaining region is therefore the original product law with the observed boundary colors. The absence of an extra arm guarantees success of the search. The observed history alone specifies the conditional filling law.

\paragraph{Eligible histories.}
The two open faces must each be attached through the now filled complement to the outer frontier, and the corresponding two outer blocks must be distinct. Keep a history in the charged measure only when both conditions hold. If the faces are joined outside, no charged input can survive through them. If one face fails to reach the outer frontier, there is likewise no charged output, even though $p_a^{\rm att}(c,\Theta_H)$ may be positive. 

For an eligible history, write $Z_H$ for the full outer partition obtained through its two separate open faces, with both corresponding blocks odd and every other block even. This is independent of the unfilled interior \emph{on the event that the two incoming odd blocks attach distinctly}. Every open access to that interior uses one of the two open faces. The faces themselves are connected boundary arcs. Hence distinct attachment cannot change any remaining outgoing even block or the partition of the filled complement. 

\begin{proposition}[Decomposition at a separating four-face domain]
\label{log:prop:O-stopping}
Let $\Lambda$ be the restriction of the history law to certified, eligible histories, so its total mass is the probability that both conditions hold. Then
\begin{equation}
 Q^a_{r,R}(c,\cdot)
 =\int p_a^{\rm att}(c,\Theta_H)\delta_{Z_H}(\cdot)\,d\Lambda(H)
   +\mathcal D^a_{r,R}(c,\cdot),
 \label{log:eq:O-stop}
\end{equation}
where $\mathcal D$ is positive and
\begin{equation}
 \sup_c\|\mathcal D^a_{r,R}(c,\cdot)\|_1
 \le C\alpha_4^a(r,R)(u/v)^{d_5}.
 \label{log:eq:O-stoperror}
\end{equation}
The constants are independent of the number of outgoing even blocks and of the realization probability of the incoming state.
\end{proposition}
\begin{proof}
Disintegrate the product collar law over the queried histories. Since the exploration stops before querying the interior, its conditional law is the product law there. On an eligible history each successful attachment produces $Z_H$, so the conditional charged output is the attachment probability times $\delta_{Z_H}$. On an ineligible certified history there is no charged output. All remaining charged histories form the positive remainder, proving \eqref{log:eq:O-stop}.

If charged survival occurs on a geometrically failed history, there are two distinct open crossing components and hence four alternating arms across the inner and outer buffered bands. If the middle band had four arms and no extra arm, the preceding certificate construction would succeed. Its exterior would be eligible because survival occurs. Therefore failure forces the extra-arm event there. Because the buffered bands are disjoint, we can bound their joint probability by
\[
 C\alpha_4^a(r,u)\alpha_{5+}^a(u,v)\alpha_4^a(v,R).
\]
Use \eqref{log:eq:O-extra} and quasi-multiplicativity to get \eqref{log:eq:O-stoperror}. 
\end{proof}

Set $N^a_{r,R}=\int z_{\Theta_H}\delta_{Z_H}\,d\Lambda(H)$. Its mass is at most $C\alpha_4^a(r,R)$. To verify this, take one realizable input with separated macroscopic open arcs. By arm extension the reference state satisfies $H_r^a(c_*)\ge c>0$. For $r/u$ small, \eqref{log:eq:O-L1} makes its good attachment probability at least $(c/2)z_{\Theta_H}$ on every history. The four-arm bound for the total charged survival of $c_*$ then bounds $N$. The finite range of shorter ratios is absorbed in the constant.

Apply \eqref{log:eq:O-L1} in \eqref{log:eq:O-stop}. For logarithmically equally spaced $r,u,v,R$, reducing the exponent slightly to accommodate fixed buffers gives
\begin{equation}
 Q^a_{r,R}=H_r^a\otimes N^a_{r,R}+\mathcal R^a_{r,R},\qquad
 \|\mathcal R^a_{r,R}\|_{1\to1}
 \le C\alpha_4^a(r,R)(r/R)^\delta,
 \label{log:eq:O-factor}
\end{equation}
for some $\delta>0$. 

\subsubsection{Normalization by a four-arm source}
Fix a microscopic seed $\sigma_a$ at radius $r_*=O(a)$,
with two separated open branches and two closed separators and propagate it to the input cut by setting
\begin{equation}
 m_r^a=\sigma_a Q^a_{r_*,r}.
 \label{log:eq:O-entrance}
\end{equation}
The measure $m_r^a$ carries the mass of seed configurations surviving to radius $r$. Extending the four separated arms to the outer scale, we obtain
\begin{equation}
 c\alpha_a(r)\le\|m_r^a\|_1\le C\alpha_a(r).
 \label{log:eq:O-seedmass}
\end{equation}
Set $H_{*,r}^a=m_r^a(H_r^a)$.

Apply the row-uniform factorization \eqref{log:eq:O-factor} to $m_r^a$. Positivity and \eqref{log:eq:O-seedmass} immediately give
\begin{equation}
 \left\|\sigma_a Q^a_{r_*,R}-H_{*,r}^aN^a_{r,R}\right\|_1
 \le C\alpha_a(r)\alpha_4^a(r,R)(r/R)^\delta.
 \label{log:eq:O-seedcalibration}
\end{equation}
The bounds $H_{*,r}^a\asymp\alpha_a(r)$ can also be checked without a new limit interchange. The upper bound follows from boundedness of $H_r^a$ and \eqref{log:eq:O-seedmass}. For the lower bound, take $R/r$ sufficiently large in \eqref{log:eq:O-seedcalibration}. The left source has total mass at least $c\alpha_a(R)$, whereas the error is at most a small fixed multiple of $\alpha_a(R)$ by quasi-multiplicativity. Since $\|N^a_{r,R}\|_1\le C\alpha_4^a(r,R)$, it follows that
\[
 H_{*,r}^a\ge c'\frac{\alpha_a(R)}{\alpha_4^a(r,R)}\ge c''\alpha_a(r).
\]
Define
\begin{equation}
 \nu_r^a=\frac{m_r^a}{\alpha_a(r)},\qquad
 h_r^a=\frac{\alpha_a(r)H_r^a}{H_{*,r}^a}.
 \label{log:eq:O-normalization}
\end{equation}
The masses $\|\nu_r^a\|_1$ are bounded above and below, $h_r^a$ is uniformly bounded and nonnegative, and $\nu_r^a(h_r^a)=1$.

From \eqref{log:eq:O-seedcalibration},
\[
 N^a_{r,R}
 =\frac{\alpha_a(R)}{H_{*,r}^a}\nu_R^a
   +O_{\rm var}\!\left(\alpha_4^a(r,R)(r/R)^\delta\right).
\]
Insert this in \eqref{log:eq:O-factor} and divide by $\lambda^a_{r,R}\asymp\alpha_4^a(r,R)$. This proves
\begin{equation}
 \left\|\frac{Q^a_{r,R}}{\lambda^a_{r,R}}
       -h_r^a\otimes\nu_R^a\right\|_{1\to1}
 \le C(r/R)^\delta.
 \label{log:eq:O-chargedmix}
\end{equation}
Take $\delta_C=\delta>0$.

\paragraph{Exact compatibility.}
By \eqref{log:eq:O-entrance} we have
$\nu_r^aQ^a_{r,R}=\lambda^a_{r,R}\nu_R^a$.
For the column identity use the source-ratio expression, where
$\Theta_S$ is a regular separated reference face circuit at radius $S$,
\[
 h_r^a(c)=\alpha_a(r)\lim_{S\to\infty}
    \frac{p_a^{\rm att}(c,\Theta_S)}{p_a^{\rm att}(\sigma_a,\Theta_S)}.
\]
At fixed $a,r,R$, the state set at $R$ is finite, and distinct attachment to the remote reference forces charged survival to $R$. Hence $p_a^{\rm att}(c,\Theta_S)=Q^a_{r,R}p_a^{\rm att}(\cdot,\Theta_S)(c)$ and the finite sum passes through the limit. Thus
\begin{equation}
 Q^a_{r,R}h_R^a=\lambda^a_{r,R}h_r^a.
 \label{log:eq:O-harmonic}
\end{equation}
Together with $\nu_R^a(h_R^a)=1$, the two exact identities prove composition of the rank-one family. 

\subsubsection{The neutral transition kernel}
Suppress the mesh superscript. Set $e_r=\nu_rJ_r$.  The seed can be chosen so that its artificial join
is realized by changing the seed coloring and has no third open block to cross.  Consequently
this reference contrast propagates to realizable neutral rows, although the
auxiliary algebra allowed more general formal joins. The intertwiner gives
\[
 e_rP_{r,R}=\lambda_{r,R}e_R,\qquad \|e_R\|_1\le C.
\]
A fixed left--right crossing test $0\le\varphi_R\le1$ satisfies $e_R(\varphi_R)\ge c>0$. To see this, extend the seed's two open components to the left and right arcs, and its closed separator across the other two arcs, so that adding the artificial join changes the crossing from zero to one. Separation and fixed-buffer RSW give event mass $c\alpha_a(R)$ before the normalization in $\nu_R$. 

Theorem~\ref{log:thm:Klift} gives, on zero-mass neutral rows,
\begin{equation}
 P_{r,s}=L_{r,s}J_s+E_{r,s},\qquad
 \|L_{r,s}\|\le C\lambda_{r,s},\quad
 \|E_{r,s}\|\le C\lambda_{r,s}(r/s)^\zeta.
 \label{log:eq:O-lift}
\end{equation}
By Lemma~\ref{log:lem:Kthrough}, with at most one open through-component the output of a zero-mass row is zero. With exactly two through-components its output is a scalar times join-minus-separate, so it has a lift to realizable charged states. Three or more through-components give the remainder, controlled by six arms. We can therefore apply \eqref{log:eq:O-chargedmix} to the lifted rows. The remainder still has total mass zero. We realize the lift by closing the protected core and placing one odd mark on
each of the two sampled through-components.  Thus the charged estimate
applies even if a neutral input was formally enlarged.  

Let $\ell_{r;s}=\lambda_{r,s}^{-1}L_{r,s}h_s$. Propagating \eqref{log:eq:O-lift} to $R$ gives
\begin{equation}
 \left\|\lambda_{r,R}^{-1}P_{r,R}|_{V_r^{0,*}}
       -\ell_{r;s}\otimes e_R\right\|
 \le C\big[(s/R)^\delta+(r/s)^\zeta\big].
 \label{log:eq:O-neutralapprox}
\end{equation}
Here the $E$ term is propagated using the \emph{zero-mass four-arm bound}
$\|P_{s,R}|_{V_s^{0,*}}\|\le C\lambda_{s,R}$.

Compare \eqref{log:eq:O-neutralapprox} at intermediate radii $s,t$, test by the same $\varphi_R$, and then send $R\to\infty$ at fixed mesh. The detecting bound yields
\[
 \|\ell_{r;s}-\ell_{r;t}\|
 \le C\big[(r/s)^\zeta+(r/t)^\zeta\big].
\]
Thus $\ell_r=\lim_{s\to\infty}\ell_{r;s}$ exists in norm.  Balancing the two powers by
\[
 \log(s/r)=\frac{\delta}{\delta+\zeta}\log(R/r)
\]
proves
\begin{equation}
 \left\|\frac{P^a_{r,R}|_{V_r^{0,*}}}{\lambda^a_{r,R}}
       -\ell_r^a\otimes e_R^a\right\|
 \le C(r/R)^{\delta_E},\qquad
 \delta_E=\frac{\delta\zeta}{\delta+\zeta}>0.
 \label{log:eq:O-neutralmix}
\end{equation}

We now prove the compatibility identities. Apply \eqref{log:eq:O-neutralmix} to $e_r$ and use its exact propagation and the detecting test to obtain $\ell_r(e_r)=1$. Compare $P_{r,T}=P_{r,R}P_{R,T}$ at a common remote target $T$ to get $P_{r,R}\ell_R=\lambda_{r,R}\ell_r$. Finally apply the two mixing estimates to $J_rP_{r,R}=Q_{r,R}J_R$ and test at the same remote boundary to get $J_r\ell_r=h_r$. All differences reduce to a scalar multiple of the uniformly detected $e_R$. The remainders tend to zero. This proves the normalization and compatibility in Theorem~\ref{log:propagation}.

\paragraph{Using circular cuts.}
The mixing estimates can be transferred from square cuts to disk cuts by inserting square buffers. For example, for $R>8r$ factor
\[
 Q^a_{B_r,B_R}
 =Q^a_{B_r,D_{2r}}Q^a_{D_{2r},D_{R/2}}Q^a_{D_{R/2},B_R}.
\]
Apply Theorem~\ref{log:propagation} to the middle factor. Define the incoming disk column by propagating $h^a_{2r}$ through the first buffer and dividing by $\lambda^a_{r,2r}$. Define the outgoing disk row by propagating $\nu^a_{R/2}$ through the last buffer and dividing by $\lambda^a_{R/2,R}$. The fixed-ratio factors have uniformly bounded normalized norms. The errors consequently retain a positive power of $r/R$.

These definitions agree with the microscopic-seed and remote-reference definitions made directly at disk cuts. In particular, normalization $\nu_r^a h_r^a=1$ follows by propagating the seed through the first buffer, and exact compatibility follows from the Markov property and the remote-reference limit. The neutral argument is the same on the zero-mass subspace, using its four-arm norm bound.  Hence disk cuts may be used below, without changing the insertion. They are useful for rotations of the source.
The buffers above require only a fixed minimum number of lattice spacings at the inner cut. Choosing $C_0$ to accommodate them gives the asserted mesh range for long annuli. On bounded ratios $1<t/s\le 8$, separation and fixed-ratio extension give $\lambda^a(s,t)\ge c>0$. The kernel and projection bounds then give both estimates with a uniform constant, since $(s/t)^{\delta_C}$ and $(s/t)^{\delta_E}$ are bounded below on this interval.
\subsection{Normalization by the scalar field}\label{log:sec:calibration}
Translate the center to zero. Use a fixed two-density probe outside $B_d$ by placing its roots at $-2d,2d$ and multiplying its normalized completion by $d^{2x}$. Denote the resulting neutral test by $\phi_d^a$. The two root arms cross disjoint disks, so their independent probabilities bound $\|\phi_d^a\|_\infty$ by a constant at small mesh. We also need this probe to detect the difference between a join and a separation. For the seed defining $\nu_d^a$, separated-arm extension implies
\begin{equation}\label{log:eq:detect}
 0<c\le t_d^a:=e_d^a(\phi_d^a)\le C.
\end{equation}
For the lower bound, attach one external root to each of the two seed components, keeping them distinct until the artificial join. By RSW and separated-arm extension this event has mass at least a fixed multiple of the seed four-arm probability times the two root-arm probabilities. Dividing by the seed and density normalizations leaves the positive lower bound in \eqref{log:eq:detect}. The upper bound for the completion is that of \cite[Theorem~10.1(iii) and (15.2)]{StressPaper}.

Evaluating the three-point function \eqref{eq:scalar-threepoint} at these roots fixes the continuum normalization
\begin{equation}\label{log:eq:Ad}
 A_d:=\langle\Eo(0),\phi_d\rangle
 =2^{-5/12}C_\circ d^{-y}>0.
\end{equation}
At each mesh define the bounded reference rows
\begin{equation}\label{log:eq:references}
 \mathcal E_d^a=A_d\frac{e_d^a}{t_d^a},\qquad
 \mathcal C_d^a=A_d\frac{\nu_d^a}{t_d^a}.
\end{equation}
They satisfy $\mathcal C_d^aJ_d=\mathcal E_d^a$ and have norms at most $Cd^{-y}$.

\begin{lemma}[Scalar alignment in the complete neutral norm]\label{log:lem:scalaralign}
For $s<cd$ and $\delta_0=\min\{\delta_E,11/15\}$,
\begin{equation}\label{log:eq:scalaralign}
 \limsup_{a\downarrow0}\|R_s^{a,D}-\mathcal E_d^a\|_{\var}
 \le Cd^{-y}(s/d)^{\delta_0}.
\end{equation}
For each fixed $d<D$,
\begin{equation}\label{log:eq:cutratio}
 \lambda^a(d,D)\frac{t_D^a}{t_d^a}
 \longrightarrow\frac{A_D}{A_d}=(d/D)^y.
\end{equation}
\end{lemma}
\begin{proof}
At a cut $cs$ around the source, $R_s=s^{-y}\zeta_sP_{cs,d}$, where
$\zeta_s=\mu_{cs}-\nu_{B_s}^{cs}$ has mass zero and norm at most two. Apply \eqref{log:eq:Emix}. Subtracting the same row's value on $\phi_d^a$ times $e_d^a/t_d^a$ gives
\[
 \limsup_a\left\|R_s-
 R_s(\phi_d^a)\frac{e_d^a}{t_d^a}\right\|_{\var}
 \le Cd^{-y}(s/d)^{\delta_E}.
\]
The fixed-$s$ mesh limit of $R_s(\phi_d^a)$ exists. Its difference from $A_d$ is at most
$Cd^{-y}(s/d)^{11/15}$ by \eqref{log:eq:RCauchy} and the bounded probe. This proves \eqref{log:eq:scalaralign}.

Filling the annulus between the cuts gives the identity $R_s^{a,B_d}P_{d,D}^a=R_s^{a,B_D}$. Insert \eqref{log:eq:scalaralign} on the two sides and test by $\phi_D^a$. Use \eqref{log:eq:Ecompat} and \eqref{log:eq:detect}. For each fixed $s,d,D$ take the mesh upper limit, and then send $s\downarrow0$. The errors vanish and give \eqref{log:eq:cutratio}. 

\end{proof}

\subsection{Scale invariance of source amplitudes}\label{log:sec:amplitudes}
We determine how much a density pair contributes to the leading direction of each annular kernel. Exact scale independence matters because the number of annuli grows logarithmically.

\subsubsection{Connections at fixed radii}
We shall test the same coloring at several radii. At an inner cut we may ask whether two marked clusters are still distinct and whether each reaches the cut. At an outer cut we may ask whether they have joined, and a distant pair of density marks may test the resulting connection. A new, independent coloring is used only when the experiment calls for a reset.

Fix finitely many point marks and deterministic cuts. A connection may be tested in the plane, in the interior of a cut, or in the collar between cuts. Its ends can be marks, positive-radius targets, or specified boundary arcs. An arc used as a target records contact; wiring an arc also identifies its open contacts. We use disks, squares and regular deformations of these configurations. In a fixed family the incidence and wiring of the arcs are fixed, the smooth pieces vary in $C^2$ charts, and the finitely many corners have angles bounded away from $0$ and $2\pi$ on compact subfamilies. Distinct cuts used as the boundaries of a collar, distinct targets in a connection test, and roots and cuts are separated. We call a finite list of these data and connection decisions a \emph{template}. Boolean combinations of the decisions include nonconnections and first mergers between successive cuts. A point mark carries the normalization $\pi_a^{-1}$ of Section~\ref{sec:setting} whenever the event requires an open arm from that mark across a fixed disk of its own.

\begin{lemma}[Connections of marked points at fixed radii]\label{log:lem:N-regular-history}
For each event in such a template that requires an arm from each of its $m$ density roots, the probability divided by $\pi_a^m$ has a mesh limit. This includes finite products for independent resets, with the point normalizations counted in the copies where the marks occur. The limits are continuous in the separated data, and convergence is uniform on compact subfamilies. Rotations preserve the limiting weights. Dilating the entire configuration by $\lambda>0$ multiplies a weight with $m$ density roots by $\lambda^{-mx}$.
\end{lemma}

\begin{proof}
\emph{Connections at positive scales.}
First replace each point by a disk of fixed positive radius and wire its cells open. We read the connections in each test domain from the portion of the original sample lying in that domain. To include the wiring, make a graph of the labeled targets: a sampled cluster supplies an edge when it touches two targets, counting an incident cell at a wired set. Splitting a path at its visits to the wired sets shows that a chain of edges describes precisely a connection after wiring \cite[Section~11.1]{StressPaper}. Only wired targets may be intermediate vertices of the chain. In particular, to test whether two clusters reach a frontier separately, we test each for contact with the frontier and test their mutual connection in the original wiring. Making the whole frontier a single wired block in this last test would join the very clusters we want to distinguish.

We explain why these tests converge in one sample, including when their domains overlap. Use the common coupling of the quad-crossing configurations and interface loops of \cite[Section~4.2, Remark~4.17 and Theorem~7.1]{CCK}. In a bounded simply connected piecewise smooth domain, Theorem~7.1 of that work matches the clusters of diameter above a fixed positive threshold in probability, in Hausdorff distance. Its clusters are the components obtained \emph{after restriction} to the domain, so a path that travels outside the cut cannot supply an edge inside it. For separated targets we can take the threshold smaller than their separation. For an open target, meeting a slightly smaller target is a lower test and meeting a slightly larger one is an upper test. The matching decides these buffered tests in the limit: one may choose the buffer widths at continuity values of the distances from the limiting clusters to the targets. There are almost surely only finitely many clusters above the threshold. For a boundary arc we take the buffered targets to be thin neighborhoods on the domain side; the side estimate below compares near contact to contact with the arc itself. We use the same coupling for each of the finitely many domains. Arm and circuit indicators in fixed smooth annuli, including arms landing on specified arcs, also converge in probability in this coupling \cite[Lemma~2.9 and Remarks~2.11--2.12]{GPS}.

Here is the boundary estimate which allows the buffers to be removed. Set aside disks of radius $u$ about the finitely many corners and arc endpoints, and take a buffer of width $h\ll u$ on each remaining smooth piece. A change of a macroscopic contact near one of the excluded points requires a sampled arm from that disk to a fixed distance. A sequence of disjoint annuli with fixed radius ratio separates the two scales, so the RSW circuit bound makes this probability tend to zero with $u$. Away from these disks, cover a displaced side by $O(h^{-1})$ tiles and move it by one tile at a time. If extending a wired target gains a connection, the newly attached open component previously avoided the target. Its path toward the other target therefore has a closed separator on either side. If removing a tile from the allowed domain breaks a connection, the two surviving open branches reach the tile from distinct components. A closed arm must run between them, since an open crossing between the branches would restore their connection. These are three sampled arms on the domain side of the cut. The same comparisons apply when a cluster is tested for contact with an unwired target: stop the path at its first contact. A whole frontier used only as a target may be covered by finitely many arcs in this manner. The side comparison for quadrilateral crossings is detailed in \cite[Appendix~A, Lemmas~A.1--A.2]{SS}, and the corresponding target comparison in \cite[Section~11.1]{StressPaper}.

At fixed $u$ the three arms run from scale $O(h)$ to a positive distance depending only on the separated geometry and $u$. The half-plane three-arm bound, applied in boundary charts as in \cite[Sections~4 and~11.1]{StressPaper}, bounds the sum over tiles by $C_{u,\xi}h^{1-\xi}$ for any sufficiently small $\xi>0$ \cite[Theorem~3]{SmirnovWerner}. A closed separator for a lost connection lies between the open branches, while the separators for a gained contact lie alongside a branch that avoided the wired bank. Thus the assigned boundary color cannot supply any of these three arms. Taking first the mesh limit, then $h\downarrow0$ and finally $u\downarrow0$ proves stability under the small displacements used above. It also permits inward and outward approximations of a moving regular domain by fixed ones. In the plane we first work inside a large box: a connection between bounded targets that needs to leave the box entails an arm from a fixed enclosing circle to that box. Its probability tends to zero as the box grows.

\emph{Connections confined to a collar.} A collar has a hole. To apply the simply connected cluster-matching theorem, we open the collar in two different places and record where a path can pass from one opened domain to the other. Choose two disjoint, positively separated thin closed strips joining the inner to the outer boundary of the collar. Deleting either strip opens the collar into a simply connected domain. Between the two strips choose a finite union of smooth transverse arcs separating them in the collar (for example, the two sides of a slightly wider strip around the first one). These arcs lie in the overlap of the two opened domains and have positive distance from both deleted strips. Cover them by $O(h^{-1})$ little disks of radius $h$. Choose a fixed threshold $b>0$ smaller than one quarter of both this distance and the separation of the two targets under test, at a continuity value of cluster diameters in the two opened domains.

In each opened domain keep the clusters of diameter above $b$ and record which targets and covering disks each cluster meets. Link clusters from different domains when both meet the same covering disk. At fixed $h$ the preceding cluster matching and boundary comparison apply to this finite incidence graph. For a target on an original boundary, its portion in a chart is an arc or a finite union of arcs; choose the strip ends transversely and use the endpoint comparison at the new corners. Disk radii may be varied in $(h,2h)$ to use continuity values while maintaining the cover. Every sampled path between the targets is represented in this graph. A path avoiding one strip stays in one opened domain. Otherwise, list its visits to the strips, grouping successive visits to the same strip. Between the last visit in one group and the first in the next, the path crosses a separating arc. Switch domains there. Each resulting piece visits a strip and reaches a separating arc, so it belongs to a cluster of diameter above $b$, including the first and last pieces.

Conversely, a false connection in this graph would require two distinct clusters in the original collar to meet the same covering disk and both extend a distance at least $b/3$ from it. Away from the ends of the separating arcs this requires four alternating arms: the two open branches are separated on both sides by closed branches as long as their components remain distinct. With endpoint disks of radius $u$ removed, the outer arm scale can be chosen to be a fixed positive number smaller than $b/3$ and the distance to the collar boundary. The bulk four-arm exponent $5/4$ bounds the sum over the covering disks by $C_{u,b,\xi}h^{1/4-\xi}$ for $0<\xi<1/4$ \cite[Theorem~4]{SmirnovWerner}. Within the endpoint disks even a single such cluster requires an arm from scale $O(u)$ to scale $b/3$. Thus the probability of a false link between distinct original components tends to zero, first in $h$ and then in $u$. This recovers connections in the collar using only restricted clusters in simply connected domains. In all these approximations, the probability of an error in the whole finite list is at most the sum of the individual error probabilities. Its joint law, and hence the probability of any Boolean combination, converges.

\emph{Restoring the point marks.}
Choose disjoint disks $B(q_i,d_i)$ about the $m$ roots, inside every test domain involving that root and away from the cuts and the other targets. Let $A_i$ require an open arm from the lattice root to the boundary of its disk and put $A=\bigcap_i A_i$. For the event $E$ in the statement, $E\subset A$. Independence in the root disks and the one-arm ratio of \cite[(11.3)]{StressPaper} give
\[
 \frac{\Prob_a(E)}{\pi_a^m}
   =\left(\prod_{i=1}^m\frac{\Prob_a(A_i)}{\pi_a}\right)\Prob_a(E\mid A),
 \qquad
 \prod_{i=1}^m\frac{\Prob_a(A_i)}{\pi_a}\longrightarrow\prod_{i=1}^m d_i^{-x}.
\]
It remains to compare the conditional probability with one involving only positive radii.

Let $E_t$ record the same decisions after wiring $B(q_i,t)$ in place
of each root, with $8t<\min_i d_i$. All paths are read in their
specified domains on one sample. On $A$, an open circuit surrounding
each wired disk inside $B(q_i,d_i/2)$ meets the corresponding root
arm. A passage through the wired disk can be rerouted on that circuit,
and a path ending on the disk can be continued to the root. These
replacements stay in every test domain containing the root. The same
circuits therefore preserve the whole list, including nonconnections.
Writing $O_i(t)$ for the existence of such a circuit gives
\[
 \Prob_a(E\mathbin\triangle E_t\mid A)
 \le\sum_i\Prob_a(O_i(t)^c\mid A_i)
 \le\sum_i\Prob_a(O_i(t)^c).
\]
The last inequality is Harris--FKG. Independent annuli of fixed
radius ratio and RSW make the mesh upper limit of the sum tend
to zero as $t\downarrow0$. This is the local circuit comparison of
\cite[Lemma~11.1]{StressPaper}; the joint positive-scale tests needed
for the present templates were proved above.

For $0<\varepsilon<t/2$, let $H_\varepsilon$ require a sampled arm from radius $\varepsilon$ to radius $d_i$ about every $q_i$. Camia's coupling, applied independently in the disjoint root disks, compares the laws conditioned on $A$ and on $H_\varepsilon$ \cite[Lemma~2.1 and Remark~2.2]{Camia}. Except on an event whose mesh upper probability tends to zero with $\varepsilon$ at fixed $t$, the two samples agree outside common open circuits inside the disks of radius $t$. All the cells that can then differ are filled when evaluating $E_t$. Thus we may replace $\Prob_a(E_t\mid A)$ by
\[
 \frac{\Prob_a(E_t\cap H_\varepsilon)}{\Prob_a(H_\varepsilon)}
\]
with that same error. The arm indicators in this ratio are read in the original colors before wiring. At fixed $\varepsilon,t$, the joint positive-scale limit above applies to the numerator, and the denominator has a positive limit by RSW and independence. Given any error tolerance, first choose $t$ to make the wiring error small and then choose $\varepsilon$ to make the coupling error small. The resulting ratio has a limit and approximates $\Prob_a(E\mid A)$ to that tolerance in mesh upper limit. This proves convergence of the normalized probability.

\emph{Merger observations and changes of scale.}
For two labels to survive separately to a cut, each must reach it and their mutual connection in its interior must fail. Their first merger between that cut and the next is the intersection of separate survival at the first cut with their connection inside the next one. This description tests the same coloring twice, so a subsequent observation can be included in the joint list without assigning it an independent coloring. For an artificial join, we identify the two named vertices in the connection graph before reading the observation. For an independent reset we instead multiply the merger probability by the unmarked observation probability. These rules explain how the fixed-radius limits enter the distant probes in Lemma~\ref{log:lem:amplitude}, the numerator and denominator in \eqref{log:eq:MrawN}--\eqref{log:eq:MrawD}, and the merger rows tested in \eqref{log:eq:mergerpacket}. Division by a pair probability uses its positive normalized limit at fixed separation \cite[Corollary~14.2]{StressPaper}. Positivity of the denominator of the two-buffer ratio is established in Lemma~\ref{log:lem:Mratio} below.

The fixed-root lemma of Paper~I allows a prescribed finite family of closed circuits in annuli disjoint from private root disks. Merger and attachment decisions in overlapping domains here use the preceding joint construction with their actual cuts and labels. The same comparisons hold along a sequence of templates converging to separated data. We can choose common root radii along the sequence. At each fixed buffer width, test a positive connection first in a slightly smaller limiting domain with smaller targets, then in a larger one with larger targets. The moving connection indicator lies between the two. By the preceding arm bounds their disagreement probability tends to zero as the offsets shrink. We make this comparison for each positive decision before taking complements or intersections. Thus the lattice weights along the sequence converge to the weight of its limiting template. To see continuity of the continuum weight, approximate the $j$th template by a mesh smaller than $1/j$ with weight error at most $1/j$, using the fixed-template convergence. This sequence has the same limit. On a compact family any sequence has a converging subsequence, so the same argument also proves uniformity. Finally, the positive-scale laws are rotation and dilation invariant \cite[Theorem~9.5]{CCK}. A template with no point roots has only the positive-scale probabilities. When roots are present, dilation changes their fixed radii to $\lambda d_i$, so the product of one-arm factors acquires precisely $\lambda^{-mx}$.
\end{proof}

By a packet we mean a signed local row, here specified by a finite linear combination of these connection experiments. Suppose that a packet at $c_\zeta r$ is given by dilating one such fixed configuration and has uniformly bounded variation as $a/r\to0$. We allow two cases, a neutral row of total mass zero and a row carrying two odd blocks. Its pairing after propagation to a far probe, multiplied by $r^{-y}$, then has dilation degree $-y$ because the probe has its factor $D^{2x}$, and the pair's source normalization is the ratio to $p_a$.
Only the packets in Sections~\ref{log:sec:endpoint} and~\ref{log:sec:alignment} will be used in the final theorem.

\begin{lemma}[Normalization by distant density marks]\label{log:lem:amplitude}
For a neutral packet $\zeta_r^a$ as above, the scalar
\begin{equation}\label{log:eq:neutralamplitude}
 a_{\zeta,r}^a(d)=r^{-y}\lambda^a(c_\zeta r,d)
       \zeta_r^a(\ell_{c_\zeta r}^a)\frac{t_d^a}{A_d}
\end{equation}
has a mesh limit $b_\zeta$ independent of the scale $r$ and the output cut $d$. For a charged packet $c_r^a$, the corresponding scalar is
\begin{equation}\label{log:eq:chargedamplitude}
 a_{c,r}^a(d)=r^{-y}\lambda^a(c_c r,d)
       c_r^a(h_{c_c r}^a)\frac{t_d^a}{A_d},
\end{equation}
and has a similarly scale-independent limit $b_c$. This assertion is uniform on each fixed regular compact template family. A rotation of a disk-based template leaves its coefficient unchanged.
\end{lemma}
The reference direction in the far-probe argument is supplied in the full norm by Lemma~\ref{log:lem:scalaralign}.
\begin{proof}
Consider the neutral case first. Complete the propagated row at a far radius $D$ by $\phi_D^a$, and denote its fixed-$r,D$ mesh limit by
\[
 F_{\zeta,r}(D)=\lim_{a\downarrow0}
 r^{-y}\zeta_r^a P_{c_\zeta r,D}^a\phi_D^a.
\]
This limit is a finite combination of the regular history probabilities just described. Mixing and the bounded probe give
\begin{equation}\label{log:eq:farapprox}
 \limsup_a\left|a_{\zeta,r}^a(D)-\frac{F_{\zeta,r}(D)}{A_D}\right|
 \le C_\zeta(r/D)^{\delta_E}.
\end{equation}
The coefficient's exact cut ratio is $\lambda^a(d,D)t_D^a/t_d^a$. After division by the corresponding $A$ ratio, \eqref{log:eq:cutratio} shows that
$a_{\zeta,r}^a(D)-a_{\zeta,r}^a(d)\to0$ for fixed $r,d,D$. All these coefficients are bounded, by mixing normalization and the packet norm.
Apply \eqref{log:eq:Emix} before the probe. Use the exact native compatibility and Lemma~\ref{log:lem:scalaralign}. Fixed template sizes are absorbed in $C_\zeta$.

For two large far radii, \eqref{log:eq:farapprox} and this cut comparison show that
$F_{\zeta,r}(D)/A_D$ is Cauchy as $D\to\infty$. They also show that the original scalar \eqref{log:eq:neutralamplitude} has that limit as $a\downarrow0$. Call it $b_\zeta(r)$. The ratio is scale invariant because the numerator and denominator have the same dilation degree, namely $-y$. Indeed,
\[
 F_{\zeta,\lambda r}(\lambda D)=\lambda^{-y}F_{\zeta,r}(D),
 \qquad A_{\lambda D}=\lambda^{-y}A_D.
\]
Taking $D\to\infty$ proves $b_\zeta(\lambda r)=b_\zeta(r)$, so the same coefficient applies at every $r$.

For a charged packet, use
\[
 F_{c,r}(D)=\lim_a r^{-y}c_r^aQ_{c_c r,D}^aJ_D\phi_D^a.
\]
The product $\nu_D^aJ_D\phi_D^a=t_D^a$ is the same detector. The error in \eqref{log:eq:farapprox} is now $C_c(r/D)^{\delta_C}$. The join-minus-separate test is a difference of two finite marked connectivity rules, so its fixed-scale limit belongs to the same test class. For the density source it equals the normalized probability that the two central roots belong to different global clusters and attach to the two distant density roots separately. The argument just given applies unchanged.

The coefficient does not depend on the chosen regular detecting probe. Indeed, \eqref{log:eq:scalaralign} places both calibrated probes in the direction $e_d$, so the ratio compares them to the same scalar coefficient. Rotating the template rotates such a probe, while the scalar reference is rotationally covariant. This proves the rotation assertion. The fixed-scale root limits and all errors are uniform on a fixed compact template family, proving the final uniformity assertion.

\end{proof}

\subsection{Two clusters surviving to the observation circle}\label{log:sec:endpoint}
Choose once and for all $c>1$ sufficiently large, and put $r_0=cr$. At that initial cut, let $n_r^a,c_r^a$ be the neutral and charged parts of the pair row, including division by $p_a$ but not $r^{-y}$. Thus $n_r^a\ge0$, $c_r^a\ge0$, and
\begin{equation}\label{log:eq:initialbounds}
 \|n_r^a\|+\|c_r^a\|\le C,\qquad
 n_r^a\one+c_r^aw_{r_0}^a=1.
\end{equation}
The bound follows by extracting the two disjoint local root-arm probabilities before division by $p_a$. RSW joining bounds $p_a$ below by a fixed multiple of their product. The equality partitions global root connection into an inner merger and eventual merger from the surviving marked state.

Let $b_\Phi$ be the coefficient in Lemma~\ref{log:lem:amplitude} for the row $c_r^a$. Charged mixing gives
\begin{equation}\label{log:eq:chargedalign}
 \limsup_{a\downarrow0}
 \|r^{-y}c_r^aQ_{r_0,d}^a-b_\Phi\mathcal C_d^a\|_{\var}
 \le Cd^{-y}(r/d)^{\delta_C}.
\end{equation}
Indeed its projected part is $a_{c,r}^a(d)\mathcal C_d^a$, whose scalar coefficient tends to $b_\Phi$ for every fixed $r,d$. Subtract the same reference row at $r$ and $br$ to obtain \eqref{log:eq:oddmain}.

The compensating neutral term enters through the bounded map
\begin{equation}\label{log:eq:tailmap}
 \mathcal T_d(v)=(-[v w_d]\mu_d,\ v),\qquad \|\mathcal T_d(v)\|\le2\|v\|.
\end{equation}
Its first coordinate is neutral and its second is charged. Thus \eqref{log:eq:chargedalign} also proves convergence of the charged tail \emph{together with} its compensating neutral term to the common reference
$ b_\Phi\mathcal T_d(\mathcal C_d^a)$, with the same norm estimate.
The bound on $\mathcal T_d$ follows from $0\le w_d\le1$.

\subsection{The logarithm from the first merger}\label{log:sec:conversion}
The exact centered pair decomposition is
\begin{equation}\label{log:eq:physicaldecomp}
 \mathsf Q_r^d
 =\iota r^{-y}\bigl[(n_r-(n_r\one)\mu_{r_0})P_{r_0,d}
                         +c_r\widehat B_{r_0,d}\bigr]
   +\mathcal T_d(r^{-y}c_rQ_{r_0,d}).
\end{equation}
Substitute \eqref{log:eq:Bhat} and
$1=n_r\one+c_rB_{r_0,d}\one+c_rQ_{r_0,d}w_d$
from \eqref{log:eq:initialbounds} to verify it. Both the marked tail and its compensation occur in this identity.

For every $s<t$ define
\begin{equation}\label{log:eq:gamma}
 \gamma^a(s,t)=
 \frac{\nu_s^a\widehat B_{s,t}^a\ell_t^a}{\lambda^a(s,t)}.
\end{equation}
Its exact cocycle and local bound are
\begin{equation}\label{log:eq:gammaadd}
 \gamma^a(s,u)=\gamma^a(s,t)+\gamma^a(t,u),\qquad
 |\gamma^a(s,t)|\le C\quad(1<t/s\le2).
\end{equation}
They follow from \eqref{log:eq:cocycle}, \eqref{log:eq:Ccompat}--\eqref{log:eq:Ecompat}, and the bounded conversion. The output after $\widehat B$ has mass zero, so the neutral harmonic-column identity applies.

The fixed-scale continuum coefficient exists and satisfies
\begin{equation}\label{log:eq:gammalog}
 \lim_{a\downarrow0}\gamma^a(s,t)=\chi\log(t/s).
\end{equation}
For the next ratio only, write $\gamma_a(r,R)=\gamma^a(r,R)$,
$\lambda^a_{r,R}=\lambda^a(r,R)$, and use square cuts. The disk-buffer
transfer proved above applies unchanged.

Take $s<r<R<t$, with substantial buffers $s\ll r$ and $R\ll t$. At the inner cut $D_s$, choose a deterministic source $\sigma_s^a$ whose frontier has two macroscopically separated open arcs, each internally connected, separated by closed arcs. These two blocks are odd. It is a frontier state realized by two open caps and a closed separating interior. At $D_t$, let $\varphi_t^a\in\{0,1\}$ test connection between two separated, fixed-fraction left and right boundary arcs.

Choose the templates with the separated extension used in Theorem~\ref{log:propagation}. Then, uniformly for sufficiently fine meshes,
\begin{equation}
 \sigma_s^a h_s^a\ge c_0,
 \qquad e_t^a(\varphi_t^a)\ge c_0.
 \label{log:eq:Mnondegenerate}
\end{equation}
The first bound follows by extending the two source arcs, with their closed separators, through a fixed collar and then to separated reference faces. The second is the macroscopic detecting test constructed in the proof of Theorem~\ref{log:propagation}.

Define
\begin{align}
 \mathcal I_a(s,r,R,t)
 &=\sigma_s^a Q^a_{s,r}\widehat B^a_{r,R}P^a_{R,t}\varphi_t^a,
 \label{log:eq:Mnumerator}\\
 D_a(s,t)
 &=\sigma_s^a Q^a_{s,t}J_t^a\varphi_t^a.
 \label{log:eq:Mdenominator}
\end{align}
Joining the two odd blocks preserves any existing crossing, so the denominator is nonnegative. It is positive because separated arm extension realizes configurations in which the join creates a crossing.

\begin{lemma}[Two-buffer probability ratio]
\label{log:lem:Mratio}
For $R/r$ in a fixed compact subinterval of $(1,\infty)$ and sufficiently long buffers,
\begin{equation}
 \left|\frac{\mathcal I_a(s,r,R,t)}{D_a(s,t)}-\gamma_a(r,R)\right|
 \le C\left[(s/r)^{\delta_C}+(R/t)^{\delta_E}\right].
 \label{log:eq:Mratioerror}
\end{equation}
The comparison is uniform in the mesh because the common denominator $D_a(s,t)$ is comparable to $\lambda^a_{s,t}$.
\end{lemma}
\begin{proof}
Write $T^C=Q/\lambda$, $T^E=P|_{V^{0,*}}/\lambda$, and $V=\widehat B_{r,R}/\lambda_{r,R}$. All common scalar factors cancel in $\mathcal I_a/D_a$. Put $a_s=\sigma_sh_s$ and $b_t=e_t\varphi_t$. By Theorem~\ref{log:propagation},
\[
 \sigma_sT^C_{s,r}=a_s\nu_r+O_{\rm var}((s/r)^{\delta_C}),
 \qquad
 T^E_{R,t}\varphi_t=b_t\ell_R+O_{\rm dual}((R/t)^{\delta_E}).
\]
The second estimate may be used after $V$ because its output has mass zero. Uniform boundedness of $V$ and the rows and columns gives
\[
 \frac{\mathcal I_a}{\lambda^a_{s,t}}
 =a_s b_t\gamma_a(r,R)
       +O((s/r)^{\delta_C}+(R/t)^{\delta_E}).
\]
Charged mixing and $e_t=\nu_tJ_t$ similarly give
\[
 \frac{D_a}{\lambda^a_{s,t}}
 =a_s b_t+O((s/t)^{\delta_C}).
\]
Use~\eqref{log:eq:Mnondegenerate}, take the buffers long enough to keep the denominator above $c_0^2/2$, and use the local bound in~\eqref{log:eq:gammaadd}. The denominator error is absorbed in the displayed bound.
\end{proof}

\paragraph{Connection events in the ratio.}
Sample the collar from $s$ to $t$ with the source template inserted. Let $S_u$ mean that its two marked components remain distinct and both reach the frontier at $u$. Let $F_{r,R}$ mean $S_r$ and merger of the two components by radius $R$. If an odd component is lost, it cannot merge later, so these descriptions agree with $Q_{s,r}B_{r,R}$. Let $\varphi_t$ be evaluated on the final neutral connectivity. Since $\mu_RP_{R,t}=\mu_t$,
\begin{equation}
 \mathcal I_a=\Prob^a_{\sigma_s}(F_{r,R},\varphi_t=1)
    -\Prob^a_{\sigma_s}(F_{r,R})\Prob^a_{\rm unmarked\;D_t}(\varphi_t=1).
 \label{log:eq:MrawN}
\end{equation}

Similarly, let $\varphi_t^{\rm join}$ be the crossing test after artificially joining the two source arcs. On $S_t$ this is equivalent to joining their two surviving odd blocks at the outer frontier. Therefore
\begin{equation}
 D_a=\Prob^a_{\sigma_s}(S_t,\varphi_t^{\rm join}=1,\varphi_t=0).
 \label{log:eq:MrawD}
\end{equation}
All marks in these formulas are macroscopic boundary arcs.  Their signed subtraction retains the true merger mass and unmarked background.

Both probabilities involve only regular marked histories at fixed positive radii, so Lemma~\ref{log:lem:N-regular-history} applies to each.  RSW bounds the denominator away
from zero at each such geometry.  For $s_m=2^{-m}r$ and $t_m=2^mR$, let
$G_m$ be the mesh limit of their ratio.  By
\eqref{log:eq:Mratioerror}, with
$\epsilon_m=C(2^{-m\delta_C}+2^{-m\delta_E})$,
\[
 |G_m-G_k|\le\epsilon_m+\epsilon_k,\qquad
 \limsup_{a\downarrow0}|\gamma^a(r,R)-\lim_mG_m|
 \le2\epsilon_m.
\]
Letting $m\to\infty$ proves the limit of $\gamma^a(r,R)$ and its
independence of the regular probes.  Dilation covariance of the regular
probabilities makes the limit a function of $R/r$ alone.  Exact
additivity in \eqref{log:eq:gammaadd} and the local bound make it a
locally bounded additive function of $\log(R/r)$, proving
\eqref{log:eq:gammalog}.  At a fixed collision radius the sum has finitely many collars, so we can take this limit term by term before sending the collision radius to zero.

Write
\[
 T_C(s,t)=Q_{s,t}/\lambda(s,t),\quad
 T_E(s,t)=P_{s,t}|_{V_s^{0,*}}/\lambda(s,t),
\]
\[
 \Pi_C(s,t)=h_s\otimes\nu_t,\quad
 \Pi_E(s,t)=\ell_s\otimes e_t,
 \quad D_C=T_C-\Pi_C,\quad D_E=T_E-\Pi_E.
\]
For a finite chain $r_0<r_1<\cdots<r_n=d$, set
$V_j=\widehat B_{r_j,r_{j+1}}/\lambda(r_j,r_{j+1})$.
On ratio-at-most-two collars these operators are uniformly bounded. The normalized first-merger sum has the exact expansion
\begin{align}\label{log:eq:expansion}
 \sum_{j=0}^{n-1}T_C(r_0,r_j)V_jT_E(r_{j+1},d)
 ={}&\gamma^a(r_0,d)(h_{r_0}\otimes e_d)\notag\\
 &+\sum_jD_C(r_0,r_j)V_j\Pi_E(r_{j+1},d)\notag\\
 &+\sum_j\Pi_C(r_0,r_j)V_jD_E(r_{j+1},d)\notag\\
 &+\sum_jD_C(r_0,r_j)V_jD_E(r_{j+1},d).
\end{align}
At a zero-length interval $T_C=T_E=I$. Its residual is $I-\Pi$.

\subsection{Comparison of pair separations}\label{log:sec:alignment}
Fix the midpoint $z$ and the outer cut $B_d(z)$. We expand both pair rows on this cut at the same mesh. The early mergers are indexed by their distance from the pair and the late mergers by their distance from the cut. In the middle of the chain both mixing estimates apply.

\subsubsection{Contributions near the marked pair}
The initial neutral packet
\[
 \zeta_{0,r}=n_r-(n_r\one)\mu_{cr}
\]
is a regular zero-mass dilation template of bounded norm. Lemma~\ref{log:lem:amplitude} and neutral mixing give a constant $b_{\rm in}$ such that
\begin{equation}\label{log:eq:initialneutral}
 \limsup_a\|r^{-y}\zeta_{0,r}P_{cr,d}-b_{\rm in}\mathcal E_d^a\|
 \le Cd^{-y}(r/d)^{\delta_E}.
\end{equation}
For the source-anchored cuts $r_j=c2^jr$ define the merger rows
\begin{equation}\label{log:eq:mergerpacket}
 \zeta_{j,r}=c_rQ_{cr,r_j}\widehat B_{r_j,r_{j+1}},\qquad j\ge0.
\end{equation}
Each has mass zero. Its positive term is the first-merger event by the next cut with its outgoing neutral record. Its negative term is the probability of that event times a fresh neutral law. The $p_a$ factor is kept in $c_r$. At fixed $j$ and $r>0$, Lemma~\ref{log:lem:N-regular-history} applies to the pairing with a regular geometric observation. In the first term we read the merger and the observation in the same sample. In the second we multiply the merger probability by the probability of the observation after an independent reset.

Let $b_j$ be their projected amplitude from Lemma~\ref{log:lem:amplitude}, using the multiplier $r^{-y}$. Set
\begin{equation}\label{log:eq:uj}
 u_j=b_j-b_\Phi\chi\log2.
\end{equation}
In the second line of \eqref{log:eq:expansion}, the incoming residual is
\[
 r^{-y}\lambda(r_{j+1},d)\zeta_{j,r}(\ell_{r_{j+1}})e_d
 -a_{c,r}^a(d)\gamma^a(r_j,r_{j+1})\mathcal E_d^a.
\]
At a fixed $j$, the coefficient of the first term in the direction $\mathcal E_d^a$ tends to $b_j$. The second coefficient tends to $b_\Phi\chi\log 2$ by \eqref{log:eq:gammalog} and Lemma~\ref{log:lem:amplitude}. Before taking either limit the residual is the row
\[
 r^{-y}\lambda^a(cr,d)\,c_r^a D_C(cr,r_j)V_j\Pi_E(r_{j+1},d).
\]
Here $r^{-y}\lambda^a(cr,d)\to c^y d^{-y}$. The initial norm in \eqref{log:eq:initialbounds} and the norms of $V_j$ and $\Pi_E$ are uniformly bounded. The remaining factor is at most $C2^{-j\delta_C}$ by \eqref{log:eq:Cmix}, including $j=0$ with $D_C=I-\Pi_C$. Testing with $\phi_d^a$ and dividing by $\mathcal E_d^a(\phi_d^a)=A_d\asymp d^{-y}$ now gives
\begin{equation}\label{log:eq:utail}
 |u_j|\le C2^{-j\delta_C}.
\end{equation}

\subsubsection{Contributions near the observation circle}
Use terminal-anchored cuts
\[
 s_k=d2^{-(k+1)},\qquad v_k=d2^{-k},\qquad k\ge0.
\]
At a mesh small compared with $s_k$, define the neutral row
\begin{equation}\label{log:eq:Wk}
 \mathcal W_{k,d}^a
 =\frac{A_d}{t_d^a}\,
 \nu_{s_k}^a\frac{\widehat B_{s_k,v_k}^a}{\lambda^a(s_k,v_k)}
 D_E^a(v_k,d).
\end{equation}
Since $d/v_k=2^k$, \eqref{log:eq:detect} bounds the scalar factor by $C d^{-y}$ and \eqref{log:eq:Emix} bounds the last factor by $C2^{-k\delta_E}$. The other two factors have bounded norm. Thus
\begin{equation}\label{log:eq:Wtail}
 \|\mathcal W_{k,d}^a\|_{\var}\le Cd^{-y}2^{-\delta_Ek}.
\end{equation}
For a source at $r$, the corresponding term in the third line of \eqref{log:eq:expansion} is precisely
$a_{c,r}^a(d)\mathcal W_{k,d}^a$.

In particular, for each fixed finite $K$,
\[
 \lim_{a\downarrow0}
 \left\|[a_{c,r}^a(d)-b_\Phi]
             \sum_{k<K}\mathcal W_{k,d}^a\right\|_{\var}=0.
\]

\subsubsection{Annuli of noninteger logarithmic width}
Put
\[
 N=\lfloor\log_2(d/(cr))\rfloor,\qquad
 m=\lfloor N/2\rfloor,\qquad k=N-m.
\]
The $m$ full collars starting at $cr$ end at $2^mcr$ and the $k$ full collars ending at $d$ start at $2^{-k}d$. The ratio of these two intermediate radii is $d/(2^Ncr)\in[1,2)$. We include this collar whenever its width is positive. Its projected contribution is part of the exact sum $\gamma^a(cr,d)$ in \eqref{log:eq:expansion}.
   
Write $\delta=\min(\delta_C,\delta_E)$. In a collar $[u,v]$ of this chain let $i$ be the number of full collars strictly before it and $j$ the number strictly after it. Then $i+j\ge N-1$, $cr/u\le2^{-i}$ and $v/d\le2^{-j}$. In the last line of \eqref{log:eq:expansion}, the two residuals give, after restoring the source normalization and taking the mesh upper limit,
\[
 C d^{-y}2^{-i\delta_C}2^{-j\delta_E}
 \le C d^{-y}2^{-\delta(N-1)}
\]
per collar. There are at most $N+1$ collars. For the two single-residual sums the bound for an omitted incoming term is $Cd^{-y}2^{-i\delta_C}$ and that for an omitted outgoing term is $Cd^{-y}2^{-j\delta_E}$. Apart from the intermediate collar each index occurs at most twice. Summing from $K$ onwards bounds these tails by
\[
 C d^{-y}\left(\frac{2^{-K\delta_C}}{1-2^{-\delta_C}}+
                 \frac{2^{-K\delta_E}}{1-2^{-\delta_E}}\right).
\]
On the intermediate collar alone the two single-residual bounds are $Cd^{-y}2^{-m\delta_C}$ and $Cd^{-y}2^{-k\delta_E}$.

\subsubsection{A reference measure at the outer cut}
Set $\kappa_*=b_\Phi\chi$. For each finite $K$ define, on the augmented record at $d$,
\begin{align}\label{log:eq:Lreference}
 \mathcal L_{\ell,d,K}^a
 ={}&\left[b_{\rm in}+\sum_{j<K}u_j+
          \kappa_*\log\frac{d}{c\ell}\right]\iota\mathcal E_d^a\notag\\
 &+b_\Phi\sum_{k<K}\iota\mathcal W_{k,d}^a
   +b_\Phi\mathcal T_d(\mathcal C_d^a).
\end{align}
This row has uniformly bounded norm $Cd^{-y}(1+|\log(\ell/d)|)$. For fixed finite $K'>K$, its difference from $\mathcal L_{\ell,d,K'}^a$ has mesh upper norm at most $Cd^{-y}2^{-\delta K}$. All its terms are at the same mesh. The integer $K$ is held fixed when taking that mesh limit.
The common reference expression contains the incoming constant, outgoing correction, surviving marked tail, and its neutral compensation.  

Use \eqref{log:eq:physicaldecomp} and \eqref{log:eq:expansion}, first at fixed $r,K$, and take $a\downarrow0$. By Lemma~\ref{log:lem:amplitude} the projected source coefficient tends to $b_\Phi$, so summing the collar contributions by \eqref{log:eq:gammalog} leaves
$\kappa_*\log(d/(cr))\,\iota\mathcal E_d^a$
in the same-mesh comparison sense. The incoming coefficients become the $u_j$ in \eqref{log:eq:Lreference}. The outgoing terms and the tail use the same rows as that reference. Only scalar coefficient differences vanish in this mesh limit.

Replace the counterterm $R_r^d$ by $\mathcal E_d^a$ using Lemma~\ref{log:lem:scalaralign}. The difference of the two leading logarithms is
$\kappa_*\log[d/(c\ell)]$.
Combining the errors for $K<\min(m,k)$ and sufficiently small $r/d$, we obtain
\begin{align}\label{log:eq:referenceerror}
 &\limsup_{a\downarrow0}
 \left\|\mathsf Q_r^{a,D}-\kappa_*\log(\ell/r)\iota R_r^{a,D}
                    -\mathcal L_{\ell,d,K}^a\right\|_{\var}\notag\\
 &\quad\le Cd^{-y}\left[
 2^{-\delta K}+(N+1)2^{-\delta N/2}
 +(1+|\log(\ell/r)|)(r/d)^{\delta_0}\right].
\end{align}
Indeed \eqref{log:eq:initialneutral} contributes $Cd^{-y}(r/d)^{\delta_E}$ from the initial neutral row. The charged endpoint and its compensating neutral mass together cost at most $2Cd^{-y}(r/d)^{\delta_C}$ by \eqref{log:eq:chargedalign} and \eqref{log:eq:tailmap}. The intermediate collar has $m,k\ge (N-1)/2$. These errors, the double-residual sum, and the error $C d^{-y}|\log(\ell/r)|(r/d)^{\delta_0}$ from \eqref{log:eq:scalaralign} give the three terms on the right.

The two pairs have the same midpoint $z$ and the same outer cut. Replacing $r$ by $br$, $1/2\le b\le1$, changes $N$ by at most one. In both chains keep the middle collar, including its projected conversion $\chi\log(t/s)$ for its actual ratio $t/s$. The sums of projected conversions then differ by $\chi\log(1/b)$. The same $K=\lfloor N/3\rfloor-1$ windows and the same terminal grid in \eqref{log:eq:Lreference} work for both chains. At fixed $r,K$ the rotated initial templates and detectors form a separated compact family in Lemma~\ref{log:lem:amplitude}. Their scalar limits are rotation invariant; the kernel bounds and the two geometric tail bounds are uniform in direction. Thus the two radii, including the last partial ratio, are compared to the same reference row for every direction. Adding the two error bounds, we obtain
\begin{equation}\label{log:eq:Zincrement}
 \sup_{1/2\le b\le1}\limsup_a\|Z_{br}-Z_r\|_{\var}
 \le C_{\ell/d}d^{-y}(r/d)^\eta[1+\log(d/r)],
 \quad \eta=\tfrac14\min(\delta_C,\delta_E,11/15).
\end{equation}
For $N\ge 9$, the chosen $K$ satisfies $K\ge N/3-2$ and is admissible at both radii. Since $2^{-N}\asymp cr/d$ and $\eta\le\delta/4$, each geometric error in \eqref{log:eq:referenceerror} is bounded by the right side of \eqref{log:eq:Zincrement}. For the remaining admissible $N<9$, the ratio $r/d$ is bounded below by $1/(2^9c)$ and there are at most ten collars at either radius. The bounded normalized factors in \eqref{log:eq:expansion}, the initial norm \eqref{log:eq:initialbounds} and the bounded tail map then give $\limsup_a\|\mathsf Q_r^{a,D}\|_{\var}\le Cd^{-y}$, with the same estimate at $br$. The scalar row is bounded by $Cd^{-y}$, and $|\log(\ell/r)|$ is bounded at fixed $\ell/d$. Since $(r/d)^\eta\ge (2^9c)^{-\eta}$ throughout this range, the same bound gives \eqref{log:eq:Zincrement} after increasing $C_{\ell/d}$. Finally \eqref{log:eq:counter} and \eqref{log:eq:RCauchy} give \eqref{log:eq:main}. We may take $\ell=d$ there because the defect $\mathsf D_{r,b}$ is independent of $\ell$.

\subsection{Strict positivity of the mixing constant}\label{log:sec:conclusion}

Set $\kappa=\kappa_*=b_\Phi\chi$, retaining the sign of the
conversion coefficient in \eqref{log:eq:gammalog}. We prove its
strict positivity at $z=0$, $u=-2$, $v=2$, with the close pair at
$-r/2,r/2$ and reference length one. In this subsection write $A$
for connection of the close pair and $B$ for connection of the
distant pair. Write $u_a(h)$ for the one-arm probability from a
site to distance $h$. In particular
$u_a(1)=\pi_a$. Constants below refer to this one fixed geometry.

\paragraph{The covariance at one annulus.}
For $32r\le s\le 1/256$ use the square annulus between the
squares of radii $s$ and $8s$ centered at zero. We claim that revealing
its colors, after those inside the smaller square, contributes at least
\[
 c\,M_a(r,s),\qquad
 M_a(r,s)=u_a(r)^2\pi_a^2\alpha_4^a(r,s)\alpha_4^a(s,1)
\]
to $\operatorname{Cov}(\mathbf1_A,\mathbf1_B)$. All bounds hold
for $a$ sufficiently small compared with $r$, uniformly in the
intermediate scale. Work first with paths in a large square containing
$[-4,4]^2$. The construction below stays in this fixed central region.

Fix the colors $I$ in the inner square, call the fresh annular colors
$X$, and average each connection indicator over all the exterior colors
to obtain two increasing functions $f_I(X),g_I(X)$. The contribution in
question is $\mathbb E_I\operatorname{Cov}_X(f_I,g_I)$. For functions
on independent fair bits there is the exact identity
\[
 \operatorname{Cov}_X(f,g)=\frac14\int_0^1\sum_h
  \mathbb E[\nabla_h f(X)\nabla_h g(X^{(t)})]\,dt,
 \qquad \nabla_h f=f|_{X_h=1}-f|_{X_h=0}.
\]
Here $X^{(t)}$ independently refreshes each bit with probability $t$.
Indeed the product expectation goes from $\mathbb E[fg]$ to
$\mathbb E[f]\mathbb E[g]$. Differentiating in the refresh probability
of a single coordinate replaces its identical fair bit by two
independent fair bits. The resulting decrease is the product of the
two differences divided by four. Summing and integrating proves the
identity. Every integrand for our two increasing functions is
nonnegative. Since each difference averages a pivotal indicator over fresh exterior colors, the product of their differences uses independent
exterior samples $O_A,O_B$, both independent of $I$ and of $X$.

Take $h$ in the square of radius $s/8$ about $3s\mathrm i$.
At a single common annular filling we use the following event $G_h$:
the site is pivotal for $A$ with exterior $O_A$ and for $B$ with
exterior $O_B$, with the arms specified below. Its probability satisfies
\[
 \mathbb P(G_h)\ge c M_a(r,s)\alpha_4^a(a,s).
\]
Here and in the proof of this bound the color at $h$ is unused. The core arm events below include their landing fences.
The two exterior connections are shown in Figure~\ref{fig:pivotal-exteriors}.

\begin{enumerate}
\item In the common inner square prescribe four alternating arms
from radius $2r$ to $s/2$, with open west and east landings and
closed north and south landings. At their inner ends attach
the open arms to the left and right roots, respectively, and join
the closed arms by a vertical closed path between the roots.
Use private root disks of radius $r/16$, an open arm to their rims
and an open circuit hit by both the arm and an incoming crossing.
The circuits and crossings have a fixed RSW cost, giving the
factor $c u_a(r)^2\alpha_4^a(r,s)$. In the common annular filling
use a disjoint square of radius $s/4$ about $h$. Require four
alternating arms there, with open west and east landings and
closed north and south landings. At its center prescribe a fixed
number of cells so that opening $h$ joins the open arms and closing
it joins the closed arms. This costs $c\alpha_4^a(a,s)$.
\item Connect the two west open landings to a west exit and both east
landings to an east exit. These two trees run on opposite sides of
the vertical segment between the centers. Run a closed corridor
from the south landing of the upper square to the north landing of
the lower one. Continue the upper north and lower south closed arms
to north and south exits. This gives four separated exits at the
outer boundary of the fresh annulus. For example the open trees may
be drawn with vertical trunks at horizontal coordinates $-2s,2s$,
horizontal branches at the two center heights, and exits to the two
vertical sides. The closed corridors follow the central axis, with
a displacement of at most $s/8$ to meet the upper square. Outside
the two squares these paths have disjoint opposite-color tubes of
width a fixed multiple of $s$.
\item In $O_A$ continue the north and south closed exits around
the west side to join them. With $h$ closed this makes a closed
circuit containing the left close root and excluding the right one.
With $h$ open the two open trees join at $h$. In $O_B$ continue
the four exits to fixed macroscopic distance by separated alternating
arms. Attach the open west and east arms to the roots $-2,2$
in disjoint private disks. Return the north and south closed arms
around the west root, excluding the east root. This costs
$c\alpha_4^a(s,1)\pi_a^2$. Now closing $h$ separates the remote roots
and opening it connects them. Both dual circuits prevent detours
outside the construction.
\end{enumerate}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.68cm,y=.68cm,font=\footnotesize,
 opened/.style={line width=1.35pt,blue!65!black},
 closed/.style={line width=1.15pt,dashed,black!80}]
\foreach \offset/\panel in {0/A,9/B}{
 \begin{scope}[shift={(\offset,0)}]
 \filldraw[fill=black!4,draw=black!45] (-1.95,-1.4) rectangle (1.95,1.4);
 \draw[opened] (-1.95,0)--(-1.18,0) (1.18,0)--(1.95,0);
 \foreach \j in {-1,1}{
   \draw[opened] (\j*.42,-.58)--(\j*1.18,-.58)--(\j*1.18,.6)--(\j*.1,.6);
   \fill[blue!65!black] (\j*.42,-.58) circle (2pt);
 }
 \draw[closed] (0,-1.4)--(0,.50) (0,.70)--(0,1.4);
 \draw[fill=white] (0,.60) circle (.105);
 \node[above right,inner sep=1.8pt] at (.02,.69) {$h$};
 \node at (0,-2.22) {Exterior $O_{\panel}$};
 \end{scope}
}
\draw[closed,rounded corners=3pt] (0,1.4)--(0,1.8)--(-2.6,1.8)--(-2.6,-1.8)--(0,-1.8)--(0,-1.4);
\begin{scope}[shift={(9,0)}]
\draw[opened] (-1.95,0)--(-3.1,0) (1.95,0)--(3.1,0);
\foreach \j in {-1,1}{
 \fill[blue!65!black] (\j*3.1,0) circle (2pt);
 \node[above] at (\j*3.1,0) {$\ifnum\j<0 -\fi 2$};
}
\draw[closed,rounded corners=3pt] (0,1.4)--(0,1.85)--(-3.72,1.85)--(-3.72,-1.85)--(0,-1.85)--(0,-1.4);
\end{scope}
\end{tikzpicture}
\caption{The exterior completions $O_A$ and $O_B$ share the colors inside the shaded square. Opening $h$ joins the two solid open trees rooted at the inner dots. Closing $h$ completes a dashed closed circuit around the left close root in $O_A$ and around the distant root $-2$ in $O_B$.}
\label{fig:pivotal-exteriors}
\end{figure}

For the join at radius $8s$, take the long outer four-arm
annulus to start at $16s$. Inside the intervening buffer continue the
four colored strips in the same directions in the two exterior copies.
Make the westward closed return for $O_A$ wholly in that copy, and
the open continuations for $O_B$ wholly in its copy. The rare arm
events lie in disjoint cores with the inner and outer fences of
\cite[Theorem~11]{Nolin}. Thicken the intervening paths into chains of
overlapping rectangles with transverse crossings in their overlaps;
three such crossings meet at an open branch. At all joins only
boundedly many fixed-aspect rectangles are needed after rescaling
by the local radius. In each landing box the transverse crossing
meets the extended arm, as in the separated-arm gluing of
\cite[Proposition~12 and Lemma~13]{Nolin}. The two crossing
requirements for a strip straddling $8s$ can use common cells on
its inner side. They are increasing functions of the independent
open bits in the two copies and the common bits, or both increasing
in the closed bits for a closed strip. Harris--FKG gives the product
lower bound there. Opposite-color strips have disjoint cell supports
in the common region; crossings of differently colored routes beyond
the split occur only in separate copies. This proves the single-filling
bound with constants uniform in $h,s,r,a$ and in the outer box.

\paragraph{Refreshing the annular colors.}
For $n=s/a$ take $0\le t\le t_s=c_0/[n^2\alpha_4^a(a,s)]$.
Shrink $c_0$ so that $t_s<1$. Generate the coupled annular samples by
choosing a Bernoulli-$t$ set of refreshable sites, fixing the common
bits off that set and making two independent fair fillings on it.
Include $I,O_A,O_B$, the mask and the common bits in a conditioning
variable $Z$. Let $q(Z)$ be the probability of $G_h$ in a single
completion. If each of the two independent completions realizes
$G_h$, the first gives the pivotal for $A$ and the second the pivotal
for $B$. Hence the integrand for this site, after averaging over $I$,
is at least $\mathbb E q^2$.

There is an upper bound of the same rare-event order on the support of
$q$. In the inner square, the two root arms and the alternating arms in
the annulus from $2r$ to $s/2$ are necessary. In $O_B$ the two remote
root arms and the alternating arms from $16s$ to a fixed radius are
necessary. Dropping the fences and using disjoint smaller annuli bounds
these probabilities by $C M_a(r,s)$ in product. In the disjoint square
about $h$, some filling of the refreshable sites must have four
alternating arms from a fixed multiple of $a$ to a fixed fraction of
$s$. Its probability is at most $C\alpha_4^a(a,s)$ by
\cite[Definition~8.3 and Lemma~8.4]{GPSstability}. To check the
normalization, rescale lengths by $s$. The mesh is $1/n$ and the
probability of a site being marked by time one in that lemma is
$1-\exp[-n^{-2}/\alpha_4^{1/n}(1/n,1)]$. It dominates $t_s$ for our
choice of $c_0$. The event of a possible four-arm filling increases
with the mask. Enclosing its annulus between dyadic radii with fixed
buffers brings it within the lemma; quasi-multiplicativity absorbs the
end factors. All three necessary events concern disjoint sets of bits
and masks. Consequently,
\[
 \mathbb P(q>0)\le C M_a(r,s)\alpha_4^a(a,s),\qquad
 \mathbb E q^2\ge\frac{(\mathbb E q)^2}{\mathbb P(q>0)}
             \ge c M_a(r,s)\alpha_4^a(a,s).
\]
The second inequality uses the single-filling lower bound since
$\mathbb E q=\mathbb P(G_h)$. There are at least $c n^2$ eligible
sites. Integrating on $[0,t_s]$ proves the claimed contribution
$c M_a(r,s)$.

\paragraph{The logarithmic lower bound.}
Reveal the inner square of radius $32r$, then the successive annular
blocks with $s=32r\,8^j\le1/256$, then the remaining cells.
The covariance of the terminal indicators is the sum of the covariances
of their martingale differences, by orthogonality at different steps.
The first and last contributions are nonnegative by conditional
Harris--FKG, as are all the annular contributions. The number of eligible
annuli is $\log(1/r)/\log 8+O(1)$. By \eqref{log:eq:K4continuum} and
the two-sided four-arm bound proved there,
$\alpha_4^a(r,s)\alpha_4^a(s,1)\asymp r^y$. Letting the outer box
increase to the plane therefore gives, for all sufficiently small $r$,
\[
 \operatorname{Cov}(\mathbf1_A,\mathbf1_B)
 \ge c\,u_a(r)^2\pi_a^2 r^y\log(1/r).
\]
The box probabilities converge by finite-path approximation. Write
$P_{13|24},P_{14|23}$ for the exact crossed-pair probabilities,
numbering the close roots $1,2$. Averaging the cluster signs gives
\[
 \mathbb E[S_1S_2S_3S_4]-\mathbb P(A)\mathbb P(B)
 =\operatorname{Cov}(\mathbf1_A,\mathbf1_B)+P_{13|24}+P_{14|23}.
\]
Both additional terms are nonnegative. Multiply by
$r^{2x-y}(c_\Phi/\pi_a)^4$ and let $a\downarrow0$ at fixed $r$.
By the round one-arm ratio $u_a(r)/\pi_a\to r^{-x}$ and the
fixed-root limits \cite[(11.3), Theorem~10.1 and Lemma~11.1]{StressPaper}, the result is
\[
 \langle Q_r(0,0)\Phi(-2)\Phi(2)\rangle\ge c\log(1/r).
\]
On the other hand, \eqref{log:eq:referenceerror}, paired with the same
two private root disks at reference length one, gives
\[
 \langle Q_r(0,0)\Phi(-2)\Phi(2)\rangle
 =\kappa_*\log(1/r)\langle\Eo(0)\Phi(-2)\Phi(2)\rangle+O(1).
\]
Indeed the reference rows are bounded and replacing $R_r$ by the
disk limit costs $O(r^{11/15}|\log r|)$ on the fixed cut. The disk pairing is strictly positive by \cite[Theorem~4.4]{PaperII}.
Divide by $\log(1/r)$ and let $r\downarrow0$. In the unit two-density
normalization we have thus proved
\begin{equation}\label{log:eq:kappafinal}
 \kappa=b_\Phi\chi>0,\qquad C_{\log}:=\kappa C_\circ>0.
\end{equation}
The charged amplitude $b_\Phi$ is the limit in \eqref{log:eq:chargedamplitude}
of nonnegative quantities, since $h_s^a\ge0$, $t_d^a>0$ and $A_d>0$.
Since $b_\Phi\chi=\kappa>0$, both $b_\Phi$ and $\chi$ are strictly positive. For the density-pair packet, the coefficient $a_{c,r}^a(d)$ in
\eqref{log:eq:chargedamplitude} is at least $b_\Phi/2$ for sufficiently
small mesh at fixed $r,d$. Lemma~\ref{log:lem:amplitude} makes this
bound uniform over rotations of the template and over compact families
of separated detectors with the stated normalization. The identity $C_{\log}=\kappa C_\circ>0$ gives an independent proof of the positive logarithmic coefficient in the four-density collision of Camia and Feng \cite[Theorem~1.1]{CamiaFengOPE}, in our unit density normalization.

The geometric sum of \eqref{log:eq:Zincrement}, with a final ratio in $[1/2,1]$, proves a same-mesh Cauchy estimate for all positive radii. Its tail is bounded by
\begin{equation}\label{log:eq:rate}
 Cd^{-y}(r/d)^\eta[1+\log(d/r)].
\end{equation}
Replacing $R_r$ by $\Eo$ costs the right-hand side of \eqref{log:eq:RCauchy}, with $\epsilon=r$, times $|\kappa\log(\ell/r)|$. These errors are summable over dyadic radii. This proves \eqref{log:eq:L-definition} with the same bound against every fixed finite separated stress, scalar and density word. To compare directions, rotate a disk source template and its detecting
probe together.  Detector independence against the scalar reference then
identifies its projected coefficient with that of the unrotated template.
Consequently $b_{\rm in}$, $b_\Phi$, and each $b_j,u_j$ are independent of
$\theta$, while the terminal reference in \eqref{log:eq:Lreference}
is independent of direction by construction.  Two directions are thus compared to the same row at the same
mesh, proving direction independence in the original norm.

The same estimate constructs any fixed finite number of mutually separated $L_\ell$ insertions jointly with stresses, scalars, and densities. At fixed positive pair separations, expansion of the finitely many counterterms reduces to previously available finite-hole density correlations. Each $Z_r$ has uniformly bounded augmented-row norm, so finite multilinear telescoping controls their joint removal at arbitrary relative rates. All odd marks are joined before the final cluster-sign parity test.
The sign average keeps precisely the even marked blocks. Fixed-radius limits use \cite[Theorem~10.1 and Lemma~11.1]{StressPaper}, and the product bound for marked and unmarked completions is \cite[Lemma~4.1]{PaperII}. 

\subsubsection{Similarities and two-point correlations}
Changing the reference length changes the logarithmic subtraction by a scalar multiple of $\Eo$. Subtracting the two definitions, we find
\begin{equation}\label{log:eq:length}
 L_{\ell'}=L_\ell-\kappa\log(\ell'/\ell)\Eo.
\end{equation}
Exact similarity covariance at fixed regulators and the joint limits give, in correlation notation,
\begin{equation}\label{log:eq:dilation}
 L_\ell(\lambda z)
 =\lambda^{-y}\bigl[L_\ell(z)+\kappa\log\lambda\,\Eo(z)\bigr],
 \qquad \lambda>0,
\end{equation}
with the usual factors for other insertions. Rotation and translation act scalarly at the $L$ slot. Section~\ref{sec:log-ward} extends these similarity identities to finite conformal transport and the logarithmic Ward action.

Taking the centered density-pair limit in
\eqref{eq:scalar-threepoint}, using $\langle\Eo\Eo\rangle=0$ from
\cite[Section~14.3]{PaperII}, gives
\begin{equation}\label{log:eq:EL}
 \langle\Eo(z)\Eo(w)\rangle=0,
 \qquad
 \langle L_\ell(z)\Eo(w)\rangle=C_\circ|z-w|^{-5/2}.
\end{equation}
 The joint two-$L$ limit, translations, rotations, and \eqref{log:eq:dilation} imply
\begin{equation}\label{log:eq:LL}
 \langle L_\ell(z)L_\ell(w)\rangle
 =\frac{C_{LL}+2\kappa C_\circ\log(|z-w|/\ell)}{|z-w|^{5/2}}.
\end{equation}
The pair subtraction fixes $C_{LL}$. Dilating both points by $\lambda$ adds $2\kappa C_\circ\log\lambda$ to the bracket, because both cross pairings in \eqref{log:eq:EL} contribute. This agrees with \eqref{log:eq:length}.

\subsection{Calibration of the microscopic energy by a square crossing}
\label{sec:microscopic-calibration}

The pair defining $L_\ell$ has positive separation when the mesh is removed.
We now keep the two sites exactly two lattice spacings apart.
Let $U_a$ be the indicator of an open left--right crossing of
$Q_0=[-1,1]^2$ on $a\mathbb T$. Following Camia and Feng
\cite[(1.8), (1.15)]{CamiaFengEnergy}, give each open cluster in the plane
an independent symmetric sign and put $S_a=0$ on closed sites. Let
$p_\infty$ be the probability that $-a$ and $a$ belong to the same open
cluster in the plane. Dilation makes this probability independent of $a$. Set
\[
 X_a=S_a(-a)S_a(a)-p_\infty,\qquad
 \phi_a(0)=\frac{X_a}{a^y|\log a|},\qquad y=5/4 .
\]
At other centers we translate this pair to the chosen lattice site,
keeping its direction fixed.

Let $U_a^i$ be the crossing indicator with the central site forced to $i$.
Write $\mathcal P_a=\{U_a^1-U_a^0=1\}$ and
$\pi_a^\square=\Prob(\mathcal P_a)$. In the configuration with the center
closed, let $H_a$ be the event that the two marked sites belong to distinct
open clusters in the square, one meeting the left side and the other the
right side, in either order. Set $\theta_a=\Prob(H_a\mid\mathcal P_a)$.
In a separate experiment leave the center at its sampled color and add an
edge between the two marked sites if both are open. Write $q_a^{\rm edge}$
for the probability that this creates a crossing. Paper~II proves the
finite-mesh identities and bounds
\begin{equation}\label{eq:micro-square-input}
 2\E[(2\omega_0-1)U_a]=\pi_a^\square,\qquad
 q_a^{\rm edge}=\tfrac12\pi_a^\square\theta_a,\qquad
 c\le\theta_a\le1-c
\end{equation}
for all sufficiently small meshes \cite[Lemma~10.7]{PaperII}. The factor
$1/2$ is the probability that the central site is closed.

\begin{lemma}[The two marked neighbors of a pivotal site]
\label{lem:micro-pivotal-neighbors}
There is a number $\theta\in(0,1)$ such that
$\theta_a=\theta+O(a^\delta)$,
where $\delta=\min(\delta_C,\delta_E)>0$.
\end{lemma}
\begin{proof}
Take $s_0=Ca$ with $C$ a fixed sufficiently large integer and use cuts
centered at the origin. At $s_0$ let $c_a$ be the unnormalized row on which
both marked sites are open and their two distinct clusters reach the cut.
Let $v_a$ be the neutral row with the center forced open minus the row with
the center forced closed. Its mass is zero. Both rows have bounded variation.
Use the same cells, seed and remote face templates in lattice units at every
mesh. Then
\[
 b_{\rm pair}=c_a h_{s_0}^a,\qquad b_{\rm site}=v_a\ell_{s_0}^a
\]
are independent of $a$. Indeed, dilation identifies the finite input rows,
the seed in \eqref{log:eq:O-entrance}, the arm probability in
\eqref{log:eq:O-normalization}, and the remote-face ratios defining $h$.
It also identifies $e=\nu J$. The neutral column is unique on zero-mass
rows by \eqref{log:eq:O-neutralmix} and the lower bound for its detecting
test at the remote cut. Dilation therefore identifies this column as well.

Fix the auxiliary cut at $d=1/4$ and let $F_a$ give the probability of $U_a$ after completing a neutral record
at $d$ with fresh exterior colors. A path can use the added edge to create
a crossing only if both marked clusters reach $d$ separately. On that
event its effect is exactly the join-minus-separate test $J_dF_a$.
Completing the two forced colors by the same exterior likewise gives
\[
 q_a^{\rm edge}=c_aQ^a_{s_0,d}J_dF_a,\qquad
 \pi_a^\square=v_aP^a_{s_0,d}F_a .
\]
Put $\lambda_a=\lambda^a(s_0,d)$. By \eqref{log:eq:lambdalimit},
arm separation and the sharp four-arm asymptotic
\cite[Theorem~1.3]{DGLZ}, $\lambda_a\asymp_d a^y$.
Since $0\le F_a\le1$, \eqref{log:eq:Cmix}--\eqref{log:eq:Emix} give
\begin{align*}
 q_a^{\rm edge}/\lambda_a&=b_{\rm pair}\,e_d^aF_a+
                        O((s_0/d)^{\delta_C}),\\
 \pi_a^\square/\lambda_a&=b_{\rm site}\,e_d^aF_a+
                        O((s_0/d)^{\delta_E}).
\end{align*}
The join can only increase a crossing, so $0\le e_d^aF_a\le\|e_d^a\|_{\var}
\le C'$. By \cite[Lemma~10.8]{PaperII},
$a^{-y}\pi_a^\square\to P_\square\in(0,\infty)$. The second line thus gives
$b_{\rm site}>0$ and a positive lower bound for $e_d^aF_a$ at fixed $d$.
Dividing the two lines and using \eqref{eq:micro-square-input} gives
$\theta=2b_{\rm pair}/b_{\rm site}$ and the stated error.
The two bounds in \eqref{eq:micro-square-input} give $0<\theta<1$.
\end{proof}

\begin{lemma}[The sum over scales of first merger]
\label{lem:micro-first-merger}
For $s_0=Ca$ as above and each fixed $0<d<1/2$,
\begin{equation}\label{eq:micro-first-merger}
 \E[X_a U_a]=\gamma^a(s_0,d)\,q_a^{\rm edge}+O_d(a^y),
 \qquad
 \lim_{a\downarrow0}\frac{\gamma^a(s_0,d)}{|\log a|}=\chi .
\end{equation}
\end{lemma}
\begin{proof}
Write $n_a$ for the unnormalized neutral row of configurations in which
the marked sites have joined by $s_0$. Let $\sigma_a^D$ be the
unnormalized augmented pair row at $D=B_d(0)$ of \cite[(4.25)]{PaperII},
and set $M_a=\sigma_a^D-p_\infty\iota\mu_d^a$.
Let $W_a=c_a Q_{s_0,d}J_d$ be the neutral difference due to the edge.
We suppress mesh superscripts on the kernels. Full-plane completion gives
$p_\infty=n_a\one+c_aw_{s_0}$. Using \eqref{log:eq:harmonicw} and
\eqref{log:eq:Bhat}, the decomposition \eqref{log:eq:physicaldecomp}
in this unnormalized convention reads
\[
 M_a=\iota\big[(n_a-(n_a\one)\mu_{s_0})P_{s_0,d}
                  +c_a\widehat B_{s_0,d}\big]
        +\mathcal T_d(c_a Q_{s_0,d}) .
\]
The first neutral difference has zero mass before propagation. Its
propagated norm and that of the final charged term with its compensation
are $O(\lambda_a)$ by \eqref{log:eq:Emix}, \eqref{log:eq:Cmix} and
\eqref{log:eq:tailmap}.

For the merger term use the dyadic cuts $s_j=2^js_0$ up to
$N=\lfloor\log_2(d/s_0)\rfloor$, followed by $d$ if $s_N<d$.
The expansion \eqref{log:eq:expansion} and the two mixing estimates give
\[
 \lambda_a^{-1}c_a\widehat B_{s_0,d}
      =\gamma^a(s_0,d)b_{\rm pair}e_d+O_{\var}(1).
\]
Indeed, on the full collars the three error sums are bounded by a
constant times
\[
 \sum_{j=0}^{N-1}
 \left(2^{-j\delta_C}+2^{-(N-1-j)\delta_E}
                 +2^{-j\delta_C-(N-1-j)\delta_E}\right).
\]
The possible last collar has bounded normalized conversion.
Also $W_a/\lambda_a=b_{\rm pair}e_d+O_{\var}((s_0/d)^{\delta_C})$.
Since $|\gamma^a(s_0,d)|=O(1+N)$ by \eqref{log:eq:gammaadd}, we obtain
\begin{equation}\label{eq:micro-edge-row}
 \|M_a-\gamma^a(s_0,d)\iota W_a\|_{\var}\le C_d a^y .
\end{equation}
Complete $M_a$ with the square crossing and the cluster signs. More
explicitly, on a charged record require the two odd clusters to join
in the completed plane and the crossing to occur in the square, using
the same exterior. On a neutral record use $F_a$. This test lies in
$[0,1]$. Sign averaging gives $\E[X_a U_a]$ on the left row and
$W_aF_a=q_a^{\rm edge}$ on the neutral contrast, proving the first claim.

For a full dyadic collar, dilation of the lattice, seed and cuts gives
$\gamma^a(s_j,2s_j)=\gamma^{1/(C2^j)}(1,2)$ exactly. By
\eqref{log:eq:gammalog} this last sequence tends to $\chi\log 2$ as
$j\to\infty$. Its first $N$ terms sum to
$N\chi\log 2+o(N)$ by Ces\`aro convergence. Exact additivity and the
bounded last collar in \eqref{log:eq:gammaadd} identify the sum with
$\gamma^a(s_0,d)$ up to $O(1)$. Since $N\log 2/|\log a|\to1$, the
second claim follows.
\end{proof}

\begin{theorem}[Microscopic energy in the disk normalization]
\label{thm:micro-full-sequence}
Let $P_\square=\lim_{a\downarrow0}a^{-y}\pi_a^\square$ and let
\[
 H_0=\lim_{\rho\downarrow0}\lim_{a\downarrow0}\rho^{-y}
            \E[U_a-U_a^{\mathrm{closed}\ B_\rho(0)}]
\]
be the positive disk response of the same crossing. In the normalization
of \cite[(4.26)]{PaperII}, the full mesh limit of $k_a$ exists and equals
\begin{equation}\label{eq:micro-k}
 k=\frac{\chi\theta P_\square}{2H_0}>0.
\end{equation}
For each fixed source disk $D$ write $\mathsf L_a^D$ for its centered
microscopic row divided by $a^y|\log a|$. Then
\[
 \lim_{\rho\downarrow0}\limsup_{a\downarrow0}
       \|\mathsf L_a^D-k\,\iota R_\rho^{a,D}\|_{\var}=0 .
\]
For distinct centers $z_1,\ldots,z_m$ and a separated word $Y$ in
$\Phi,\Eo,T,\bar T$, with $m$ and the word fixed,
\[
 \lim_{a\downarrow0}\E\!\left[\prod_{i=1}^m\phi_a(z_i^a)\,Y_a\right]
       =k^m\left\langle\prod_{i=1}^m\Eo(z_i)\,Y\right\rangle .
\]
For regulated spectators the limit is taken first in the mesh and then
in the spectator radii, with source testing where required.
\end{theorem}
\begin{proof}
Divide \eqref{eq:micro-first-merger} by $\pi_a^\square|\log a|$.
Lemma~\ref{lem:micro-pivotal-neighbors} and \eqref{eq:micro-square-input}
give
\[
 T_a:=\frac{\E[X_aU_a]}{\pi_a^\square|\log a|}
       \longrightarrow \frac{\chi\theta}{2}.
\]

The square calibration \cite[(10.23)]{PaperII} gives $k_a=(P_\square/H_0)T_a+o(1)$. Its limit is strictly positive by \eqref{log:eq:kappafinal} and Lemma~\ref{lem:micro-pivotal-neighbors}. In the single-insertion comparison \cite[(4.27)]{PaperII}, the cost of replacing $k_a$ by $k$ is $|k_a-k|\,\|R_\rho^{a,D}\|_{\var}$, whose mesh upper limit vanishes uniformly for small $\rho$ by \cite[Theorem~4.3]{PaperII}. For $m$ separated insertions the corresponding scalar factor $k_a^m$ tends to $k^m$ in the joint comparison of \cite[Theorem~4.9]{PaperII}.
\end{proof}

At a separated triple Theorem~\ref{thm:micro-full-sequence} and \eqref{eq:scalar-threepoint} give the positive limit $k\langle\Eo(z)\Phi(u)\Phi(v)\rangle$. Undoing the fixed factor $c_\Phi^2$ on the two densities gives (1.9) of Camia and Feng \cite[Theorem~1.4]{CamiaFengEnergy}.

For two microscopic energies and two densities at distinct points, the limit is
$k^2\langle\Eo(z_1)\Eo(z_2)\Phi(u)\Phi(v)\rangle$, which takes both signs \cite[Theorem~4.8 and Section~10.7]{PaperII}. It is therefore not strictly positive at all distinct points, contrary to \cite[(1.11), (3.37)]{CamiaFengEnergy}.

The two signs in the disk response correspond to two events in the same coloring. Let $C$ be the event that the density roots are connected, $C_i$ their connection with disk $i$ closed, and $C_{12}$ their connection with both disks closed. The event $C\setminus(C_1\cup C_2)$ contributes with a plus sign because closing either disk destroys the connection. The event $(C_1\cap C_2)\setminus C_{12}$ contributes with a minus sign because a connection survives either closure separately, but every connection is destroyed when both disks are closed \cite[Section~10.6, (10.19)]{PaperII}.

\section{Conformal action and normalization of the logarithmic field}
\label{sec:log-ward}
A change of coordinates changes the distance between the two roots. Because the subtraction depends logarithmically on this distance, its change is proportional to $\Eo$. To compute it, set $s=re^{i\theta}$ and
\begin{equation}
 Q_s(z)=r^{-25/24}[\Phi(z-s/2)\Phi(z+s/2)-r^{-5/24}\one],\qquad
 Z_s=Q_s-\kappa\log(\ell/r)\Eo.
 \label{log:ward:eq:pair}
\end{equation}
By Theorem~\ref{log:construction}, $Z_s$ converges jointly to $L_\ell$
with the uniform bound \eqref{log:eq:L-rate}.  We use a smooth average in separation and angle to compute the Ward action of this limit.

\subsection{The logarithmic Ward action}
The stress insertion differentiates a separated correlation. At a logarithmic slot, it also replaces that slot by the scalar field.

\begin{theorem}\label{log:ward:thm:Ward}\label{log:ward}
In the plane, for every finite separated word
$X=\prod_i\mathcal O_i(z_i)$ with $\mathcal O_i\in\{\Phi,\Eo,L_\ell,T,\bar T\}$,
\begin{equation}\label{log:ward:eq:Ward}
\begin{split}
\langle T(w)X\rangle={}&
\sum_i\left[\frac{\partial_{z_i}}{w-z_i}
 +\frac{h_i}{(w-z_i)^2}\right]\langle X\rangle\\
&-\frac\kappa2\sum_{i:\mathcal O_i=L_\ell}
\frac{\left\langle\Eo(z_i)\prod_{j\ne i}\mathcal O_j(z_j)\right\rangle}{(w-z_i)^2},
\end{split}
\end{equation}
where $h_\Phi=5/96$, $h_{\Eo}=h_L=5/8$, $h_T=2$, and
$h_{\bar T}=0$.  The conjugate identity holds with the corresponding
antiholomorphic derivatives and weights. Each $L_\ell$ contributes
$-\kappa\Eo/2$ in either chiral identity. There is no central fourth-order term at a $T$ slot in this construction. 
\end{theorem}

\subsection{An exact finite-separation identity}
First let $X$ contain only fields whose Ward action is known, and set
$G_X=\langle X\rangle$. Write $v(\zeta)=(w-\zeta)^{-1}$,
$v_\pm=v(z\pm s/2)$, and $v'_\pm=v'(z\pm s/2)$. The operator
$\mathcal D_w^X$ is the known sum of coordinate and weight terms on $X$ (and, in the induction below, its logarithmic replacements). A prime here differentiates with respect to $\zeta$, so $v'(\zeta)=(w-\zeta)^{-2}$.

Writing the two root derivatives in center/separation coordinates and differentiating the explicit normalization gives
\begin{equation}\label{log:ward:eq:finiteWard}
\begin{split}
\langle T(w)Q_s(z)X\rangle
={}&\Bigg[\mathcal D_w^X+\frac{v_-+v_+}{2}\partial_z
 +(v_+-v_-)\partial_s\\
&\quad+\frac{25}{48}\frac{v_+-v_-}{s}
 +\frac5{96}(v'_-+v'_+)\Bigg]\langle Q_s(z)X\rangle\\
&+\frac5{96}|s|^{-5/4}
 \frac{s^2}{[(w-z)^2-s^2/4]^2}\,G_X.
\end{split}
\end{equation}
We take all derivatives at positive separation in the distributional sense.
This follows by substituting \eqref{log:ward:eq:pair} in the density Ward identity, including the identity-channel remainder.

The original density pair is
$r^{-5/24}G_X+r^{25/24}\langle Q_sX\rangle$.
The identity-channel contribution left after subtracting
$r^{-5/24}\langle T(w)X\rangle$ is
\[
\frac5{96}r^{-5/4}
\left[v'_-+v'_+-2\frac{v_+-v_-}{s}\right]G_X.
\]
Since
\begin{equation}\label{log:ward:eq:rational}
\frac{v_+-v_-}{s}=\frac1{(w-z)^2-s^2/4},\qquad
v'_-+v'_+-2\frac{v_+-v_-}{s}
=\frac{s^2}{[(w-z)^2-s^2/4]^2},
\end{equation}
this is the last line of \eqref{log:ward:eq:finiteWard}. It is $O(r^{3/4})$ on separated compact configurations, because $2-5/4=3/4$.

\subsection{The weak limit of the separation derivative}
The limiting weight in the square bracket is
\begin{equation}\label{log:ward:eq:weight}
\frac{25}{48}+2\frac5{96}=\frac58.
\end{equation}
Moreover,
\begin{equation}\label{log:ward:eq:logderivative}
s\partial_s\log(\ell/|s|)=-\frac12,
\qquad
s\partial_s=\frac12\left(r\partial_r-i\partial_\theta\right).
\end{equation}
We extract the separation derivative in the weak Ward identity by averaging over a logarithmic window.

Choose $\psi_{\rm av}\in C_c^\infty(\mathbb R)$ of integral one and average the finite identity over
$s=\epsilon\exp(\lambda+i\theta)$ with weight
$\psi_{\rm av}(\lambda)d\lambda\,d\theta/(2\pi)$. Test $z$ and the other scalar coordinates smoothly on a separated compact set. The joint limit makes this average converge to the same limit as $\epsilon\downarrow0$.

For the bounded convergent family $Z_s$, integration by parts gives
\begin{equation}\label{log:ward:eq:IBP}
\int\psi_{\rm av}(\lambda)\frac{d\lambda\,d\theta}{2\pi}
 s\partial_s\langle Z_sX\rangle
=-\frac12\int\psi_{\rm av}'(\lambda)\frac{d\lambda\,d\theta}{2\pi}
 \langle Z_sX\rangle\longrightarrow0.
\end{equation}
The angular derivative integrates to zero. The final limit uses direction independence and $\int\psi_{\rm av}'=0$. The estimate \eqref{log:eq:L-rate} bounds the remainder after this integration by parts.

In \eqref{log:ward:eq:finiteWard},
$v_+-v_-=s v'(z)+O(s^3)$ and
$(v_-+v_+)/2=v(z)+O(s^2)$.
After integration by parts, their errors have size
$O(r^2[1+|\log r|])$ on the required fixed tests. The multiplication errors have the same bound. Inserting
$Q_s=Z_s+\kappa\log(\ell/r)\Eo$
and subtracting the established scalar Ward identity cancels the terms proportional to $\log(\ell/r)$.
The only nonvanishing extra term is
\begin{equation}\label{log:ward:eq:mix}
-\frac\kappa2\frac{v_+-v_-}{s}\langle\Eo(z)X\rangle
\longrightarrow
-\frac{\kappa/2}{(w-z)^2}\langle\Eo(z)X\rangle.
\end{equation}
Together with \eqref{log:ward:eq:IBP}, the vanishing identity remainder and \eqref{log:ward:eq:weight}, this proves \eqref{log:ward:eq:Ward} for one new logarithmic slot.

For several logarithmic slots, we first fix the positive pair regulators at all but one slot and apply the identity there. Repeating the argument produces a replacement term at each logarithmic slot. Since the joint Cauchy estimate identifies the iterated limits with the joint limit, we may differentiate against smooth tests after all the pair regulators have been removed. For additional $T$ and $\bar T$ slots, keep their mutually disjoint
contours fixed while applying the finite mixed Ward hierarchy of
\cite[Theorem~4.4]{PaperII} at the positive pair regulators.  The same
integration by parts acts only on the pair variables, so each existing
stress contour and either chiral derivative is a fixed bounded
completion.  Remove the logarithmic regulators by the joint Cauchy
estimate and the stress regulators by the predecessor hierarchy.
Finite multilinear telescoping identifies all orders with the common
raw limit.  This proves both chiral Ward identities for every fixed
mixed word, including the replacement term at each logarithmic slot.

In particular, the sequential singular expansion is
\begin{equation}\label{log:ward:eq:TL}
T(w)L_\ell(z)=
\frac{(5/8)L_\ell(z)-(\kappa/2)\Eo(z)}{(w-z)^2}
+\frac{\partial_zL_\ell(z)}{w-z}
+\text{a term regular in $w$ at $z$},
\end{equation}
in this common separated testing class. The antiholomorphic identity follows by reflection with the corresponding derivatives. Thus the two dilation weights on $(\Eo,L_\ell)$ are triangular, with off-diagonal coefficient $-\kappa/2$ in each chiral part.

\subsection{Finite conformal covariance and low-point consequences}
\begin{proposition}\label{log:ward:prop:cov}
Let $f:U\to U^\prime$ belong to the finite-hole class of \cite[Section~10, Theorem~10.1(ii)]{StressPaper}. Such a map is conformal between the stated spherical domains and extends holomorphically with nonzero derivative across their analytic boundary components. In separated correlations,
\begin{align}\label{log:eq:cov}
\Eo_{f(U)}(f(z))&=|f'(z)|^{-5/4}\Eo_U(z),\notag\\
L_{\ell;f(U)}(f(z))
&=|f'(z)|^{-5/4}
\left[L_{\ell;U}(z)+\kappa\log|f'(z)|\Eo_U(z)\right].
\end{align}
For several logarithmic slots we expand the product of these brackets. Each remaining scalar primary carries its usual factor.
\end{proposition}

\begin{proof}
Under a fixed analytic map, the midpoint and separation of the transformed pair are
\begin{align}\label{log:ward:eq:midpoint}
\frac{f(z-s/2)+f(z+s/2)}2
 &=f(z)+\frac{f''(z)}8s^2+O(s^4),\\
f(z+s/2)-f(z-s/2)
 &=f'(z)s+\frac{f'''(z)}{24}s^3+O(s^5).\label{log:ward:eq:separation}
\end{align}
The product of the two density covariance factors is
$|f'(z)|^{-5/24}[1+O(r^2)]$.
Combining this with the collision normalization gives weight
$|f'(z)|^{-5/4}$ for $Q_s$, plus an identity remainder $O(r^{3/4})$ and a multiplication remainder $O(r^2[1+|\log r|])$. These estimates are uniform on the separated compact test supports.
The identity remainder vanishes because $2-5/4>0$.

The transformed separation has length
$r'=|f'(z)|r[1+O(r^2)]$, so
\begin{equation}\label{log:ward:eq:logchange}
\log(\ell/r')=\log(\ell/r)-\log|f'(z)|+O(r^2).
\end{equation}
Use the scalar covariance in the counterterm. The last logarithm in \eqref{log:ward:eq:logchange} yields the positive mixing term in \eqref{log:eq:cov}.
The sign agrees with \eqref{log:ward:eq:mix}, whose Ward convention differentiates the inverse pullback.

The coefficient of the logarithm is evaluated at the transformed midpoint $m'=(f(z-s/2)+f(z+s/2))/2$. To replace it by its value at $f(z)$ in a separated smooth pairing costs $O(r^2[1+|\log r|])$, by \eqref{log:ward:eq:midpoint} and the bounded first derivative of the disk pairing on compact sets. In source distributions the same estimate follows by moving the displacement onto the test. More generally a midpoint displacement $h$ in the three-point prefactor costs $O(|h|[1+|\log r|])$ on separated compact triples.

For the midpoint shift and the variable separation, use the same temporary smooth averaging in logarithmic radius and angle as in the Ward proof above. The map of these variables and the midpoint is a smooth diffeomorphism on the fixed compact averaging region, with the Taylor bounds above. Transfer it to the test and use the uniform distributional convergence of $Z_s$. The midpoint displacement changes that test by $O(r^2)$ in each fixed seminorm. The original raw limit exists independently and has the same average. This proves the assertion with one logarithmic insertion. Finite joint convergence and finite expansion give the assertion for any fixed number of slots.
The map class is the finite-hole class of \cite[Section~10, Theorem~10.1(ii)]{StressPaper}, for which the input density covariance is available.
\end{proof}

\subsection{The finite constants in the two- and three-point functions}
\begin{proposition}[Canonical low-point normalization]
\label{log:calibration}
For the pair prescription \eqref{log:eq:L-definition}, the finite constant
in $\langle L_\ell\Phi\Phi\rangle$ is the same $C_{LL}$ as in
\eqref{log:eq:LL}.  Explicitly,
\begin{equation}
 \langle L_\ell(z)\Phi(u)\Phi(v)\rangle
 =\frac{|u-v|^{25/24}}{|z-u|^{5/4}|z-v|^{5/4}}
 \left[C_{LL}+\kappa C_\circ
    \log\frac{|z-u||z-v|}{\ell|u-v|}\right].
 \label{log:eq:L3}
\end{equation}
\end{proposition}

\begin{proof}
Let
\[
F(z;u,v)=\frac{|u-v|^{25/24}}{|z-u|^{5/4}|z-v|^{5/4}}.
\]
Möbius covariance in Proposition~\ref{log:ward:prop:cov} gives
\begin{equation}\label{log:ward:eq:LPhiPhi}
\langle L_\ell(z)\Phi(u)\Phi(v)\rangle
=F(z;u,v)\left[
B+\kappa C_\circ\log\frac{|z-u||z-v|}{\ell|u-v|}
\right].
\end{equation}
Indeed the length inside the logarithm gains the factor $|f'(z)|$ under a Möbius map. Subtracting that logarithm from the correlation divided by $F$ leaves a Möbius-invariant distribution on distinct triples and hence a constant. The displayed function is its smooth representative.

Set $u=w-s/2$, $v=w+s/2$ in \eqref{log:ward:eq:LPhiPhi}, form the centered pair at $w$, and subtract its scalar counterterm. Since $\langle L_\ell\rangle=0$ and \eqref{log:eq:EL} holds, the sequential limit is
\[
|z-w|^{-5/2}\left[B+2\kappa C_\circ\log(|z-w|/\ell)\right].
\]
Comparison with \eqref{log:eq:LL} yields
\begin{equation}\label{log:eq:constant}
B=C_{LL}.
\end{equation}
The product $O(|s|^2)\log(1/|s|)$ tends to zero in this fixed-distance limit, justifying the substitution in the logarithm's coefficient.
\end{proof}

The logarithmic three-point form also appears in \cite[(21)]{Gurarie}
and \cite[(1.24)]{CamiaFengEnergy}. Camia and Feng discuss the finite
constants in their normalization in \cite[(1.27)--(1.28)]{CamiaFengEnergy}.
Here the equality \eqref{log:eq:constant} follows from the two collision
limits with the same subtraction at length $\ell$.

For the plane four-density correlation, put $z_\pm=z\pm re^{i\theta}/2$ and
$H=r|u-v|/(|z-u||z-v|)$. On a compact set $K$ of distinct triples
$(z,u,v)$, multiplying \eqref{log:eq:L-rate} by the two separated density
marks and using \eqref{eq:scalar-threepoint} and \eqref{log:eq:L3} gives
\[
 \frac{\langle\Phi(z_-)\Phi(z_+)\Phi(u)\Phi(v)\rangle}
 {\langle\Phi(z_-)\Phi(z_+)\rangle\langle\Phi(u)\Phi(v)\rangle}
 =1+H^y\bigl[C_{LL}+C_{\log}\log(1/H)\bigr]
       +O_K\!\left(r^{y+\eta}(1+|\log r|)\right).
\]
The two disconnected factors are $r^{-2x}$ and $|u-v|^{-2x}$.
The logarithms of $\ell$ cancel. All prefactors use the actual
midpoint $z$, which may vary in $K$, and the error is uniform in
$\theta$. For the complex cross-ratio
$\xi=(z_+-z_-)(u-v)/[(z_+-u)(z_--v)]$ one has
$|\xi|=H(1+O_K(r))$. Replacing $H$ by $|\xi|$ costs
$O_K(r^{y+1}(1+|\log r|))$, within the stated remainder since
$0<\eta<1$. When the two spectators also coalesce, the corresponding
estimate with both pair widths is Proposition~\ref{app:prop:two-pair}.

The equality of the two finite constants in Proposition~\ref{log:calibration} uses the canonical pair prescription.
For a separately shifted field $L^{(u)}=L+u\Eo$, the finite
$L^{(u)}\Phi\Phi$ coefficient is $C_{LL}+uC_\circ$, whereas the
$L^{(u)}L^{(u)}$ constant is $C_{LL}+2uC_\circ$ because
$\langle\Eo L\rangle=C_\circ|z-w|^{-5/2}$ and
$\langle\Eo\Eo\rangle=0$.  Subsequent mixed-fusion coefficients use
the former coefficient.

\section{The leading logarithmic--density fusion}
\label{app:sec:leading}\label{sec:log-applications}

We now bring $L_\ell$ close to a density mark and ask how well a single density insertion describes what is seen outside a larger disk. Paper~II's annular estimate controls the error for every connection visible there. We write $\eta$ for the exponent in \eqref{log:eq:L-rate} and fix $0<\gamma<x$. At a cut of radius $s$, equations \eqref{eq:old-row-bounds} and \eqref{log:eq:L-row} give
\begin{equation}\label{app:eq:local-bounds}
 \|\Phi\|_{s,*}\le Cs^{-x},\quad
 \|\Eo\|_{s,*}\le Cs^{-y},\quad
 \|L_\ell\|_{s,*}\le Cs^{-y}(1+|\log(\ell/s)|).
\end{equation}

\subsection{Propagation of an odd number of marks}

An annulus can screen the details of a cluster carrying an odd number of marks. At mesh
$a$, let $K_{s,d}^a$ be the annular kernel from a cut of radius $s$
to one of radius $d$. It acts on the marked partitions of Section~\ref{sec:setting} by the parity rule. Let $F_d^a$ be the positive outgoing row of one
canonically normalized density root at the center, and set
\begin{equation}\label{app:eq:reference-row}
 m_d^a=F_d^a(\mathbf1),\qquad
 \sigma_d^a=F_d^a/m_d^a.
\end{equation}
Here $m_d^a\asymp d^{-x}$ after the fixed-scale mesh limit, by
\cite[(6.5)]{PaperII}. The row $F_d^a$ includes the
root normalization. $K_{s,d}^a$ retains its original subprobability
mass.

For any signed row $\xi$ supported on realizable inputs of odd total
parity, Paper~II's signed screening estimate gives
\begin{align}
 \bigl\|\xi K_{s,d}^a-
       (\xi K_{s,d}^a\mathbf1)\sigma_d^a\bigr\|_{\mathrm{var}}
 &\le C\alpha_1^a(s,d)\alpha_1^a(2s,d/4)
                         \|\xi\|_{\mathrm{var}},
 \label{app:eq:odd-projection}\\
 \|\xi K_{s,d}^a\|_{\mathrm{var}}
 &\le C\alpha_1^a(s,d)\|\xi\|_{\mathrm{var}}.
 \label{app:eq:odd-propagation}
\end{align}
These are \cite[(6.6)--(6.7)]{PaperII}.
$\alpha_1^a$ denotes the ordinary open one-arm probability, with
fixed geometric buffers absorbed in $C$. Their hypotheses permit
three odd blocks, and any number of even blocks. An open circuit joins the surviving odd marks into a single block. The bound includes the probability of survival of each input. By the one-arm ratio and quasi-multiplicativity in
\cite[(6.8)]{PaperII}, the first arm factor is at most
$C(s/d)^x$ after the fixed-scale mesh limit. The second is at most
$C_\gamma(s/d)^\gamma$. Write $\limsup_{\rm reg}$ for the upper limit with the mesh removed first as in Section~\ref{sec:setting}. If
$\limsup_{\rm reg}\|\xi_s^a\|_{\mathrm{var}}\le Cs^{-x}$, then
\begin{equation}\label{app:eq:physical-projection}
 \limsup_{\rm reg}
 \|\xi_s^aK_{s,d}^a-b_s^aF_d^a\|_{\mathrm{var}}
 \le C_\gamma d^{-x}(s/d)^\gamma,
 \qquad
 b_s^a=\frac{\xi_s^aK_{s,d}^a\mathbf1}{m_d^a}.
\end{equation}
This is \cite[(6.9)]{PaperII}. The coefficients $b_s^a$
are bounded in the same order of limits, by
\eqref{app:eq:odd-propagation}. 

\subsection{Fusion at a running reference length}
Choosing the reference length equal to the distance to the density removes the scale logarithm and isolates the leading amplitude.

\begin{theorem}[Leading logarithmic--density fusion]
\label{app:thm:leading-L}
For $|u|=1$ and $0<\rho<cd$, with $c>0$ a sufficiently small fixed
geometric constant,
\begin{equation}\label{app:eq:leading-L}
 \bigl\|\rho^yL_\rho(z)\Phi(z+\rho u)
                  -C_{LL}\Phi(z)\bigr\|_{d,*}
 \le C_\gamma d^{-x}(\rho/d)^\gamma.
\end{equation}
At any fixed reference length $\ell>0$ this gives
\begin{align}\label{app:eq:leading-L-fixed}
 &\bigl\|\rho^yL_\ell(z)\Phi(z+\rho u)
  -[C_{LL}+\kappa C_\circ\log(\rho/\ell)]\Phi(z)\bigr\|_{d,*}
 \\
 &\hspace{17mm}\le
 C_\gamma d^{-x}(\rho/d)^\gamma
                 [1+|\log(\rho/\ell)|].\notag
\end{align}
The constants are uniform in the pair direction. These are
complete-record estimates, including mesh-dependent bounded tests.
For a fixed finite separated spectator word, its completion bound
is included in $C_\gamma$.
\end{theorem}

\begin{proof}
After translating $z$ to zero, we surround $0$ and $\rho u$ by disjoint disks of radius $\rho/8$ inside a common cut of radius $s=3\rho$. We take the mesh limit with the logarithmic pair regulator smaller than $\rho/100$, then remove the regulator at fixed $\rho$. Let $\xi_\rho^a$ denote the resulting admissible
row family for the packet
\begin{equation}\label{app:eq:L-packet}
 \rho^yL_\rho(0)\Phi(\rho u).
\end{equation}
At the logarithmic source cut, the reference length $\rho$ differs
from the cut radius $\rho/8$ by a fixed factor. Equation
\eqref{app:eq:local-bounds} therefore bounds its row by
$C\rho^{-y}$. The separate density row has mass at most
$C\rho^{-x}$. Filling the remaining region and joining the two
partitions is a substochastic operation. It follows that
\begin{equation}\label{app:eq:L-packet-bound}
 \limsup_{\rm reg}\|\xi_\rho^a\|_{\mathrm{var}}
 \le C\rho^y\rho^{-y}\rho^{-x}=C\rho^{-x}.
\end{equation}

Before we add the density, each term of the finite logarithmic regulator has zero or two local odd blocks. The density adds one odd mark, so a surviving record has one or three odd blocks. A merger may reduce three to one, but it preserves total parity and we still record the even blocks. These are the hypotheses for the projection \eqref{app:eq:physical-projection}, which we now apply to \eqref{app:eq:L-packet-bound}:
\begin{equation}\label{app:eq:L-projection}
 \limsup_{\rm reg}
 \|\xi_\rho^aK_{3\rho,d}^a-b_\rho^aF_d^a\|_{\mathrm{var}}
 \le C_\gamma d^{-x}(\rho/d)^\gamma.
\end{equation}
The remaining task is to identify $b_\rho^a$ to the required
accuracy at this same cut.

Put a remote density at $v=2d$, outside $B_d(0)$. Multiply its
exterior completion by $d^x$ and denote the resulting test by
$\varphi_d^a$. Its own necessary root arm makes it uniformly
bounded on every outgoing odd record. Evaluating the normalized density two-point function at the two centers, we find
\begin{equation}\label{app:eq:detector}
 \limsup_{a\downarrow0}\|\varphi_d^a\|_\infty\le C,
 \qquad
 F_d^a(\varphi_d^a)\longrightarrow
                  2^{-2x}d^{-x}>0.
\end{equation}
These are the detector and its positive calibration in
\cite[(6.12)]{PaperII}. The detector joins the entire
outgoing partition to the remote-root experiment before imposing
the final even-parity rule.

Testing the difference in \eqref{app:eq:L-projection} with $\varphi_d^a$ bounds $|b_\rho^a-C_{LL}|F_d^a(\varphi_d^a)$ by the projection error times $\|\varphi_d^a\|_\infty$ plus the absolute error in the correlation used as the test. Since $\|F_d^a\|/F_d^a(\varphi_d^a)$ is bounded by \eqref{app:eq:reference-row} and \eqref{app:eq:detector}, the triangle inequality gives the same bound, up to a constant, for the row with coefficient $C_{LL}$.

Taking the reference length $\ell=\rho$ in the logarithmic three-point function \eqref{log:eq:L3} and dividing by the density two-point function, we obtain
\begin{align}\label{app:eq:L-detector-ratio}
 \frac{\rho^y
     \langle L_\rho(0)\Phi(\rho u)\Phi(v)\rangle}
      {\langle\Phi(0)\Phi(v)\rangle}
 ={}&\left|1-\frac{\rho u}{v}\right|^{25/24}
 \left[C_{LL}-\kappa C_\circ
                 \log\left|1-\frac{\rho u}{v}\right|\right].
\end{align}
The minus sign follows because the logarithm in
\eqref{log:eq:L3} becomes
$\log(|v|/|v-\rho u|)$. At $v=2d$, the right side of
\eqref{app:eq:L-detector-ratio} differs from $C_{LL}$ by
$O(\rho/d)$, uniformly in $u$, since both functions of $\rho u/v$
have bounded first derivatives on its closed disk of radius $1/4$.
Consequently
\begin{equation}\label{app:eq:L-detector-error}
 \limsup_{\rm reg}
 \left|\bigl(\xi_\rho^aK_{3\rho,d}^a-C_{LL}F_d^a\bigr)
                       (\varphi_d^a)\right|
 \le Cd^{-x}\rho/d.
\end{equation}

Apply this comparison to
\eqref{app:eq:L-projection} and
\eqref{app:eq:L-detector-error}. Since $\gamma<x<1$, the term
$\rho/d$ is bounded by $(\rho/d)^\gamma$. This proves
\eqref{app:eq:leading-L}. The norm projection gives uniformity over bounded completions, and the two-density test fixes the coefficient.

Finally, the reference-length identity \eqref{log:eq:length} reads
\begin{equation}\label{app:eq:length-change}
 L_\ell=L_\rho+\kappa\log(\rho/\ell)\Eo.
\end{equation}
Combine \eqref{app:eq:leading-L} with the scalar--density fusion
\cite[Theorem~4.5]{PaperII}, in its original norm,
\begin{equation}\label{app:eq:leading-E}
 \|\rho^y\Eo(z)\Phi(z+\rho u)-C_\circ\Phi(z)\|_{d,*}
 \le C_\gamma d^{-x}(\rho/d)^\gamma.
\end{equation}
The triangle inequality and \eqref{app:eq:length-change} give
\eqref{app:eq:leading-L-fixed}.
\end{proof}

\section{Nested density collisions and the symmetric triple coefficient}
\label{app:sec:nested}

The separation inside a density pair and the distance to a third density give two small scales. We keep the scalar counterterm as an insertion because this separates the error made inside the close pair from the error made when the pair approaches the third density.

Let $z_\pm=z\pm r e^{i\theta}/2$, and put the third root at
$z+\rho u$, where $|u|=1$ and $0<r<\rho/100,\quad \rho<cd$. With the centered
pair notation of Section~\ref{sec:log-construction},
\begin{equation}\label{app:eq:Q-definition}
 Q_r(z,\theta)
 =r^{-25/24}
   \left[\Phi(z_-)\Phi(z_+)-r^{-5/24}\mathbf1\right].
\end{equation}
 The mesh limit and the
other local field-regulator limits are taken at fixed positive
$r,\rho,d$ before a collision limit.

\begin{theorem}[Uniform renormalized nested limit]
\label{app:thm:nested}
Under the logarithmic construction and the preceding conventions,
\begin{align}\label{app:eq:nested}
 &\left\|\rho^y
   \left[Q_r(z,\theta)-\kappa\log(\rho/r)\Eo(z)\right]
       \Phi(z+\rho u)-C_{LL}\Phi(z)\right\|_{d,*}
 \\
 &\quad\le C_\gamma d^{-x}
  \left[(r/\rho)^\eta\{1+\log(\rho/r)\}
                         +(\rho/d)^\gamma\right].\notag
\end{align}
In particular, the normalized error $d^x$ times the left side
tends to zero whenever $r/\rho\to0$ and $\rho/d\to0$, at arbitrary
relative rates. For a fixed exterior cut this is convergence to
$C_{LL}\Phi(z)$ in its complete-record norm.
\end{theorem}

\begin{proof}
Apply \eqref{log:eq:L-rate} at the local cut $\rho/8$, with reference
length $\rho$. Fixed changes in the cut radius affect only the
constant. Thus
\begin{equation}\label{app:eq:nested-local}
 \left\|Q_r(z,\theta)-\kappa\log(\rho/r)\Eo(z)-L_\rho(z)
       \right\|_{\rho/8,*}
 \le C\rho^{-y}(r/\rho)^\eta[1+\log(\rho/r)].
\end{equation}
Glue this error to the nearby density in a separate disk of radius
$\rho/8$, and multiply by $\rho^y$. Equation
\eqref{app:eq:local-bounds} and contraction of the gluing kernel
bound the resulting row on $B_{3\rho}(z)$ by
\begin{equation}\label{app:eq:nested-packet-error}
 C\rho^{-x}(r/\rho)^\eta[1+\log(\rho/r)].
\end{equation}
This row is supported on inputs of odd total parity, just as in
the proof of \eqref{app:eq:L-packet-bound}. Propagate it to $d$
using \eqref{app:eq:odd-propagation}. Its necessary one-arm factor
is at most $C(\rho/d)^x$ in the stated order of limits. The
propagated bound is consequently
\begin{equation}\label{app:eq:nested-propagated-error}
 Cd^{-x}(r/\rho)^\eta[1+\log(\rho/r)].
\end{equation}

The remaining term is $\rho^yL_\rho(z)\Phi(z+\rho u)$.
Theorem~\ref{app:thm:leading-L} bounds its difference from
$C_{LL}\Phi(z)$ by $C_\gamma d^{-x}(\rho/d)^\gamma$.
Adding this bound to \eqref{app:eq:nested-propagated-error} proves
\eqref{app:eq:nested}. Each scale ratio has its own vanishing
factor because $t^\eta[1+\log(1/t)]\to0$ as $t\downarrow0$.
\end{proof}

To recover the expansion of the original pair, we add the scalar term back into \eqref{app:eq:nested} and apply \eqref{app:eq:leading-E}:
\begin{align}\label{app:eq:nested-raw}
 \rho^yQ_r(z,\theta)\Phi(z+\rho u)
 ={}&[C_{LL}+\kappa C_\circ\log(\rho/r)]\Phi(z)
                                      +\mathcal R_{r,\rho},\\
 \|\mathcal R_{r,\rho}\|_{d,*}
 \le{}&C_\gamma d^{-x}
 \left[(r/\rho)^\eta\{1+\log(\rho/r)\}
    +(\rho/d)^\gamma\{1+\log(\rho/r)\}\right].\notag
\end{align}

\subsection{Boundary behavior of the fixed-shape triple coefficient}

Paper~II constructs a common leading coefficient for a
triple of density roots. For distinct fixed points
$\zeta_1,\zeta_2,\zeta_3$, it is
\begin{equation}\label{app:eq:triple-amplitude}
 \mathcal C(\zeta_1,\zeta_2,\zeta_3)
 =\lim_{R\to\infty}R^{2x}
   \langle\Phi(\zeta_1)\Phi(\zeta_2)\Phi(\zeta_3)\Phi(R)\rangle.
\end{equation}
The existence and symmetry of this limit, and the bound
\begin{equation}\label{app:eq:triple-leading}
 \left\|\rho^{2x}\prod_{j=1}^3\Phi(z+\rho\zeta_j)
          -\mathcal C(\zeta_1,\zeta_2,\zeta_3)\Phi(z)\right\|_{d,*}
 \le C_{\boldsymbol\zeta,\gamma}d^{-x}(\rho/d)^\gamma,
\end{equation}
are \cite[Appendix~A, Proposition~A.1 and (A.1)]{PaperII}.
The constants there are uniform on bounded template families whose
three points remain a fixed positive distance apart. The function
$\mathcal C$ is one four-density correlation with a field at
infinity.

The logarithmic pair estimate determines its behavior near the
boundary where two template points merge.

\begin{proposition}[A logarithmic boundary expansion of the triple]
\label{app:prop:triple-boundary}
For $|u|=1$ and $\epsilon\downarrow0$,
\begin{align}\label{app:eq:triple-boundary}
 &\epsilon^{2x}
 \mathcal C(-\epsilon e^{i\theta}/2,
                \epsilon e^{i\theta}/2,u)
 \\
 &\quad=1+\epsilon^y
 \left[C_{LL}+\kappa C_\circ\log(1/\epsilon)
   +O\!\left(\epsilon^\eta[1+\log(1/\epsilon)]\right)\right].\notag
\end{align}
The error is uniform in $u$ and $\theta$. Since the coefficient is symmetric in its three arguments, permutation yields its expansion at the other two close-pair boundaries.
\end{proposition}

\begin{proof}
The pair identity \eqref{app:eq:Q-definition}, with $r=\epsilon$,
is
\begin{equation}\label{app:eq:triple-pair-identity}
 \epsilon^{2x}
     \Phi(-\epsilon e^{i\theta}/2)
     \Phi(\epsilon e^{i\theta}/2)
 =\mathbf1+\epsilon^yQ_\epsilon(0,\theta).
\end{equation}
Use \eqref{app:eq:nested-local} at a fixed local cut and reference
length one to replace $Q_\epsilon$ by
$L_1+\kappa\log(1/\epsilon)\Eo$. The local error has norm at most
$C\epsilon^\eta[1+\log(1/\epsilon)]$. After joining the density
at $u$, its odd packet has the same bound at a fixed enclosing cut.

To see that this error remains bounded uniformly in the far-probe
limit, take a cut of radius comparable to $R$ separating the
packet from the root at $R$. Equation
\eqref{app:eq:odd-propagation} bounds the propagated error by
$CR^{-x}\epsilon^\eta[1+\log(1/\epsilon)]$. The remote root's
completion has bound $CR^{-x}$ before multiplication by $R^{2x}$.
Thus the normalized four-point error is at most
$C\epsilon^\eta[1+\log(1/\epsilon)]$ uniformly for large $R$.
This justifies taking the limit in \eqref{app:eq:triple-amplitude}
after the pair replacement.

The identity term in \eqref{app:eq:triple-pair-identity} has limit
one, since $R^{2x}|R-u|^{-2x}\to1$. The scalar three-point formula
\cite[(4.11)]{PaperII} gives
\begin{equation}\label{app:eq:triple-E-coefficient}
 \lim_{R\to\infty}R^{2x}
       \langle\Eo(0)\Phi(u)\Phi(R)\rangle=C_\circ.
\end{equation}
Similarly, \eqref{log:eq:L3} with $\ell=1$ gives
\begin{equation}\label{app:eq:triple-L-coefficient}
 \lim_{R\to\infty}R^{2x}
       \langle L_1(0)\Phi(u)\Phi(R)\rangle=C_{LL}.
\end{equation}
Indeed, its logarithm is $\log(R/|R-u|)$ and tends to zero,
while the nonlogarithmic prefactor tends to one after normalization.
Substitute these limits and the uniform error into
\eqref{app:eq:triple-pair-identity}. This proves
\eqref{app:eq:triple-boundary}. Symmetry follows from that of
\eqref{app:eq:triple-amplitude}.
\end{proof}

The proposition relates different close-pair boundaries through one
symmetric three-density coefficient. The comparable-scale interior of
the triple shape space is still represented by $\mathcal C$ itself.

\section{Two disjoint density pairs}
\label{app:sec:two-pair}

With two disjoint pairs, a geometric correction from one pair can be amplified by the logarithm of the other separation. We determine the correction at all relative rates of collapse.

Take two centers $z,w$, let $D=|z-w|$, and choose pair separations
$r e^{i\theta}$ and $s e^{i\psi}$ with $r,s<D/100$. Define the
normalized four-density correlation
\begin{align}\label{app:eq:four-ratio}
 G^{(4)}_{r,s}
 ={}&(rs)^{2x}
 \bigl\langle
 \Phi(z-r e^{i\theta}/2)\Phi(z+r e^{i\theta}/2)
 \\
 &\hspace{26mm}\cdot
 \Phi(w-s e^{i\psi}/2)\Phi(w+s e^{i\psi}/2)
 \bigr\rangle.\notag
\end{align}
It is divided by the product of the two internal pair correlations.
Put $t_r=\log(D/r)$ and $t_s=\log(D/s)$. These logarithms will be
written explicitly whenever a bound couples the two scales.

\begin{proposition}[Two-pair expansion]
\label{app:prop:two-pair}
The two-pair correlation satisfies
\begin{equation}\label{app:eq:two-pair}
 G^{(4)}_{r,s}
 =1+(rs/D^2)^y
 \left[C_{LL}+\kappa C_\circ\log\frac{D^2}{rs}
                          +\mathcal E_{r,s}\right],
\end{equation}
where
\begin{align}\label{app:eq:two-pair-error}
 |\mathcal E_{r,s}|
 \le C\bigl[&(r/D)^\eta(1+t_r)+(s/D)^\eta(1+t_s)
 \\
             &+t_r(s/D)^2+t_s(r/D)^2\bigr].\notag
\end{align}
The directions $\theta,\psi$ are unrestricted. When $r/s$ remains
in a fixed compact subset of $(0,\infty)$ and
$\epsilon=\max(r,s)/D\to0$, the error is
$O(\epsilon^\eta[1+\log(1/\epsilon)])$.

At arbitrary relative rates, the more precise form is
\begin{align}\label{app:eq:two-pair-exact-geometry}
 G^{(4)}_{r,s}=1+(rs/D^2)^y
 \Bigg[&C_{LL}
 +\kappa C_\circ t_r
       \left|1-\frac{s^2e^{2i\psi}}{4(z-w)^2}\right|^{-y}
 \\
 &+\kappa C_\circ t_s
       \left|1-\frac{r^2e^{2i\theta}}{4(z-w)^2}\right|^{-y}
 +\widetilde{\mathcal E}_{r,s}\Bigg],\notag
\end{align}
with
\begin{equation}\label{app:eq:two-pair-precise-error}
 |\widetilde{\mathcal E}_{r,s}|
 \le C\bigl[(r/D)^\eta(1+t_r)+(s/D)^\eta(1+t_s)\bigr].
\end{equation}
Each term on the right tends to zero with its own radius. Thus the remainder in \eqref{app:eq:two-pair-exact-geometry} vanishes as soon as $r/D$ and $s/D$ both tend to zero.
\end{proposition}

\begin{proof}
Use reference length $\ell=D$ at both centers. For this proof write
\begin{equation}\label{app:eq:two-pair-Z}
 Z_r(z)=Q_r(z,\theta)-\kappa t_r\Eo(z),\qquad
 Z_s(w)=Q_s(w,\psi)-\kappa t_s\Eo(w).
\end{equation}
These are the finite pair subtractions with the limiting scalar.
At fixed pair separations we first take the mesh limit, then remove the scalar regulators. Rewriting \eqref{app:eq:Q-definition} at $z$, we obtain
\begin{equation}\label{app:eq:two-pair-factor}
 r^{2x}\Phi(z-r e^{i\theta}/2)\Phi(z+r e^{i\theta}/2)
   =\mathbf1+r^y[Z_r(z)+\kappa t_r\Eo(z)],
\end{equation}
and the corresponding identity at $w$. Both $Q$ and its scalar
counterterm have zero vacuum mean. Also
$\langle\Eo(z)\Eo(w)\rangle=0$, as proved for the scalar
prescription in \cite[Section~14.3]{PaperII}.
Multiplying the two identities therefore yields
\begin{align}\label{app:eq:two-pair-exact-expansion}
 G^{(4)}_{r,s}-1=(rs)^y
 \bigl[&\langle Z_r(z)Z_s(w)\rangle
       +\kappa t_r\langle\Eo(z)Z_s(w)\rangle
 \\
       &+\kappa t_s\langle Z_r(z)\Eo(w)\rangle\bigr].\notag
\end{align}
This expansion is performed after the fixed-separation continuum
limits, before either pair radius is sent to zero.

Choose disjoint cuts of radius $D/8$ around $z$ and $w$.
Theorem~\ref{log:construction}, including
\eqref{log:eq:L-rate} and \eqref{log:eq:L-row}, gives
\begin{align}\label{app:eq:Z-bounds}
 \|Z_r(z)-L_D(z)\|_{D/8,*}
   &\le CD^{-y}(r/D)^\eta(1+t_r),\\
 \|Z_s(w)-L_D(w)\|_{D/8,*}
   &\le CD^{-y}(s/D)^\eta(1+t_s),\notag\\
 \|Z_r(z)\|_{D/8,*}+\|Z_s(w)\|_{D/8,*}
       +\|L_D(z)\|_{D/8,*}+\|L_D(w)\|_{D/8,*}
   &\le CD^{-y}.\notag
\end{align}
For the last bound, use the first two and the boundedness of
$t^\eta[1+\log(1/t)]$ on $(0,1/100)$. At each finite mesh the
two source experiments are independent before the common
exterior is glued. The completion pairing has norm at most one.
The tensor-product telescoping identity
\begin{equation}\label{app:eq:two-pair-telescoping}
 Z_r\otimes Z_s-L_D\otimes L_D
  =(Z_r-L_D)\otimes Z_s+L_D\otimes(Z_s-L_D)
\end{equation}
and \eqref{app:eq:Z-bounds} consequently imply
\begin{align}\label{app:eq:ZZ-error}
 \bigl|\langle Z_r(z)Z_s(w)\rangle
              -\langle L_D(z)L_D(w)\rangle\bigr|
 \le CD^{-2y}
   \bigl[(r/D)^\eta(1+t_r)+(s/D)^\eta(1+t_s)\bigr].
\end{align}
We have compared both subtractions at common mesh and cuts, so the inequality passes to their joint limit. The two terms in \eqref{app:eq:ZZ-error} come from changing one factor at a time, which is why each logarithm involves only the radius in its own error term.

The mixed pairings in \eqref{app:eq:two-pair-exact-expansion}
can be evaluated more sharply. The scalar three-point formula
\cite[(4.11)]{PaperII}, the definition of $Q_s$, and
$\langle\Eo\Eo\rangle=\langle\Eo\rangle=0$ give
\begin{align}\label{app:eq:EQ-exact}
 \langle\Eo(z)Z_s(w)\rangle
  &=C_\circ
     \left|(z-w)^2-s^2e^{2i\psi}/4\right|^{-y},\\
 \langle Z_r(z)\Eo(w)\rangle
  &=C_\circ
     \left|(z-w)^2-r^2e^{2i\theta}/4\right|^{-y}.
     \notag
\end{align}
For example, the numerator $s^{y-2x}$ in that three-point
formula cancels the factor $s^{-(y-2x)}$ in $Q_s$. The two
distances to $w\pm s e^{i\psi}/2$ multiply to the modulus in
\eqref{app:eq:EQ-exact}. The logarithmic counterterm contributes
zero because it is paired with $\Eo$.

Finally, \eqref{log:eq:LL} at reference length $D$ gives
\begin{equation}\label{app:eq:LL-at-D}
 \langle L_D(z)L_D(w)\rangle=C_{LL}D^{-2y}.
\end{equation}
Substituting \eqref{app:eq:ZZ-error}--\eqref{app:eq:LL-at-D}
into \eqref{app:eq:two-pair-exact-expansion}, and factoring out
$(rs/D^2)^y$, proves
\eqref{app:eq:two-pair-exact-geometry}--\eqref{app:eq:two-pair-precise-error}.

To obtain the simpler form, the function $|1-q|^{-y}$ has bounded
first derivatives for $|q|\le1/4$. Hence, uniformly in direction,
\begin{equation}\label{app:eq:cross-taylor}
 \left|1-\frac{s^2e^{2i\psi}}{4(z-w)^2}\right|^{-y}
      =1+O((s/D)^2),
 \qquad
 \left|1-\frac{r^2e^{2i\theta}}{4(z-w)^2}\right|^{-y}
      =1+O((r/D)^2).
\end{equation}
These errors are multiplied by $t_r$ and $t_s$, respectively.
Together with $t_r+t_s=\log(D^2/(rs))$, this proves
\eqref{app:eq:two-pair}--\eqref{app:eq:two-pair-error}.
When the radii are comparable, both logarithms are
$O(1+\log(1/\epsilon))$ and $\eta<2$ absorbs the quadratic
terms into the stated remainder.
\end{proof}

\subsection{Unequal pair separations}

The cross terms in \eqref{app:eq:two-pair-error} are substantive.
For example, set $s/D=\epsilon$ and
$r/D=\exp(-\epsilon^{-3})$. Then both ratios tend to zero but
$t_r(s/D)^2=\epsilon^{-1}$. Thus that particular bound does not
give an additive $o(1)$ remainder inside the simplified bracket
of \eqref{app:eq:two-pair}. 

Keeping the two geometric factors in \eqref{app:eq:two-pair-exact-geometry}, we can take the two radii to zero independently. By \eqref{app:eq:two-pair-precise-error},
\begin{align}\label{app:eq:two-pair-finite-part}
 &(D^2/(rs))^y(G^{(4)}_{r,s}-1)
 \\
 &\quad-\kappa C_\circ
 \left[
 t_r\left|1-\frac{s^2e^{2i\psi}}{4(z-w)^2}\right|^{-y}
 +t_s\left|1-\frac{r^2e^{2i\theta}}{4(z-w)^2}\right|^{-y}
 \right]
 \longrightarrow C_{LL}\notag
\end{align}
whenever $r/D,s/D\to0$. The factors kept in this subtraction are
the exact scalar--pair correlations from
\eqref{app:eq:EQ-exact}. They preserve the small geometric
correction that an arbitrarily large logarithm of the other pair
can amplify.

\section{The logarithmic coefficient from the scalar null equation}
\label{sec:calibration}

The scalar field satisfies a null equation even when the distant experiment includes a logarithmic insertion. This allows us to compute one more three-point function. We use the angular averages
\begin{align}
 M_r(z)&=\av_\phi r^y\Eo(z)\Phi(z+re^{i\phi})-C_\circ\Phi(z),
 \label{eq:M}\\
 N_r(z)&=\av_\phi r^y L_r(z)\Phi(z+re^{i\phi})-C_{LL}\Phi(z).
 \label{eq:N}
\end{align}
At reference length $r$, both have dilation degree $x$ by \eqref{log:eq:dilation}. We shall determine the constant $a_L$ for which $B_r=N_r-a_LM_r$ has zero order-$r^{3/2}$ coefficient against a separated $\Psi$.
\subsection{The inhomogeneous equation and its normalization}

At infinity we use the coordinate $\zeta=1/w$ with reference length one in that chart. By \eqref{log:eq:cov}, $L(\infty)$ in the plane coordinate is the limit of $|w|^{2y}[L_1(w)-2\kappa\log|w|\,\Eo(w)]$ in separated correlations. Thus \eqref{log:eq:L3} gives
\[
 \langle L(\infty)\Phi(1)\Phi(0)\rangle=C_{LL}.
\]
Define
\begin{equation}\label{eq:FG-log}
 F_0(z,\bar z)=\langle\Eo(\infty)\Phi(1)\Eo(z)\Phi(0)\rangle,
 \qquad
 G(z,\bar z)=\langle L(\infty)\Phi(1)\Eo(z)\Phi(0)\rangle.
\end{equation}
The first function and its nonzero second block are computed in
\cite[Theorem~4.8 and Section~11]{PaperII}.  To justify the scalar null equation
for the second function, keep the pair regulator defining $L$
positive.  It is a finite linear combination of density words from Paper~II
and the scalar subtraction, so the scalar null identity applies.
Move the source derivatives to a compact test and then use
\eqref{log:eq:L-rate}, with a fixed separated stress contour for the
$L_{-2}$ term.  Its limit is the null identity at the $\Eo(z)$
insertion in $G$.  

For a real auxiliary parameter $\delta$ near zero, introduce the
differential operator
\begin{equation}\label{eq:auxiliary-BPZ}
 \mathcal D_\delta=
 \partial_z^2+\frac{3(1-2z)}{2z(1-z)}\partial_z
 -\frac5{64z^2(1-z)^2}+\frac{3\delta}{2z(1-z)}.
\end{equation}
The parameter has the formal meaning $h_\infty=5/8+\delta$.
For an ordinary insertion of that weight at infinity, the global
Ward identities give
\[
 \partial_0F_\delta+\partial_1F_\delta+\partial_zF_\delta=0,
 \qquad
 \partial_1F_\delta+z\partial_zF_\delta
       =(\delta-2h_\Phi)F_\delta.
\]
Substituting these derivatives into the level-two null equation yields $\mathcal D_\delta F_\delta=0$.  We use $\delta$ only as a parameter in this differential equation.

For $G$, the infinity Ward action instead contains
$-\kappa\Eo/2$ by \eqref{log:ward:eq:TL}.  The corresponding dilation
identity is
\[
 \partial_1G+z\partial_zG=-2h_\Phi G-\frac\kappa2F_0.
\]
The extra term from the logarithmic insertion becomes the forcing in the equations for $G$:
\begin{equation}\label{eq:physical-log-BPZ}
 \mathcal D_0G=\frac{3\kappa}{4z(1-z)}F_0,
 \qquad
 \overline{\mathcal D}_0G
    =\frac{3\kappa}{4\bar z(1-\bar z)}F_0.
\end{equation}

\subsection{A single-valued auxiliary solution}

Writing $f=[z(1-z)]^{-5/8}u$ in
\eqref{eq:auxiliary-BPZ} gives
\[
 z(1-z)u''+\left(\frac14-\frac z2\right)u'
       +\left(\frac{15}{16}+\frac{3\delta}{2}\right)u=0.
\]
Hence the hypergeometric parameters are
\begin{equation}\label{eq:log-hypergeom-parameters}
 c=\frac14,\qquad
 a=-\frac14-\sqrt{1+\frac{3\delta}{2}},\qquad
 b=-\frac12-a.
\end{equation}
At $\delta=0$ these are $(-5/4,3/4,1/4)$, as in the
calculation of \cite[Theorem~4.8, Section~11 and Proposition~14.1]{PaperII}.
The normalized local blocks are
\begin{align}
 f_{0,\delta}(z)
 &=[z(1-z)]^{-5/8}\,{}_2F_1(a,b;c;z),\label{eq:log-block0}\\
 f_{1,\delta}(z)
 &=[z(1-z)]^{-5/8}z^{1-c}
       {}_2F_1(a-c+1,b-c+1;2-c;z).
 \label{eq:log-block1}
\end{align}
Their local powers, $-5/8$ and $1/8$, are independent of
$\delta$.  These are the standard hypergeometric solutions
\cite[15.10.2]{DLMF}.

Set $g_j(z)=f_j(1-z)$.  Since $a+b=-1/2$, the equation is invariant
under $z\mapsto1-z$.  Gauss's connection formula
\cite[15.10.21]{DLMF} gives
\[
 \binom{f_0}{f_1}=
 \begin{pmatrix}A&B\\ C&D\end{pmatrix}
 \binom{g_0}{g_1},
\]
where
\begin{align*}
 A&=\frac{\Gamma(c)\Gamma(c-a-b)}
          {\Gamma(c-a)\Gamma(c-b)},&
 B&=\frac{\Gamma(c)\Gamma(a+b-c)}{\Gamma(a)\Gamma(b)},\\
 C&=\frac{\Gamma(2-c)\Gamma(c-a-b)}
          {\Gamma(1-a)\Gamma(1-b)},&
 D&=\frac{\Gamma(2-c)\Gamma(a+b-c)}
          {\Gamma(a-c+1)\Gamma(b-c+1)}.
\end{align*}
For real $\delta$ sufficiently close to zero, all four coefficients are real and nonzero. Because the two exponents at zero differ by $3/4$, the off-diagonal products acquire a nontrivial phase around zero and cannot occur in a single-valued solution. We must also eliminate the off-diagonal terms in the basis $g_0,g_1$ at one. Using the connection matrix above, this fixes the ratio of the two diagonal coefficients as
\begin{equation}\label{eq:gamma-ratio}
 b_{\mathrm{rel}}(\delta)=-\frac{AB}{CD}
 =-\frac{\Gamma(c)^2\Gamma(1-a)\Gamma(1-b)
           \Gamma(a-c+1)\Gamma(b-c+1)}
          {\Gamma(2-c)^2\Gamma(a)\Gamma(b)
           \Gamma(c-a)\Gamma(c-b)}.
\end{equation}
At $\delta=0$ this ratio is the signed coefficient $b_{\mathrm{rel}}(0)=-\kk^2$ of Paper~II, with $\kk$ as in \eqref{eq:psi-two-point}. Fixing the ratio leaves a one-dimensional space of single-valued homogeneous solutions.
For weak solutions, the same conclusion follows by reducing each
ordinary differential equation to its fundamental matrix, as in \cite[Theorem~4.8, Section~11 and Proposition~14.1]{PaperII}. Smoothness is a consequence of
these equations away from $0,1,\infty$.

With a leading coefficient independent of $\delta$, define
\begin{equation}\label{eq:auxiliary-single-valued}
 F_\delta=C_\circ^2
       \bigl(|f_{0,\delta}|^2+b_{\mathrm{rel}}(\delta)|f_{1,\delta}|^2\bigr).
\end{equation}
It is real analytic in $\delta$ on compact sets away from the
punctures.  The resonance of exponents at infinity when $\delta=0$
causes no singularity here because the blocks at zero and the connection
coefficients at one used above are regular there.  Single-valuedness
around zero and one also implies single-valuedness around infinity.
At zero the normalization is
$F_\delta=C_\circ^2|z|^{-5/4}(1+o(1))$, uniformly near
$\delta=0$.

\subsection{Fixing the homogeneous ambiguity}

Differentiate $\mathcal D_\delta F_\delta=0$ at zero.  From
\eqref{eq:auxiliary-BPZ},
\[
 \mathcal D_0\left.\partial_\delta F_\delta\right|_0
       =-\frac3{2z(1-z)}F_0,
\]
and the conjugate equation holds as well.  Consequently
$-\kappa\partial_\delta F_\delta|_0/2$ is a particular
solution of the inhomogeneous equations \eqref{eq:physical-log-BPZ}.
Subtracting this particular solution from $G$ leaves a single-valued solution of both homogeneous equations, hence a multiple of $F_0$.
The leading fusion and the spherical normalization give
\[
 \lim_{z\to0}|z|^{5/4}G(z,\bar z)=C_\circ C_{LL}.
\]
The leading coefficient of $F_\delta$ in
\eqref{eq:auxiliary-single-valued} is independent of $\delta$,
so its derivative contributes nothing to this limit.  We obtain
\begin{equation}\label{eq:physical-G-solution}
 G=\frac{C_{LL}}{C_\circ}F_0
      -\frac\kappa2\left.\partial_\delta F_\delta\right|_0.
\end{equation}

The leading coefficient of each local block in
\eqref{eq:log-block0}--\eqref{eq:log-block1} equals one and
does not depend on $\delta$.  Angular averaging therefore shows
that the relative coefficient of the second scalar block in
\eqref{eq:physical-G-solution} is
\begin{equation}\label{eq:aL-before-derivative}
 \frac{C_{LL}}{C_\circ}-\frac\kappa2
 \left.\frac{d}{d\delta}\log|b_{\mathrm{rel}}(\delta)|\right|_{\delta=0}.
\end{equation}
The first block contributes only at relative order $r^2$ after angular averaging, so the term of relative order $r^{3/2}$ comes entirely from the second block.

To evaluate the derivative, put $\psi=\Gamma'/\Gamma$.  From
\eqref{eq:gamma-ratio}, with $b=-1/2-a$ and $c=1/4$,
\[
 \left.\frac{d}{da}\log|b_{\mathrm{rel}}|\right|_{a=-5/4}
 =-\psi(9/4)+\psi(1/4)-\psi(-5/4)+\psi(3/4)
 =-\frac{48}{5}.
\]
For the last equality, the recurrence
$\psi(v+1)=\psi(v)+1/v$ \cite[5.5.2]{DLMF} gives
$\psi(9/4)=\psi(1/4)+24/5$ and
$\psi(-5/4)=\psi(3/4)+24/5$.
Since $a'(0)=-3/4$ by \eqref{eq:log-hypergeom-parameters}, the chain rule yields
\begin{equation}\label{eq:aL}
 \left.\frac{d}{d\delta}\log|b_{\mathrm{rel}}(\delta)|\right|_{\delta=0}=\frac{36}{5},
 \qquad
 a_L=\frac{C_{LL}}{C_\circ}-\frac{18\kappa}{5}.
\end{equation}
\subsection{The three-point function with \texorpdfstring{$\Psi$}{Psi}}

The weak extraction at the $\Eo(z)\Phi(0)$ pair in
\eqref{eq:physical-G-solution} gives
\begin{equation}\label{eq:L-Phi-Psi-calibration}
 \langle L(\infty)\Phi(1)\Psi(0)\rangle
          =-a_L\kk^2 C_\circ^2.
\end{equation}

To justify the extraction with a separated $L$, first keep its pair regulator fixed. Paper~II's local Euler representation for $\Psi$ applies to each of its separated terms \cite[Sections~12--13]{PaperII}. After smooth testing in the center of the fusing pair, the truncated representation and its tail act on any exterior row. The bound for the tail is the exterior variation bound times an integrable power of the radial variable \cite[Lemma~13.1, (13.7), and Sections~13.6--13.7]{PaperII}. Equation~\eqref{log:eq:L-row} bounds the compensated exterior rows uniformly. We can therefore truncate the radial integral, remove the logarithmic regulator at fixed truncation using \eqref{log:eq:L-rate}, and then remove the truncation. One may center the extraction at the scalar point while translating the density by $-z$. Moving the center back by $O(|z|)$ translates the smooth test. In the leading primary term the linear displacement has zero circular mean, and the resulting $O(|z|^2)$ term is of higher order than $|z|^{3/2}$. The first angular terms of the scalar--density fusion have order $|z|$ by \cite[Section~12]{PaperII}, so their change under this translation also costs $O(|z|^2)$.
The three-point covariance of $\Eo,\Phi,\Psi$ and the logarithmic
Ward action determine all coordinate dependence from
\eqref{eq:L-Phi-Psi-calibration}.  Explicitly,
\begin{align}
 &\langle L_\ell(z)\Phi(u)\Psi(v)\rangle\notag\\
 &\quad=-\kk^2 C_\circ^2
 \frac{|z-u|^{1/4}}
      {|z-v|^{11/4}|u-v|^{11/24}}
 \left[a_L+\kappa\log
       \frac{|z-u||z-v|}{\ell|u-v|}\right].
 \label{eq:log-threepoint-Psi}
\end{align}
The corresponding $\Eo\Phi\Psi$ formula is the same prefactor
without the square bracket, by
\cite[Theorem~4.8, Section~11 and Proposition~14.1]{PaperII}.  Since $\Phi$ and $\Psi$ have
different dimensions, their two-point function is zero.  Put
$u=z+re^{i\phi}$ and $\ell=r$ in
\eqref{eq:log-threepoint-Psi}.  After subtracting $a_L$ times
the scalar formula, the remaining logarithm is
$\log(|z-v|/|z+re^{i\phi}-v|)$.  Its first-order term has zero
angular average, including the smooth expansion of the prefactor.
On compact separated sets this proves
\begin{equation}\label{eq:B-Psi-detector}
 \langle B_r(z)\Psi(v)\rangle=O(r^{p+2})=o(r^p).
\end{equation}
Section~\ref{sec:obstruction} uses this correlation to identify the coefficient at order $r^p$.

\section{Connections between interior roots and boundary arcs}
\label{sec:rooted-connections}

Once an exploration has cut a slit, asking whether a marked cluster reaches the slit loses some information, since the cluster may reach one bank, the other, or both. We keep a separate label for each open boundary arc and ask for the whole partition of those labels and the interior marks. The two sides can share a Euclidean location all along the slit, so distance in the original domain does not distinguish them. In a disk coordinate the two banks occupy distinct boundary intervals. We will move these intervals slightly into the disk and estimate the probability that this changes a connection.

We use marked Carath\'eodory convergence as in \cite[Sections~7.1--7.2]{StressPaper}. If $g:\D\to U$ is the conformal map onto a simply connected domain with $g(0)=z$ and $g'(0)>0$, the conformal radius of $U$ at $z$ is $\crad_U(z)=g'(0)$. Along a marked-convergent sequence the normalized maps converge locally uniformly in $\D$, and the inverse images of the labeled boundary prime ends converge in cyclic order. We use the compact families of \cite[Section~7.1]{PaperII}, with a common protected interior disk, an upper bound on the diameter of the domains, and a positive lower bound on the separation of the marked angles. The interior roots and closed holes are separated from one another and from the edge of the protected disk. The holes have fixed positive sizes and uniform analytic boundary charts. We also allow the single open arc to shrink to a point or expand to the whole boundary, as described after Lemma~\ref{lem:rooted-collar}.

\begin{theorem}[Joint convergence of interior roots and boundary arcs]\label{thm:marked}
Consider critical site percolation on the triangular lattice along a marked-convergent sequence in such a family. Fix alternating boundary colors, give each open arc its own label as in \cite[Section~7.1]{StressPaper}, and force the holes closed. For every partition in which each interior root connects to another root or to a labeled arc, the probability of that partition has a limit after density normalization at each root as in Section~\ref{sec:setting}. The vector of limiting weights is continuous in the separated data, and convergence is uniform on compact families.

Let $K$ and $K'$ be the unions of the closed holes in $U$ and $U'$. Suppose $f:U\setminus K\to U'\setminus K'$ is a conformal bijection taking each hole boundary to its corresponding boundary and preserving the labels of the outer arcs. In disk coordinates for $U$ and $U'$, assume that $f$ extends conformally across the outer unit circle. Then the weight in $U\setminus K$ equals the weight of the transported partition in $U'\setminus K'$ multiplied by $\prod_i|f'(q_i)|^x$, where $q_i$ are the roots. The assertion includes the one-arc domain and its fully open and fully closed endpoints. Summing the admissible partitions with the parity rule of Section~\ref{sec:setting} gives the cluster-sign expectations.
\end{theorem}

\subsection{Arm estimates at a boundary prime end}
A small change in a boundary arc matters only if paths reach it from some distance away. We estimate those paths in a coordinate that distinguishes the two banks. Normalize the unperforated lattice domain to the disk and take a M\"obius coordinate $w$ sending the disk to the upper half-plane and the boundary point in question to $0$. An arm across the half-annulus $r<|w|<R$, $\operatorname{Im} w>0$, joins its two semicircles through sampled cells. Fixed exterior faces do not count toward an arm.

\begin{lemma}\label{lem:prime-end-arms}
Choose $R$ so the half-annulus misses the protected sets, and let $0<r<R$. For $0<\zeta<1/3$, the mesh upper limits of the one-arm and alternating three-arm probabilities are bounded, respectively, by
\[
 C_\zeta(r/R)^{1/3-\zeta},\qquad C_\zeta(r/R)^{2-\zeta}.
\]
\end{lemma}

\begin{proof}
We first cut the half-annulus at radii $2r$ and $R/2$ and denote the resulting inner and outer sides by $I$ and $O$. We may take $R>32r$, since a larger constant covers the remaining ratios. To make the cuts on the lattice, we follow the frontiers of the filled caps as in \cite[Lemma~7.1, proof of (7.4)]{PaperII}. In disk coordinates the largest cell diameter tends to zero, so a path from radius $r$ to radius $R$ crosses both frontiers. The radial margins let us trim it to a sampled path from $I$ to $O$. The frontier construction in the cited lemma also controls the marked corners. Short crosscuts about each corner separate it from the other three, so the corresponding marked angles converge in the disk of the cut domain. We can therefore apply ordinary quadrilateral crossing convergence to bound a single arm by the crossing probability in the round half-annulus, whose exponent is $1/3$ \cite[Section~3, Theorem~3]{SmirnovWerner}.

For three arms we need their order as well. Keep all sampled colors and give the quadrilateral an open exterior along $I$ and a closed exterior along its three other sides. The interface from one corner of $I$ to the other is the only boundary-to-boundary interface, because these corners are the only changes of boundary color. Consider three disjoint crossings, open, closed, open in order between the straight sides. Both open paths belong to the cluster of $I$, while the middle path belongs to the closed cluster of $O$. At the outer end of either open path, the edge facing $O$ has these two boundary clusters on opposite sides. It lies on the boundary-to-boundary interface, since a closed interface through that edge would separate the cluster on its inside from its own boundary arc.

A simple chain of cells along the middle closed arm forces the interface to return to $I$ between its two contacts with $O$. Its two sides face the two open paths because disjoint crossings of a quadrilateral preserve their boundary order. The interface cannot cross this chain through a closed cell or go around its outer end, which meets the closed exterior along $O$. To pass from one outer contact to the other it must go around the inner end, along the edge facing the open exterior on $I$. Thus the ordered visits are $O,I,O$. In this argument a lattice contact is with an incident edge. Its distance from the marked side in the normalized quadrilateral tends to zero by the cell-diameter bound, which is why an edge contact suffices in passing to curves. Color reversal handles the other alternating order.

In the disk coordinate of the cut quadrilateral, the full interface converges to chordal Schramm--Loewner evolution with parameter $6$ ($\mathrm{SLE}_6$), up to increasing reparametrization \cite[Theorem~7.2 and Lemma~7.3]{StressPaper}. Suppose a sequence of curves has the three visits and converges in this metric. Parametrize the curves on $[0,1]$ so that they converge uniformly, and choose three successive visiting times on each. Compactness yields a subsequence on which the times converge to $t_1\le t_2\le t_3$. Since the marked sides converge as closed arcs, the limiting positions lie on $O,I,O$, respectively. The arcs $I$ and $O$ are disjoint compact sets, so continuity rules out either equality between successive times. This proves closedness, also for the vanishing edge offsets above. The upper bound for closed events under weak convergence now bounds the mesh upper limit by the probability of those visits for $\mathrm{SLE}_6$.

To estimate that probability, realize the same limiting curve in the round half-annulus by its ordinary lattice approximations \cite{Exploration}. Because the curve starts and ends on $I$, the visits $O,I,O$ break it into four successive portions, each of which traverses $4r<|w|<R/4$. The spare radial distance at both ends ensures that every sufficiently close approximating curve traverses this narrower half-annulus four times as well. In a coupling with uniform convergence, select one complete traversal from each portion of the simple lattice interface. In their spatial order they bound three disjoint strips. Along one bounding segment of each strip, follow the faces on the strip side. They have the same color along the interface, and successive faces either coincide or share an edge at a hexagonal-lattice vertex. They therefore form a connected monochromatic path. Since it lies between traversals, the path uses sampled faces. Trimming the endpoint cells leaves three disjoint arms across $5r<|w|<R/5$. The probability of the limiting visits is consequently at most the lower limit of the probabilities of these three arms in the regular approximations. Summing over their finitely many color orders and applying color switching in a topological rectangle, the half-plane exponent is $3\cdot4/6=2$ \cite[Section~3, Remark~2 and Theorem~3]{SmirnovWerner}. This use of a regular reference quadrilateral is what makes the bound independent of the Euclidean shapes of the slit banks.
\end{proof}

\subsection{Moving the boundary to an inner circle}
For now replace each root by a labeled disk of fixed positive radius whose cells we fill open. A \emph{terminal} is one such disk or a labeled open boundary arc. We record their connection partition $\Pi_n$ at mesh $a_n$ together with a finite vector $H_n$ of arm and circuit indicators in protected smooth annuli. We evaluate these indicators in the original sampled colors, even if some of their cells are then filled to compute $\Pi_n$. This permits us later to condition on arms and still read every terminal connection in that same sample.

In disk coordinates move the boundary to $|w|=1-h$, carrying each label to the same interval of angles, and denote the resulting partition by $\Pi_{n,h}$. Both partitions use the same colors in the common interior. Reserve a window of angular radius $\tau$ around each boundary color change. We take $\tau$ small enough that the windows are disjoint and $h$ small compared with $\tau$.

\begin{lemma}\label{lem:rooted-collar}
For $0<\zeta<1/3$ the two partitions can be compared with error
\[
 \limsup_{n\to\infty}\Prob(\Pi_n\ne\Pi_{n,h})
 \le C_{\tau,\zeta}h^{1-\zeta}+C_\zeta\tau^{1/3-\zeta}.
\]
The second term can be omitted for a monochromatic boundary.
\end{lemma}

\begin{proof}
Between successive windows we divide the collar into tiles of width between $h$ and $2h$, up to constant factors at the ends, and move across them in angular order. For fixed $h,\tau$, choose a simple lattice contour about the protected disk approximating the inner circle. In each of the disjoint narrow neighborhoods of the radial dividers, the small cell diameters allow a lattice-edge path from the contour to the outer bank. Stop at the first contact at either end and erase loops. Using the same divider for both adjacent tiles makes their boundaries fit together, so moving one tile replaces a single interval of the current boundary by the other sides of that tile and leaves the colors of its neighbors unchanged. On a monochromatic interval this move amounts to filling the tile with the bank color and putting that color on the newly exposed boundary. In particular an open move can only merge terminal components and a closed move can only separate them.

Around a tile away from the windows, choose a distance $R$ comparable with $\tau$ and small enough to exclude the other terminals, the color changes and the protected sets. The two portions of the current bank on either side of the tile have the same color out to that distance. To apply planar duality, isolate a quadrilateral between two transverse cuts. Each cut starts on the current bank on one side of the tile, runs into the disk, and returns to the bank on the other side. For the inner cut we use dividers a bounded number of tiles apart and a concentric arc at depth comparable with $h$; for the outer cut the separations and depth are comparable with $R$. The bank between their endpoints forms the two remaining sides, or flanks. Both cuts can be chosen on cell edges. A sampled crossing between them traverses a half-annulus of radii $Ch$ and $cR$ in the original boundary coordinate, with fixed $C,c>0$. The portion of the old collar behind the current bank is outside this quadrilateral.

Figure~\ref{fig:tile-arms} shows the two configurations in this quadrilateral. To see how the separating arms arise, we use the following elementary form of planar duality. In a lattice quadrilateral with two open lateral sides, explore the open cluster reachable from the left side. If it misses the right side, its frontier facing right separates the lateral sides and joins the two transverse cuts. The cells just beyond this frontier are closed, since an open neighbor would have been reached. Following them produces a closed crossing between the cuts. The one-cell choices at the transverse cuts are absorbed by the radial margins.

Suppose first that an open tile move changes the partition. Some terminal previously disconnected from the bank now reaches it through the tile. Follow its old open path to the tile and select a simple subpath between the two transverse cuts, trimming it at its last inner and first subsequent outer contact in the outward direction. The path divides the quadrilateral in two. In the quadrilateral on the left, an open crossing from the path to the open flank would have joined the terminal to the bank before the move. Since those clusters were distinct, planar duality for triangular-lattice site percolation forces a closed crossing between the inner and outer cuts on that side. The same argument on the right forces a second closed crossing. The two separators are disjoint because they are on opposite sides of the open path. Neither can use the open flank, and the middle open path itself avoided the bank. We have obtained three sampled arms in closed, open, closed order.

On a closed tile move use the configuration \emph{after} the move. If two terminals have lost their connection, follow their former connecting path from each end until it first reaches the tile. The two surviving pieces belong to distinct open components incident to the newly exposed interval. Each reaches beyond the outer cut, since the terminals lie outside the chosen neighborhood. Take a simple crossing between the cuts in each piece. The region between the crossings is itself a quadrilateral, with the two open paths as its lateral sides and subarcs of the cuts as its other sides. An open crossing between the lateral sides would reconnect the two terminal components after the move. Duality therefore forces a closed crossing between the cuts, now \emph{between} the open paths. The outer flanks lie outside this middle quadrilateral, so its closed arm cannot run along the fixed closed bank. Here the three sampled arms are open, closed, open. In both cases all three arms lie on the interior side of the current bank. Their cells still have their original sampled colors, allowing us to apply Lemma~\ref{lem:prime-end-arms} in the original domain at every move.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \foreach \x/\captiontext in {0/{Open bank, before the move},6.3/{Closed bank, after the move}}{
    \begin{scope}[xshift=\x cm]
      \node at (0,2.12) {\captiontext};
      \draw[black!55] (-1.55,1.62) -- (1.55,1.62);
      \draw[black!55] (-1.55,0) -- (1.55,0);
    \end{scope}
  }
  \node[left,font=\footnotesize] at (-1.6,1.62) {outer cut};
  \node[left,font=\footnotesize] at (-1.6,0) {inner cut};
  \foreach \s in {-1,1}{
    \draw[blue!65!black,line width=1.6pt] (\s*1.55,0) -- (\s*1.55,1.62);
    \draw[red!65!black,dashed,line width=1.6pt] (6.3+\s*1.55,0) -- (6.3+\s*1.55,1.62);
    \draw[red!65!black,dashed,line width=1.05pt]
        (\s*.86,0) .. controls (\s*.54,.55) and (\s*1.03,1.05) .. (\s*.83,1.62);
    \draw[blue!65!black,line width=1.05pt]
        (6.3+\s*.86,0) .. controls (6.3+\s*.54,.55) and (6.3+\s*1.03,1.05) .. (6.3+\s*.83,1.62);
  }
  \draw[blue!65!black,line width=1.05pt]
     (0,0) .. controls (-.32,.54) and (.31,1.08) .. (0,1.62);
  \draw[red!65!black,dashed,line width=1.05pt]
     (6.3,0) .. controls (5.98,.54) and (6.61,1.08) .. (6.3,1.62);
\end{tikzpicture}
\caption{The quadrilateral around one tile, straightened so that the inner and outer cuts are horizontal. Solid curves are open, dashed curves are closed, and the vertical sides are the two flanks of the bank. On the left, a terminal path is disconnected from both open flanks, so a closed arm separates it from each. On the right, two terminal paths have become disconnected and a closed arm separates them. In both cases the three interior curves use sampled cells.}
\label{fig:tile-arms}
\end{figure}

There are $O(h^{-1})$ tiles, each with change probability of mesh upper limit at most $C_\zeta(h/R)^{2-\zeta}$. Summing over them costs $C_{\tau,\zeta}h^{1-\zeta}$. Move each remaining tip window in one piece. Only one open bank is incident to a tip. A component in the common exterior that already meets this bank cannot acquire a new label just by meeting it again inside the window. A change therefore requires a different terminal component to reach the window through sampled open cells. Since every other terminal lies a fixed distance away, Lemma~\ref{lem:prime-end-arms} bounds this probability by $C_\zeta\tau^{1/3-\zeta}$. Summing over the finitely many tips proves the estimate.
\end{proof}

If the only open arc shrinks to a point, include the whole arc in one window. Its label becomes isolated unless a sampled arm reaches from the window to a distant terminal. If instead the complementary closed arc shrinks, both open flanks belong to the same wired label, and the same one-arm bound controls a change. We thus obtain the monochromatic endpoint conventions in Theorem~\ref{thm:marked}.

\subsection{The joint limit for disks and roots}
We first pass to the limit at fixed positive scales. For each $h>0$ the inverse disk maps and their derivatives converge on a neighborhood of $\{|w|\le1-h\}$, so the inner circles and their marked arcs form a regular family as in Lemma~\ref{log:lem:N-regular-history}. In the absence of holes, apply the crossing tests from its proof jointly with $H_n$. Join two terminals by a graph edge whenever a sampled open cluster touches both, using the incident-cell convention at each wired set. Since an open path splits at its visits to wired sets, the connected components of this finite graph recover the full wired partition, including the boundary labels \cite[Section~11.1]{StressPaper}. Its joint limit with $H_n$ is invariant under conformal transport: the interior crossing and circuit laws have that invariance, and the regularizations at the smooth arcs and their endpoints have vanishing errors in both domains \cite[Theorem~9.5]{CCK}.

For closed holes use disjoint thin exterior collars, avoiding the annuli that define $H_n$. At fixed width there is positive probability of a surrounding closed circuit in every collar, so the preceding joint convergence allows us to condition on these events. Explore each circuit from the hole side as in \cite[Lemma~7.1]{PaperII} and \cite[Lemma~13.1]{StressPaper}. Because this exploration reveals no sites strictly outside the selected circuits, the exterior sites keep their product law. Filling the enclosed regions closed preserves all connections among the exterior terminals. Each filled region lies between two deterministic offsets of its hole. On a surrounding cut the strip estimate of \cite[Sections~12--13]{StressPaper} bounds the error in replacing it by the hole itself, uniformly over bounded completions, including the wired labels. Taking the collar widths to zero therefore recovers the desired joint limit. For transport by $f$, take the collars on the domain side of the hole boundaries. At fixed collar width, the circuit events, the protected indicators and the buffered connection tests are functions of the crossing configuration restricted to the perforated domain. Their joint law is invariant under $f$ by \cite[Theorem~9.5]{CCK}. Thus the conditional comparisons use the image collars. Their widths tend to zero as well, since the corresponding analytic Jordan boundaries admit conformal reflection in local charts. The strip estimate applies on both sides, as in the unrooted partition argument of \cite[Lemma~7.1]{PaperII}.

The indicators $H_n$ are supported away from the boundary collar. Under our coupling they coincide before and after the move, so the total variation distance between the laws of $(\Pi_n,H_n)$ and $(\Pi_{n,h},H_n)$ is at most $\Prob(\Pi_n\ne\Pi_{n,h})$. At fixed $h$ the inner-circle law has the unique limit just obtained. Hence any two subsequential limits of the original laws differ by at most twice the upper bound in Lemma~\ref{lem:rooted-collar}. Letting first $h$ and then $\tau$ tend to zero proves uniqueness.

We now compare the two outer boundaries under the map in the theorem. Write $F$ for $f$ in disk coordinates. On the outer circle let $F(e^{i\theta})=e^{i\alpha(\theta)}$, with $\alpha$ an increasing lift of the boundary correspondence. Since $F$ extends conformally across the circle, $\alpha'(\theta)=|F'(e^{i\theta})|$ is bounded above and away from zero. Taylor expansion in the inward radial direction gives, uniformly in $\theta$,
\[
 1-|F((1-h)e^{i\theta})|
      =h\alpha'(\theta)+O(h^2).
\]
The image of the inner circle therefore lies between the circles of radii $1-Ch$ and $1-ch$, for some $0<c<C$. Its angular coordinate is $\alpha(\theta)+O(h)$ and has positive derivative for small $h$ by convergence in $C^1$. Thus the image is a radial graph, and the tip carried by it lies within $O(h)$ of its target angle.

To compare the partitions, couple this graph and the target outer circle in the same coloring. Outside the tip windows, use the radial dividers in the proof of Lemma~\ref{lem:rooted-collar}, stopping each at the graph. Each tile still has width and depth comparable with $h$. A change of partition therefore requires the same three sampled arms, with total probability at most $C_{\tau,\zeta}h^{1-\zeta}$ in mesh upper limit. For fixed $\tau$ each displaced endpoint stays inside its tip window when $h$ is small. The one-arm estimate there costs at most $C_\zeta\tau^{1/3-\zeta}$. The protected indicators lie inside both contours and agree in this comparison. At fixed $h$ the positive-scale partition on the source inner circle has the same law as its image on the graph, by the interior and hole comparisons above. Letting $h\downarrow0$ and then $\tau\downarrow0$ identifies the joint laws on the two outer boundaries. At a monochromatic endpoint there are no tip windows.

\begin{proof}[Proof of Theorem~\ref{thm:marked}]
Choose disjoint interior disks $B(q_i,d_i)$ around the $m$ roots. Write $A_i$ for the event that the lattice root has an open arm to its disk boundary. Every admissible partition requires all the $A_i$. Since they concern disjoint disks, its normalized weight is its probability conditional on $\bigcap_i A_i$ times
\[
 c_\Phi^m\prod_{i=1}^m\frac{\Prob(A_i)}{\pi_a}
 \ \longrightarrow\ c_\Phi^m\prod_{i=1}^m d_i^{-x},
\]
where $a$ is the mesh and $c_\Phi$ is the density constant of Section~\ref{sec:setting} \cite[(11.3)]{StressPaper}.

Take $0<\varepsilon<t/2<\min_i d_i/8$ and wire each disk $B(q_i,t)$ with the label of its root. Under $\bigcap_i A_i$, every open circuit surrounding $B(q_i,t)$ inside $B(q_i,d_i/2)$ meets the root arm. Consequently any new path through a wired disk can be rerouted along that circuit, and the same circuit connects the root to every path that uses its label. Crossing estimates in disjoint annuli of fixed radius ratio bound the probability of missing all such circuits by a quantity tending to zero as $t\downarrow0$. Positive association gives the same upper bound after the root-arm conditioning.

Replace this conditioning by requiring sampled arms from radius $\varepsilon$ to $d_i$ in the original colors. By the coupling of \cite[Lemma~2.1 and Remark~2.2]{Camia}, applied in the disjoint root disks as in \cite[Lemma~11.1]{StressPaper}, the two conditional samples agree outside common open circuits inside $B(q_i,t)$, with error tending to zero as $\varepsilon\downarrow0$ at fixed $t$. On agreement the wired partitions are identical, since every site at which the samples can differ is inside a wired disk. At fixed $\varepsilon,t$ the conditional wired probability is a ratio of joint probabilities whose limits we have just proved, and the denominator has a positive limit. Two subsequential rooted weights thus differ by at most the comparison errors times a bounded one-arm normalization. First send $\varepsilon$ to zero and then $t$ to zero. This proves convergence for each partition, including those of limiting weight zero.

For covariance at positive scales, transport each wired set, every bank
and its access path by $f$, as in the preceding joint construction.
We remove the wired sets first for a coarsening sum. Fix an admissible
partition $\lambda$ of the roots and arc labels. Let $W(\mathbf U)$
be the event that every block of $\lambda$ is connected after wiring
the private sets $U_i$ at its roots. This event permits further joins.
Write $w_{\ge\lambda}$ for the sum of the normalized rooted weights
over its coarsenings, and $\mathfrak a(t)$ for the continuum open-arm probability
from radius $t$ to radius one. For round $U_i=B(q_i,t_i)$ we have
\[
 w_{\ge\lambda}
 =c_\Phi^m\lim_{\max_i t_i\downarrow0}
       \frac{\Prob(W(\mathbf U))}{\prod_i \mathfrak a(t_i)} .
\]
Indeed every such wired connection includes an unmodified arm from
each wired set to its fixed private circle of radius $d_i$. Take the
last visit to the wired set before first hitting that circle. Conditional
on the resulting private annular arms, an open circuit between a larger
cutoff $t$ and $d_i/2$ allows the wire of radius $t_i<t/2$ to be
replaced by the wire of radius $t$. Conditional on the root arms the
same circuits allow the roots to be replaced by those wires.
Harris--FKG bounds both failure probabilities by the unconditioned
circuit failure sum. At fixed $t$, the local round couplings above
compare the two exterior laws as $\max_i t_i\downarrow0$.
The annular arm probability from $t_i$ to $d_i$, divided by $\mathfrak a(t_i)$,
tends to $d_i^{-x}$ by \cite[(11.12)]{StressPaper}. Independence
in the private disks and then $t\downarrow0$ give the displayed formula.

Put $s_i=|f'(q_i)|$. For every $0<e<\min_i s_i$ and sufficiently small
$t$, the image of $B(q_i,t)$ contains $B(f(q_i),(s_i-e)t)$ and lies
in $B(f(q_i),(s_i+e)t)$. The transported wired event has the same
positive-scale probability. It is increasing under enlargement of
the wires with all arc labels held fixed. Apply the displayed formula
to the two round bounds in the target. Since $\mathfrak a(ct)/\mathfrak a(t)\to c^x$
by \cite[(11.12)]{StressPaper}, the bounds differ only by replacing
$\prod_i(s_i-e)^x$ by $\prod_i(s_i+e)^x$ in the limit. Let $e$ decrease
to zero. This gives the stated factor for every coarsening sum.
Subtract the strictly coarser weights successively in the finite
partition lattice to obtain it for each exact partition.
In the equivalent private-domain normalization, choose the outer
neighborhood $V$ of a root to be a disk compactly contained in the
free region, disjoint from the other neighborhoods, holes and cuts.
Its image is an analytic Jordan neighborhood. The one-arm factor
for first hitting the private boundary is $\crad_V(q_i)^{-x}$ by
\cite[Lemma~11.3]{StressPaper}. The identity
$\crad_{f(V)}(f(q_i))=s_i\crad_V(q_i)$ gives the same factor.

It remains to pass from convergence along lattice domains to continuity in the continuum data. Let $D_j\to D$ be any sequence of separated marked configurations, where a configuration includes the domain, roots, holes and labeled arcs. Denote the limiting vector for a fixed configuration by $W(D_j)$. Follow an approximating sequence for each fixed $D_j$ until its mesh is below $1/j$ and two errors are at most $1/j$. The first error is the distance of its marked data from $D_j$ in a metric for the marked topology described above. The second is the sum of the absolute differences between its partition weights and the coordinates of $W(D_j)$. We can meet both requirements on the same mesh because the sequence approximates $D_j$ and, along that sequence, each of the finitely many weights converges. The triangle inequality for the marked topology then takes these lattice approximations to $D$. The varying-domain argument above forces their weight vectors to tend to $W(D)$, hence $W(D_j)\to W(D)$ by the triangle inequality.

If convergence were nonuniform on a compact family, we could find marked configurations and lattice approximations with mesh and approximation error tending to zero, but with their weight vectors a fixed positive distance apart in the finite partition norm. On a subsequence the marked configurations converge. The varying-domain result for the lattice weights and continuity for the continuum weights then give the same limiting vector, a contradiction.
\end{proof}

\section{Local Ward estimates and conformal images of circles}
\label{sec:ward-shape}
A circle centered at a source usually ceases to be a circle after a conformal change of coordinates. To estimate the change in its angular average, we first bound derivatives with respect to the source position. Theorem~\ref{thm:marked} allows us to move the interior sources and the marked boundary together while keeping track of which clusters connect them.

\subsection{Derivatives on a fixed protected source patch}

We obtain the ordinary source derivatives needed in the radial equation by integrating the stress field around the moving insertion. The contour lies in the protected interior, where its distance to the other insertions can be bounded below.

\begin{lemma}[Finite-tip local regularity]\label{lem:ward-regularity}
Let all source points lie a distance comparable with \(r\) apart in
a fixed protected disk, while the finite boundary tips lie outside
that disk.  For every fixed nonnegative integer \(j\), the scalar
finite-tip responses satisfy
\begin{equation}\label{eq:raw-derivatives}
 \left|\nabla_w^j
 \left\{r^y\langle (L_r-a\Eo)(0)\Phi(w)\,C_\beta\rangle\right\}\right|
 \le C_j r^{-x-j},\qquad |w|\asymp r.
\end{equation}
The same estimate holds with \(L_r-a\Eo\) replaced by \(\Eo\).
Here \(a\) is a fixed real constant. The symbol \(C_\beta\) denotes a fixed linear test of the finite labeled partition with absolute value at most one, including its parity marks.  Constants are independent
of the separation of the boundary tips.
\end{lemma}

\begin{proof}
We first derive the weak Ward identity in a half-plane coordinate, keeping the boundary tips in a compact set of distinct real points. The stress center is $\zeta$ and the moving density is at $w$. Until the last step the local scalar or density-pair regulators have positive radii.

\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Transport of each partition.}
For a stress ellipse of radius $s$, eccentricity parameter $e$ and angle $\phi$, put $t=es^2e^{2i\phi}$. The map in \cite[(8.6)--(8.9)]{PaperII} sends the complement of the round disk at $\zeta$ onto the complement of its reflected image and preserves the real boundary. In disk coordinates it extends conformally across the outer circle, including the point corresponding to infinity. The normalized error from replacing the prescribed ellipse by this image tends to zero by the strip estimate \cite[(8.8)]{PaperII}, after attaching the other sources on their disjoint cuts. Apply Theorem~\ref{thm:marked} to the inverse map $g_t$ on these complements, separately for every partition in the finite-regulator expression. It transports each root $q$ with multiplier $|g_t'(q)|^x$ and each labeled arc with its endpoints. The test $C_\beta$ thus evaluates the same labeled partition on both sides. In particular this operation also transports the two roots of a regulated logarithmic insertion.

\item \emph{Removal of the round hole.}
Keep $\zeta$ fixed and integrate the interior coordinates and the real tips against a smooth test $\psi$ supported on a separated compact set. Choose disjoint cuts around the stress center and the other insertions. Let $F_s$ denote the response with the round hole $B_s(\zeta)$ closed and $F_0$ the response in the unpunctured domain. In a logarithmic slot take the two components $L_\ell,\Eo$ together, with $\ell$ fixed on this test. On a slightly enlarged compact set the ordinary hole bound \cite[(4.6)]{StressPaper} gives, for $1<b<5/4$,
\[
 \sup\|F_s-F_0\|_{\var}\le C\alpha_4(Cs,d_*)\le C_b s^b ,
\]
where $d_*$ is the fixed radius of the stress cut. Indeed, the hole difference is a row on that cut. Attaching the other insertions costs the product of their disjoint-cut norms, bounded by \eqref{eq:old-row-bounds} and \eqref{log:eq:L-rate}--\eqref{log:eq:L-row}. The same estimate applies after any of the boundary partitions is tested.

Write $\mathcal A_t$ for transport by the inverse map in (i). At fixed $s$ we may identify its action on the limiting slots before dividing by $es^2$. For a scalar disk of radius $u$ the affine replacement, after this division, costs $O(u^{b-1/4})$ by \cite[(8.10)]{PaperII}. For a logarithmic slot, apply (i) to both roots and average their separation in logarithmic radius and angle as in Section~\ref{sec:log-ward}. The midpoint and separation expansions \eqref{log:ward:eq:midpoint}--\eqref{log:ward:eq:separation} move an $O(u^2)$ displacement onto this smooth test. The identity remainder is $O(u^{2-y})$ and the logarithmic multiplication error is $O(u^2(1+|\log u|))$. Both vanish as $u\downarrow0$ at fixed $s$. The resulting pullback on the logarithmic component is $|g_t'|^y(L_\ell-\kappa\log|g_t'|\,\Eo)\circ g_t$, with the multiplier evaluated at the insertion. The convergence in \eqref{log:eq:L-rate} is uniform in the pair direction, so removing the temporary average gives the same limiting slot. This calculation uses the marked-partition covariance in (i) with either choice of the round hole.

Changing variables puts the transport on the test, including its Jacobian and the transposes of the slot multipliers. On the enlarged support \cite[(8.9)]{PaperII} and Taylor's formula give
\[
   \|\mathcal A_t^*\psi-\psi\|_1\le C_\psi |t|,
   \qquad
   |\langle F_s-F_0,\mathcal A_t^*\psi-\psi\rangle|
      \le C_{\psi,b}|t|s^b .
\]
The pairing with the untransported $\psi$ is independent of $\phi$. Its integral against $e^{-2i\phi}$ vanishes exactly. As $|t|=es^2$, the entire contribution of $F_s-F_0$ to the normalized angular integral is at most $C_{\psi,b}s^b$. The second-order Taylor remainder for transport of $F_0$ costs $O(|t|)$ after division. Together with the strip error $O(s^{b-1})$ from (i), both errors tend to zero as $s\downarrow0$.

\item \emph{The coefficient of the angular variation.}
The normalized integral against $e^{-2i\phi}$ selects the coefficient of $t$ in the inverse map. Its holomorphic terms in the displacement and its spatial derivative at $u$ are $t/(\zeta-u)$ and $t/(\zeta-u)^2$, respectively \cite[(8.9)]{PaperII}. Integration by parts in the transported test therefore yields the simple pole $\partial_w/(\zeta-w)$ at the density. Expanding its multiplier supplies the double pole $(x/2)/(\zeta-w)^2$. In the doubled half-plane formula the reflected coordinate contributes the corresponding poles at $\bar w$; a real boundary tip $u_j$ contributes only $(\zeta-u_j)^{-1}\partial_{u_j}$, since the arc label has weight zero. At the logarithmic slot the two root variations act on the midpoint and the separation of the pair. The separation derivative also acts on its logarithmic subtraction and produces the $-\kappa\Eo/2$ double-pole coefficient in \eqref{log:ward:eq:mix}, hence the singular expansion \eqref{log:ward:eq:TL}. Letting $s\downarrow0$ gives the weak identity. With additional separated stress insertions the same calculation applies at fixed disjoint cuts, by the mixed Ward hierarchy of \cite[Theorem~4.4]{PaperII} and Section~\ref{sec:log-ward}.
\end{enumerate}

Choose a circle about \(w\) of radius \(cr\) which separates
\(w\) from every other insertion and from every boundary mark.
Integrating \(T(\zeta)\) around it selects the simple pole of the
density Ward identity.  The double pole has zero residue, and every
other term is analytic inside the circle.  Hence
\begin{equation}\label{eq:local-derivative-contour}
 \partial_w\langle (L_r-a\Eo)(0)\Phi(w)C_\beta\rangle
 =\frac1{2\pi i}\oint_{|\zeta-w|=cr}
 \langle T(\zeta)(L_r-a\Eo)(0)\Phi(w)C_\beta\rangle\,d\zeta.
\end{equation}
This is initially a distributional equality.  The raw disjoint-source
bound on its integrand is \(Cr^{-(2+y+x)}\), since the reference
length and all local cuts are comparable with \(r\).  After multiplying by the contour length and by \(r^y\), we obtain the first derivative bound \(Cr^{-x-1}\).

For each fixed order $j$, choose $j$ nested circles separated from one another by distances comparable with $r$, with constants depending on $j$. On integrating the outer stress against $d\zeta$, its double pole at each inner stress has zero residue. Its simple pole differentiates the correlation in that inner stress coordinate. The integral of this derivative around the corresponding closed inner contour vanishes, since the correlation is single-valued and holomorphic along the contour. Opposite chiralities have no collision pole there by the mixed Ward identity. Thus each additional integral differentiates the moving density once more. A stress source costs $r^{-2}$ and its contour has length of order $r$, so the finite stress hierarchy bounds the normalized $j$th derivative by $C_jr^{-x-j}$. Using conjugate contours for the antiholomorphic derivatives also controls every mixed derivative. Since the distributional derivatives of all orders are locally bounded, the correlation has a smooth representative in the interior variables, for which the Ward identities hold pointwise.

The constants in these estimates come from the source-row bounds and the norm-one exterior completion. They are therefore independent of the angular separation used during the derivation. Exhausting the set of distinct boundary angles by compact subsets extends the bounds to that whole set.
\end{proof}

Along $w=re^{i\phi}$ at fixed $\phi$, a spatial derivative in $\log r$ acts by $w\partial_w+\bar w\partial_{\bar w}$. The factors of $w$ and $\bar w$ supply one power of $r$ per spatial derivative in \eqref{eq:raw-derivatives}. Differentiating the prefactor $r^y$ multiplies it by $y$. On a fixed logarithmic window this gives a
bound \(C_jr^{-x}\) for the \(j\)-th derivative with respect to
\(\log r\) of a normalized packet.  Differentiating its running
reference length produces \(-\kappa\Eo\) by
\eqref{log:eq:length}. These additional terms obey the same bound.

\subsection{Interpolation after first-mode decay}

Let \(u(t)\) be a first angular mode on a
unit logarithmic window about \(t=\log r\).  Suppose the
one-arc equation of Section~\ref{sec:onearc} gives \(|u|\le Cr^{7/10}\).
Lemma~\ref{lem:ward-regularity} gives \(|u^{(5)}|\le Cr^{-x}\).
The elementary five-point finite-difference estimate, obtained by
canceling the Taylor coefficients through order four, is
\[
 |u'(t)|\le C\bigl(\delta^{-1}\|u\|_\infty
                    +\delta^4\|u^{(5)}\|_\infty\bigr).
\]
Choose \(\delta=r^{(7/10+x)/5}\).  It follows that
\begin{equation}\label{eq:interpolation}
 |u'(t)|\le Cr^{(4/5)(7/10)-x/5}
 =Cr^{647/1200}\le Cr^{21/40},\qquad 0<r\le1.
\end{equation}
Lemma~\ref{lem:onearc-first-modes} derives the first-mode bound from the raw first-derivative estimates.

\subsection{A uniform conformal-germ estimate}

For a normalized univalent map \(f\), write
\(f(w)=w+a_2w^2+O(w^3)\) on a fixed disk.  Two such maps are compared
in the \(C^1\) norm on a slightly larger disk. Denote their distance by \(\delta\). By Cauchy's formula the difference of their \(n\)-th Taylor coefficients is bounded by \(C_n\delta\). After subtracting the quadratic term of \(f-g\), its remainder on the smaller disk is bounded by \(C\delta |w|^3\).

\begin{lemma}[Dependence on the normalized germ]\label{lem:germ-shape}
In the disk let $C_\theta$ denote completion by a compensating odd mark on its single wired open arc of angular length $\theta$. For $\Xi=M$ or $\Xi=B$, write $\Xi_r(f)$ for its scalar value in this experiment when we transport the original averaging circle
by \(f\), including the density conformal multiplier.  If
\(f(0)=g(0)=0\) and \(f'(0)=g'(0)=1\), then
\begin{equation}\label{eq:germ-lipschitz}
 |\Xi_r(f)-\Xi_r(g)|\le C\|f-g\|_{C^1}r^{61/40}.
\end{equation}
Consequently its \(r^{3/2}\) coefficient is independent of the
normalized germ.
\end{lemma}

\begin{proof}
Put $b_0=C_{LL}-a_LC_\circ$ and let $U_k,V_k$ denote Fourier coefficients in $\phi$ with weight $e^{-ik\phi}$. For \(B\), set
\[
 S_r(w)=r^y\langle(L_r-a_L\Eo)(0)\Phi(w)C_\theta\rangle,
 \qquad
 U(r,\phi)=S_r(re^{i\phi})-b_0\langle\Phi(0)C_\theta\rangle,
\]
and use \(V\) for the analogous centered \(\Eo\Phi\) packet.
Applying the same boundary completion to each row makes these quantities real numbers.
The transported expression is
\[
 B_r(f)=\av_\phi |f'(re^{i\phi})|^x S_r(f(re^{i\phi}))
       -b_0\langle\Phi(0)C_\theta\rangle.
\]
This follows from primary transport of the density and the
normalization \(f'(0)=1\). The logarithmic field at the center
therefore has no scale anomaly under this map.

On a smaller disk the straight interpolation $f_\lambda=(1-\lambda)g+\lambda f$ has derivative within $1/2$ of one by distortion, uniformly for $0\leq\lambda\leq1$. It is injective there. We differentiate the average with respect to $\lambda$ and expand about the identity germ. Replacing $f_\lambda$ by the identity in the linear variation introduces the quadratic error estimated below.  Expand its variation as
\(\dot f(w)=\dot a_2w^2+O(\delta w^3)\).
The quadratic term changes the radial coordinate by
\(r\Re(\dot a_2re^{i\phi})\), the angle by
\(\Im(\dot a_2re^{i\phi})\), and the density multiplier by
\(2x\Re(\dot a_2re^{i\phi})\).
Integration by parts in \(\phi\) thus gives its first variation as
\begin{equation}\label{eq:germ-first-variation}
 \frac{r\dot a_2}{2}
 \left[D U_{-1}+(2x-1-y)U_{-1}+\kappa V_{-1}\right]
 +\text{the conjugate-mode term},
 \qquad D=r\partial_r.
\end{equation}
Differentiating \(S_r(re^{i\phi})\)
with respect to \(r\) differentiates both its spatial argument and
its reference length.  The latter derivative is
\(-\kappa r^y\langle\Eo(0)\Phi(re^{i\phi})C_\theta\rangle\)
by \eqref{log:eq:length}, which moves to the other side with the
positive sign in \eqref{eq:germ-first-variation}.  The angular
average of each leading scalar subtraction against a first harmonic
is zero.

Lemma~\ref{lem:onearc-first-modes} below uses only the undeformed one-arc equation and the raw bound \eqref{eq:raw-derivatives}. That first-mode decay and \eqref{eq:interpolation} bound
\eqref{eq:germ-first-variation} by
\(C\delta r^{1+21/40}=C\delta r^{61/40}\).
The cubic and higher terms, and the quadratic Taylor remainder,
are bounded with the first two raw derivative estimates of
Lemma~\ref{lem:ward-regularity}.  They contribute at most
\(C\delta r^{2-x}=C\delta r^{91/48}\), which is smaller.
Uniform distortion bounds control the interpolation on the fixed
small disk.  Integration along it proves
\eqref{eq:germ-lipschitz}.  The proof for \(M\) is the same with
the logarithmic term omitted.  Since \(61/40>3/2\), division by
\(r^{3/2}\) proves the last assertion.
\end{proof}

\section{The one-arc equation and its first scalar correction}
\label{sec:onearc}

With one open boundary arc, a surviving odd mark has only one possible destination. The width of the arc is still random under exploration. We use the equation for its angular width to calculate the first correction to the averaged response.

\subsection{Radial exploration of the wired arc}

Put the central insertion at $0$ in $\mathbb D$, and let the wired arc run
counterclockwise from $1$ to $e^{i\theta}$, where $0<\theta<2\pi$.
The complementary arc is dual-wired (closed).  The open boundary class
is marked as odd.  Keep the previously fixed normalization of $\Phi$
and denote its positive full-wire value at the origin by
$m_{\mathrm w}=\langle\Phi(0)\rangle_{2\pi}$.
Write $w=re^{i\phi}$ and $D_r=r\partial_r$.  For this boundary condition we define
\begin{equation}
 S_E(r,\phi,\theta)
   =r^y\langle\Eo(0)\Phi(re^{i\phi})\rangle_\theta,
 \qquad
 S_L(r,\phi,\theta)
   =r^y\langle L_r(0)\Phi(re^{i\phi})\rangle_\theta.
 \label{eq:onearc-packets}
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.02,>=Stealth,font=\small]
  \draw[blue!65!black,line width=2pt] (140:2) arc[start angle=140,end angle=360,radius=2];
  \draw[green!45!black,line width=2.6pt] (0:2) arc[start angle=0,end angle=140,radius=2];
  \draw[gray!65,densely dashed] (0,0) circle[radius=0.82];
  \draw[gray!55] (0,0)--(2,0);
  \draw[gray!55] (0,0)--(140:2);
  \draw[->,gray!80] (0:0.45) arc[start angle=0,end angle=140,radius=0.45];
  \node at (70:0.62) {$\theta$};
  \fill (0,0) circle[radius=0.055];
  \node[anchor=north east] at (-0.06,-0.07) {$0$};
  \fill[orange!85!black] (-32:0.82) circle[radius=0.055];
  \draw[->,gray!70] (-65:0.82) arc[start angle=-65,end angle=-38,radius=0.82];
  \draw[gray!65,line width=0.3pt] (-32:0.82)--(0.28,-1.05);
  \node at (0,-1.30) {$\Phi(re^{i\phi})$};
  \fill (2,0) circle[radius=0.045];
  \fill (140:2) circle[radius=0.045];
  \node[anchor=west] at (2.08,0) {$1$};
  \node[anchor=south east] at (140:2.05) {$e^{i\theta}$};
  \node[green!40!black] at (73:2.43) {open wired arc};
  \node[blue!65!black] at (257:2.40) {closed dual-wired arc};
\end{tikzpicture}
\caption{The canonical one-arc problem defining \eqref{eq:onearc-packets}. The density moves around the small averaging circle while the central scalar or logarithmic source stays fixed. The estimate includes both limits in which a boundary arc disappears. The later four-tip transfer in Section~\ref{sec:transfer} retains the conformal image of this original averaging circle.}
\label{fig:onearc}
\end{figure}

The subscript denotes the alternating boundary colors, with the compensating odd mark on the open arc. We use radial Schramm--Loewner evolution with parameter $6$ ($\mathrm{SLE}_6$), in the capacity time for which $\crad(0)=e^{-t}$, with initial conformal radius one \cite[Theorem~3]{SLECoordinates}. At a stopped time with the protected neighborhoods intact, Theorem~\ref{thm:marked} identifies the partition probabilities at fixed source regulators in the marked remaining domain. Indeed, first restrict to a compact class of marks. Any sequence of remaining domains in that class has a marked-convergent subsequence. The joint driving, map and mark convergence up to compact stopping is the argument of \cite[Section~7.1 and Lemma~7.9]{PaperII}. Conditional on that stopped state the remaining filling has its product law. Fixed-regulator convergence and the uniform local Cauchy bounds then give the martingale identity for the completed response. Localization in time permits us to work up to the first boundary collision.

The chordal exploration becomes ordinary radial
${\rm SLE}_6$ up to separation of the protected source from the target because
the additional force coefficient in the coordinate change is
$6-6=0$ \cite[Theorem~3, p.~662]{SLECoordinates}.
In the frame rotating with the radial driving point, the Loewner
equation gives
\begin{equation}
 \begin{split}
 d\theta_t&=-\sqrt6\,dB_t+\cot(\theta_t/2)\,dt,\\
 d\log r_t&=v_{\rm rad}(r_t,\phi_t)\,dt,\qquad
 d\phi_t=-\sqrt6\,dB_t+v_{\rm ang}(r_t,\phi_t)\,dt,
 \end{split}
 \label{eq:onearc-transport}
\end{equation}
The drift $v_{\rm rad}$ of the logarithmic radius and the angular drift $v_{\rm ang}$ are the real and imaginary parts of $(1+w)/(1-w)$ at $w=re^{i\phi}$. Their expansions and that of the derivative multiplier are
\begin{equation}
 \begin{split}
 v_{\rm rad}&=1+\sum_{n\ge1}r^n(e^{in\phi}+e^{-in\phi}),\\
 v_{\rm ang}&=-i\sum_{n\ge1}r^n(e^{in\phi}-e^{-in\phi}),\\
 J&=1+\sum_{n\ge1}(n+1)r^n(e^{in\phi}+e^{-in\phi}).
 \end{split}
 \label{eq:onearc-PQJ}
\end{equation}
In the last line we compute $J\,dt=d\log|g_t'(w)|$ by differentiating the radial
Loewner vector field $w(1+w)/(1-w)$, which gives the factor $n+1$.
The central derivative is $g_t'(0)=e^t$.

To derive the interior equation from the stopped martingale identity, we test against a smooth function compactly supported in $(\log r,\phi,\theta)$. After localizing the smooth stochastic flow to this support, a change of variables moves the diffusion onto the test function. Its adjoint semigroup has derivative at time zero equal to the formal adjoint of the It\^o generator there, so the martingale identity implies the distributional equation
\begin{equation}
 \left[
 3(\partial_\theta+\partial_\phi)^2
 +\cot(\theta/2)\partial_\theta
 +v_{\rm rad} D_r+v_{\rm ang}\partial_\phi+y(1-v_{\rm rad})+xJ
 \right]S_E=0.
 \label{eq:onearc-exact-energy}
\end{equation}
Indeed, the two occurrences of $-\sqrt6\,dB_t$ in
\eqref{eq:onearc-transport} give the first term, the central field
contributes $y$, the factor $r^y$ contributes $-yv_{\rm rad}$, and the moving
density contributes $xJ$.  

The logarithmic reference must be transported at the same time.  The
convention $D_rL_r=-\kappa\Eo$ implies
\begin{equation}
 L_{e^{dt}r}
   =L_{r_t}+\kappa(v_{\rm rad}-1)\,dt\,\Eo+o(dt),
 \label{eq:onearc-running-reference}
\end{equation}
because $r_t=r(1+v_{\rm rad}\,dt)+o(dt)$.  Thus the left side of
\eqref{eq:onearc-exact-energy}, with $S_L$ in place of $S_E$, equals
$-\kappa(v_{\rm rad}-1)S_E$.

Set
\begin{equation}
 A_k=3(\partial_\theta+ik)^2
       +\cot(\theta/2)\partial_\theta,
 \qquad
 h(\theta)=\sin(\theta/4)^{1/3}.
 \label{eq:onearc-Ah}
\end{equation}
Direct differentiation gives $(A_0+x)h=0$, $h(0)=0$, and
$h(2\pi)=1$.  The scalar one-point density is $m_{\mathrm w}h$. The quantity $m_{\mathrm w}$ is finite by the one-arm bound and positive by arm extension to a full wired boundary.
This follows either from the one-point version of
\eqref{eq:onearc-exact-energy}, or from the same differential equation
and the endpoint conditions proved below.

Let $C_\circ$ and $C_{LL}$ be the leading fusion constants of $S_E$ and
$S_L$.  For the fixed scalar $a_L$ used in the completed packet, put
$b_0=C_{LL}-a_LC_\circ$ and define the centered functions
\begin{equation}
 V=S_E-C_\circ m_{\mathrm w}h,
 \qquad U=S_L-a_LS_E-b_0m_{\mathrm w}h.
 \label{eq:onearc-UV}
\end{equation}
The leading fusion estimate recalled earlier gives, for some
$\gamma>0$,
\begin{equation}
 \|U(r,\cdot,\cdot)\|_\infty+
 \|V(r,\cdot,\cdot)\|_\infty\le C_\gamma r^\gamma.
 \label{eq:onearc-leading-centering}
\end{equation}

To display every forcing term, write
\begin{equation}
 \mathcal V_r=(v_{\rm rad}-1)D_r+v_{\rm ang}\partial_\phi-y(v_{\rm rad}-1)+x(J-1).
 \label{eq:onearc-R}
\end{equation}
Equations \eqref{eq:onearc-exact-energy}--\eqref{eq:onearc-UV} give
\begin{equation}
 \begin{split}
 [D_r+3(\partial_\theta+\partial_\phi)^2
       +\cot(\theta/2)\partial_\theta+x]V
   &=-\mathcal V_r V-C_\circ m_{\mathrm w}\mathcal V_r h,\\
 [D_r+3(\partial_\theta+\partial_\phi)^2
       +\cot(\theta/2)\partial_\theta+x]U
   &=-\mathcal V_r U-b_0m_{\mathrm w}\mathcal V_r h
     -\kappa(v_{\rm rad}-1)(V+C_\circ m_{\mathrm w}h).
 \end{split}
 \label{eq:onearc-complete-equations}
\end{equation}

For any periodic function $f$, use the Fourier convention
\begin{equation}
 f_k(r,\theta)=\frac1{2\pi}\int_0^{2\pi}
                    e^{-ik\phi}f(r,\phi,\theta)\,d\phi.
 \label{eq:onearc-Fourier}
\end{equation}
Multiplication of the convergent series in \eqref{eq:onearc-PQJ}
then gives the exact identity
\begin{equation}
 (\mathcal V_r f)_k=\sum_{n\ge1}r^n
 \left\{
 [D_r-y+x(n+1)+k-n]f_{k-n}
 +[D_r-y+x(n+1)-k-n]f_{k+n}
 \right\}.
 \label{eq:onearc-Fourier-coupling}
\end{equation}
This identity shows explicitly why the scalar correction involves the
first angular modes and their radial derivatives.

\subsection{The endpoint conditions}

To choose the endpoint conditions for $A_k$, we follow the clusters as one of the boundary arcs shrinks. This distinguishes the solutions that remain bounded at a singular endpoint.

\begin{lemma}[Boundary conditions at a vanishing arc]
\label{lem:onearc-endpoints}
For fixed $0<r<1/4$, the functions $U$ and $V$ vanish as
$\theta\downarrow0$.  Their scalar Fourier modes select the regular
branch at $\theta=2\pi$.  Every nonzero Fourier mode vanishes at both
endpoints.
\end{lemma}

\begin{proof}
Keep the source neighborhoods inside $\{|z|<1/2\}$.  When the wired arc
has length $\theta$, a nonzero response to its odd mark requires a
boundary arm from this arc to a fixed macroscopic distance.  By Lemma~\ref{lem:prime-end-arms}, for each sufficiently small $\zeta>0$ this event has probability at most $C\theta^{1/3-\zeta}$. After the exploration, the local row bound controls the signed source by a constant depending on $r$. Their product tends to zero with $\theta$, which proves the assertion at the left endpoint.  

At the other endpoint, couple the boundary condition with a closed arc
of length $\delta=2\pi-\theta$ to the full wired boundary.  A change
visible from $\{|z|<1/2\}$ requires an open connection to that small
arc separated from the remaining wired boundary by two closed dual
connections.  These are three boundary arms.  This description also
covers a marked cluster losing its only wired attachment.  Hence the
half-plane three-arm estimate, with the same local row bound, yields
\begin{equation}
 \sup_\phi|f(r,\phi,2\pi-\delta)-f(r,\phi,2\pi)|
       \le C_{r,\zeta}\delta^{2-\zeta},
 \qquad f=U,V.
 \label{eq:onearc-right-boundary}
\end{equation}
Here the three-arm exponent is $2$ \cite[Theorem~3]{SmirnovWerner}.
The full wired disk is invariant under rotations about the origin.
The source at the origin and both logarithmic reference conventions
are scalar.  Consequently the full-wire response is independent of
$\phi$, proving $f_k(r,2\pi)=0$ for $k\ne0$.

\eqref{eq:onearc-right-boundary} also determines the
scalar operator domain.  At fixed $r$, the equations above and the
local source derivative bounds make $(A_0f_0)(r,\theta)$ bounded.
Since
\begin{equation}
 A_0g=3m^{-1}(mg')',\qquad
 m(\theta)=\sin(\theta/2)^{2/3},
 \label{eq:onearc-speed-weight}
\end{equation}
integration near $2\pi$ gives
$g(2\pi-\delta)-g(2\pi)=c\delta^{1/3}+O(\delta^2)$.
Taking $0<\zeta<5/3$ in \eqref{eq:onearc-right-boundary} forces
$c=0$.  Equivalently, the right endpoint flux $mg'$ is zero.
For nonzero modes the additional regular first-order terms in $A_k$
do not change its two indicial exponents, $0$ and $1/3$.
Their vanishing endpoint values therefore select the killed
realization at both ends.  The scalar realization is killed at the
left endpoint and regular at the right.
\end{proof}

\subsection{The first angular harmonics}

When the image of the averaging circle is slightly deformed, its first harmonics contribute to the angular average. We estimate how fast these harmonics decay as the circle shrinks.

\begin{lemma}[First angular modes]
\label{lem:onearc-first-modes}
For $f=U,V$, uniformly in $0\le\theta\le2\pi$,
\begin{equation}
 |f_1(r,\theta)|+|f_{-1}(r,\theta)|\le Cr^{7/10}.
 \label{eq:onearc-firstmode-bound}
\end{equation}
\end{lemma}

\begin{proof}
We first prove a semigroup estimate for the killed realization of
$A_k+x$, with $k=1$ or $-1$.  In
$L^2(m(\theta)\,d\theta)$, put $v=\theta/2$ and make the unitary
change of unknown, up to a constant factor,
\begin{equation}
 f(\theta)=e^{-ik\theta}\sin(v)^{-1/3}u(v).
 \label{eq:onearc-gauge}
\end{equation}
Direct differentiation gives
\begin{equation}
 A_k+x\ \sim\ -\frac34H_{a,b}+\frac3{16},\qquad
 H_{a,b}=-\partial_v^2+a(a-1)\csc^2v-2b\cot v,
 \quad a=\frac23,\quad b=-\frac{2ik}{3}.
 \label{eq:onearc-RosenMorse}
\end{equation}
The killed branch $f=O(\theta^{1/3})$ becomes $u=O(v^{2/3})$.
It is the Friedrichs branch of the inverse-square operator.  Its
closed sectorial form has domain $H_0^1(0,\pi)$ because the inverse-square
coefficient is $-2/9>-1/4$, and the $\cot v$ term is infinitesimally
form bounded by the Hardy inequality and Cauchy--Schwarz.
The resolvent is compact by the compact embedding
$H_0^1(0,\pi)\subset L^2(0,\pi)$.

For real parameters the Rosen--Morse eigenvalue formula is classical \cite[(34), (49)--(50)]{RosenMorse}. We use a factorization for the imaginary parameter and the boundary condition above. For $a>1/2$
define the differential expressions
\begin{equation}
 B_a=\partial_v-a\cot v+b/a,\qquad
 B_a^\sharp=-\partial_v-a\cot v+b/a.
 \label{eq:onearc-Darboux}
\end{equation}
The superscript $\sharp$ denotes this expression, not a Hilbert space
adjoint when $b$ is imaginary.  Multiplication gives
\begin{equation}
 \begin{split}
 H_{a,b}&=B_a^\sharp B_a+a^2-b^2/a^2,\\
 H_{a+1,b}&=B_aB_a^\sharp+a^2-b^2/a^2.
 \end{split}
 \label{eq:onearc-factorization}
\end{equation}
Thus $B_a$ sends an eigenfunction of $H_{a,b}$ with eigenvalue $E$
to an eigenfunction of $H_{a+1,b}$ with the same eigenvalue, unless
it annihilates it.  This statement respects the endpoint domains.
Indeed, the Friedrichs expansion at zero is
\begin{equation}
 u(v)=c\,v^a(1-bv/a+O(v^2));
 \label{eq:onearc-Frobenius}
\end{equation}
the two leading terms cancel in $B_au$, leaving $O(v^{a+1})$.
At $\pi$ the expansion has $+b(\pi-v)/a$ and gives the same
cancellation.  The exceptional kernel is the one-dimensional space
spanned by
$\sin(v)^a\exp(-bv/a)$, with eigenvalue $a^2-b^2/a^2$.

Repeated application of $B_a,B_{a+1},\ldots$ must eventually reach
such a kernel.  Otherwise the fixed eigenvalue $E$ would belong to
$H_{a+N,b}$ for every $N$.  Since $b$ is purely imaginary, the real
part of its quadratic form is that of $H_{a+N,0}$. The first line
of \eqref{eq:onearc-factorization} at $b=0$ gives
$\operatorname{Re}E\ge(a+N)^2$, a contradiction as $N\to\infty$.
Conversely, lowering the displayed ground functions by the
$B_j^\sharp$ produces a nonzero Friedrichs eigenfunction at each
level. The kernel of $B_j^\sharp$ has endpoint behavior $v^{-j}$
and contains no square-integrable function for $j>1/2$.
The operator has compact resolvent, so this exhausts its spectrum. Its eigenvalues are
\begin{equation}
 E_n=(n+a)^2-\frac{b^2}{(n+a)^2},\qquad n=0,1,2,\ldots.
 \label{eq:onearc-RM-spectrum}
\end{equation}
From \eqref{eq:onearc-RosenMorse}, the corresponding positive decay
rates of $A_k+x$ are
\begin{equation}
 \lambda_{n,k}
 =\frac34(n+2/3)^2-\frac3{16}
       +\frac{k^2}{3(n+2/3)^2}.
 \label{eq:onearc-mode-spectrum}
\end{equation}
For $|k|=1$ their minimum is $\lambda_{0,k}=43/48$. All $n\ge1$
give a larger value.  For example the first eigenfunction in the
original variable is
$\sin(\theta/2)^{1/3}e^{-ik\theta/2}$, with the displayed ground eigenvalue.

The closed sectorial form generates an analytic semigroup.  Its
compact resolvent and the preceding spectral bound imply an
$L^2$ decay estimate at every rate $\sigma<43/48$.  One may obtain
this estimate directly by moving the resolvent contour to
$\operatorname{Re}z=-\sigma$. The sectorial resolvent bound controls
the unbounded parts of that contour.  It also gives an ordinary
supremum norm estimate after a fixed positive time.  Indeed, the
analytic semigroup maps $L^2$ into the operator domain and hence
into its form domain, while
\begin{equation}
 |u(v)|\le
   \min(v,\pi-v)^{1/2}\|u'\|_{L^2}
 \quad\Longrightarrow\quad
 \|\sin(v)^{-1/3}u(v)\|_\infty\le C\|u'\|_{L^2}.
 \label{eq:onearc-smoothing}
\end{equation}
For small times, the Fourier representation of the killed joint
diffusion in \eqref{eq:onearc-transport}, with $v_{\rm rad}=1$ and $v_{\rm ang}=0$,
gives domination by the scalar killed diffusion, times $e^{xt}$.
Combining the two bounds yields
\begin{equation}
 \|e^{t(A_k+x)}\|_{\infty\to\infty}
       \le C_\sigma e^{-\sigma t},\qquad t\ge0,
       \quad k=\pm1,\quad \sigma<43/48.
 \label{eq:onearc-mode-semigroup}
\end{equation}

It remains to bound the forcing in the coupled equations.
The local row estimates and Lemma~\ref{lem:ward-regularity} give
\begin{equation}
 \|f\|_\infty+\|D_rf\|_\infty+
       \|\partial_\phi f\|_\infty\le Cr^{-x},
 \qquad f=U,V,
 \label{eq:onearc-raw}
\end{equation}
uniformly on fixed multiplicative windows in $r$.
Since $v_{\rm rad}-1,v_{\rm ang},J-1=O(r)$, every right side in
\eqref{eq:onearc-complete-equations}, including its logarithmic
term, is $O(r^{1-x})=O(r^{43/48})$ in the first modes.
Fix $r_0<1/4$.  Duhamel's formula with
$t=\log(r_0/r)$ and \eqref{eq:onearc-mode-semigroup} gives
\begin{equation}
 \|f_{\pm1}(r)\|_\infty
 \le C(r/r_0)^\sigma\|f_{\pm1}(r_0)\|_\infty
   +C\int_r^{r_0}(r/v)^\sigma v^{43/48}\,\frac{dv}{v}.
 \label{eq:onearc-mode-Duhamel}
\end{equation}
The integral is $O(r^\sigma)$ for $\sigma<43/48$.
Taking $\sigma=7/10$ proves the lemma.
\end{proof}

\subsection{Forcing of the angular average}
Although each first harmonic has zero angular average, the exploration map couples it to the opposite harmonic of its coefficients. Their products survive averaging, so we need to bound the first modes to control the error in the scalar equation.

\begin{lemma}[Error bound for the angular average]
\label{lem:onearc-forcing}
The scalar modes satisfy
\begin{equation}
 (D_r+A_0+x)V_0=F_E,\qquad
 (D_r+A_0+x)U_0=F_B,
 \qquad
 \|F_E(r)\|_\infty+\|F_B(r)\|_\infty
     \le Cr^{61/40}.
 \label{eq:onearc-scalar-forcing}
\end{equation}
\end{lemma}

\begin{proof}
On a fixed logarithmic-radius window Lemma~\ref{lem:ward-regularity} bounds $D_r^5f_{\pm1}$ by $Cr^{-x}$. We need only one radial derivative, so we interpolate with the stronger estimate \eqref{eq:onearc-firstmode-bound} for the modes themselves:
\begin{equation}
 \|D_rf_{\pm1}(r)\|_\infty
   \le C r^{(4(7/10)-x)/5}
   =Cr^{647/1200}
   \le Cr^{21/40},\qquad f=U,V.
 \label{eq:onearc-derivative-gain}
\end{equation}
This is \eqref{eq:interpolation} applied on a fixed multiplicative window.

The scalar Fourier coefficient of $\mathcal V_r h$ is zero because $h$ is
independent of $r$ and $\phi$, and $v_{\rm rad}-1,J-1$ have zero mean.
Consequently \eqref{eq:onearc-complete-equations} and
\eqref{eq:onearc-Fourier-coupling} identify the entire forcing as
\begin{equation}
 \begin{split}
 F_E&=-\sum_{n\ge1}r^n
       [D_r-y+x(n+1)-n](V_{-n}+V_n),\\
 F_B&=-\sum_{n\ge1}r^n
       [D_r-y+x(n+1)-n](U_{-n}+U_n)
       -\kappa\sum_{n\ge1}r^n(V_{-n}+V_n).
 \end{split}
 \label{eq:onearc-explicit-scalar-forcing}
\end{equation}
For $n=1$, the derivative terms are bounded by $Cr^{1+21/40}$,
and all the remaining terms by $Cr^{1+7/10}$.
For $n\ge2$, \eqref{eq:onearc-raw} and the geometric series give
a bound $Cr^{2-x}$.  Thus
\begin{equation}
 r^{1+21/40}+r^{1+7/10}+r^{2-x}
     =O(r^{61/40}),
 \label{eq:onearc-force-exponents}
\end{equation}
which proves the assertion.
\end{proof}

\subsection{Jacobi projection and the coefficient at order \texorpdfstring{$r^{3/2}$}{r to the power 3/2}}

The shifted scalar generator has the one-point profile as its zero
mode.  Centering removes that mode's limiting coefficient, and the
first nonconstant mode determines the next possible power of $r$.

\begin{lemma}[Uniform one-arc asymptotic]
\label{lem:onearc-asymptotic}
There are finite constants $a_M$ and $a_B$ such that
\begin{equation}
 \begin{split}
 V_0(r,\theta)&=a_Mr^{3/2}\phi_1(\theta)+O(r^{61/40}),\\
 U_0(r,\theta)&=a_Br^{3/2}\phi_1(\theta)+O(r^{61/40}),\\
 \phi_1(\theta)&=\sin(\theta/4)^{1/3}
                     \bigl(\cos(\theta/2)+1/6\bigr).
 \end{split}
 \label{eq:onearc-asymptotic}
\end{equation}
The error is uniform on the closed interval $0\le\theta\le2\pi$.
The constants refer to the specified field normalizations and
canonical one-arc boundary condition.
\end{lemma}

\begin{proof}
Put $t=\cos(\theta/2)$.  Differentiating
\eqref{eq:onearc-Ah} gives the ground-state transformation
\begin{equation}
 h^{-1}(A_0+x)(hu)
   =\frac34\bigl[(1-t^2)u''+(-1/3-2t)u'\bigr].
 \label{eq:onearc-Jacobi}
\end{equation}
This is the Jacobi generator with parameters
$(\alpha,\beta)=(1/6,-1/6)$. Its invariant probability measure is
\begin{equation}
 d\pi(t)=\frac3{2\pi}(1-t)^{1/6}(1+t)^{-1/6}\,dt,
       \qquad -1<t<1.
 \label{eq:onearc-Jacobi-measure}
\end{equation}
The normalization follows from
$2\Gamma(7/6)\Gamma(5/6)=2\pi/3$.
The boundary conditions in Lemma~\ref{lem:onearc-endpoints} select
the regular Jacobi realization.  In particular no independent
right-endpoint trace is added to the differential equation.

From the Jacobi differential equation and orthogonality
\cite[Tables~18.3.1 and 18.8.1]{DLMF}, the eigenvalues of the
negative generator in \eqref{eq:onearc-Jacobi} are
\begin{equation}
 \lambda_n=\frac34n(n+1),\qquad n=0,1,2,\ldots.
 \label{eq:onearc-Jacobi-spectrum}
\end{equation}
The first three eigenvalues are $0,3/2,9/2$. To project onto the ground state $1$ and the next polynomial $t+1/6$, we use their norms under the Jacobi measure. Evaluating the beta integrals for the first excited mode, we find
\begin{equation}
 \int(t+1/6)\,d\pi(t)=0,\qquad
 \int(t+1/6)^2\,d\pi(t)=\frac{35}{108}.
 \label{eq:onearc-Jacobi-firstnorm}
\end{equation}
Thus the first two spectral coefficients of a bounded function
$f(\theta)$ are
\begin{equation}
 \ell_0(f)=\int\frac{f}{h}\,d\pi,
 \qquad
 \ell_1(f)=\frac{108}{35}\int(t+1/6)\frac{f}{h}\,d\pi,
 \label{eq:onearc-projections}
\end{equation}
where $\theta=2\arccos t$ inside the integrals.
Both functionals are bounded in the ordinary supremum norm because
$d\pi/h$ is a constant multiple of
$(1+t)^{-1/6}\,dt$, which is integrable at both endpoints.
Write $P_0f=h\ell_0(f)$ and $P_1f=\phi_1\ell_1(f)$.

Let $T_s$ denote the semigroup of the scalar realization of
$A_0+x$.  The Jacobi expansion, conjugated by $h$, gives
\begin{equation}
 \|T_s-P_0-e^{-3s/2}P_1\|_{\infty\to\infty}
       \le Ce^{-9s/2},\qquad s\ge1.
 \label{eq:onearc-scalar-semigroup}
\end{equation}
To check this estimate in the stated norm, use the endpoint bound
$\|P_n^{(1/6,-1/6)}\|_\infty\le(7/6)_n/n!=O((1+n)^{1/6})$
from \cite[(18.14.1)]{DLMF}, and the squared norm
$\|P_n^{(1/6,-1/6)}\|_{L^2(\pi)}^2\asymp(1+n)^{-1}$
from \cite[Table~18.3.1]{DLMF}.  Since $d\pi/h$ is integrable,
the resulting series is bounded by
$C\sum_{n\ge2}(1+n)^{4/3}e^{-3n(n+1)s/4}$, which is at most the
right side of \eqref{eq:onearc-scalar-semigroup} for $s\ge1$.
For $0\le s\le1$ we use the maximum principle for the scalar generator, which bounds $\|T_s\|_{\infty\to\infty}$ by $e^{xs}$.

Apply the projections to
\eqref{eq:onearc-scalar-forcing}, first with $(f,F)=(V_0,F_E)$
and then with $(f,F)=(U_0,F_B)$.  The ground coefficient satisfies
$D_r\ell_0(f)=\ell_0(F)$.  By
\eqref{eq:onearc-leading-centering} its limit at zero is zero,
and hence
\begin{equation}
 \ell_0(f(r))=\int_0^r\ell_0(F(v))\,\frac{dv}{v}
                  =O(r^{61/40}).
 \label{eq:onearc-ground-removal}
\end{equation}
For the first coefficient the differential equation is
$(D_r-3/2)\ell_1(f)=\ell_1(F)$.  Since $61/40>3/2$, the forcing is integrable against $v^{-5/2}\,dv$ near zero. In particular the coefficient
\begin{equation}
 c_f=r_0^{-3/2}\ell_1(f(r_0))
       -\int_0^{r_0}v^{-5/2}\ell_1(F(v))\,dv
 \label{eq:onearc-coefficient}
\end{equation}
is finite, and integrating the differential equation from zero to $r$ yields
\begin{equation}
 \ell_1(f(r))=c_fr^{3/2}+O(r^{61/40}).
 \label{eq:onearc-first-projection-asymptotic}
\end{equation}
The coefficient in \eqref{eq:onearc-coefficient} is independent
of the chosen $r_0$ by the same differential equation.

Finally apply Duhamel's formula to
$(I-P_0-P_1)f$.  Its initial contribution is $O(r^{9/2})$,
and \eqref{eq:onearc-scalar-semigroup} bounds the forcing integral
by
\begin{equation}
 C\int_r^{r_0}(r/v)^{9/2}v^{61/40}\,\frac{dv}{v}
                 \le Cr^{61/40}.
 \label{eq:onearc-highmode-bound}
\end{equation}
The part of the integral with $r\le v\le er$ uses the short-time
bound and has the same order.  Combining
\eqref{eq:onearc-ground-removal},
\eqref{eq:onearc-first-projection-asymptotic}, and
\eqref{eq:onearc-highmode-bound} proves
\eqref{eq:onearc-asymptotic}, with $a_M=c_{V_0}$ and
$a_B=c_{U_0}$.
\end{proof}

The integral in \eqref{eq:onearc-coefficient} converges with margin $61/40-3/2=1/40$. Section~\ref{sec:obstruction} identifies which linear combination of its coefficients vanishes.

\section{Radial exploration with four boundary tips}
\label{sec:transfer}

When one of the two interfaces finishes, the remaining marks see a single open arc. Before that time we must follow both the four boundary angles and the image of the small circle around the density. Two domains with the same angles can give different circles. We keep the local conformal map to estimate this difference.

We write $\mathbb E$ for expectation, with a superscript or subscript when the exploration law is changed.

\subsection{The three boundary identifications}

After the explored exterior has been saved, call the remaining quadrilateral clean when its four alternating arcs are the whole boundary word and all exterior identifications are deferred to completion. It has two active open banks, denoted by $A$ and
$B$.  All occupations, port labels, and identifications outside this
component were recorded by the exploration.  Before imposing any additional
external identification of $A$ with $B$, an odd source has three possible nonzero states
\[
 \begin{aligned}
 U_A&=\{A\text{ odd},\ B\text{ even};\ A\ne B\},\qquad
 U_B=\{A\text{ even},\ B\text{ odd};\ A\ne B\},\\
 J&=\{A=B\text{ odd}\}.
 \end{aligned}
\]
Indeed, total parity is odd. A disappearing odd class is killed and a
disappearing even class is erased.  These are the finite-mesh parity rules
used in the density construction \cite[Section~4.2 and Lemma~4.1]{PaperII}.

For a signed row $\nu=aU_A+bU_B+cJ$, we may attach the compensating odd mark to $A$, attach it to $B$, or wire the banks together before attaching it.  If $F_A,F_B,F_J$ denote
the resulting responses, the parity rule relates them to the three partition coordinates by
\begin{equation}\label{eq:three-columns}
 F_A=a+c,\qquad F_B=b+c,\qquad F_J=a+b+c.
\end{equation}
We can therefore recover the three coordinates from the boundary experiments:
\begin{equation}\label{eq:three-inverse}
 a=F_J-F_B,\qquad b=F_J-F_A,\qquad
 c=F_A+F_B-F_J,
\end{equation}
and hence
\begin{equation}\label{eq:three-norm}
 \|\nu\|_{\mathrm{var}}
 \le 2|F_A|+2|F_B|+3|F_J|.
\end{equation}
To restore the exterior wiring we push the row forward under the map that identifies the wired blocks. This map has variation norm at most one, whatever the number of original exterior ports.  Equations \eqref{eq:three-columns}--
\eqref{eq:three-norm} are applied at a common mesh, after the genuine
four-tip reduction.

\subsection{Change of measure in a quadrilateral}

Normalize the source to $0$ and its conformal radius to $1$.  In the
balanced parametrization the four boundary marks have arguments
\[
 0,\quad Z_1,\quad \pi,\quad \pi+Z_2,
 \qquad 0<Z_1,Z_2<\pi.
\]
The opposite marks are targets. The other two are the current starts.
Radial time $t$ is chosen so that the conformal radius of the remaining
source component is $e^{-t}$, as in \cite[Section~4]{Zhan}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \draw[black!65,line width=.9pt] (0,0) circle (1.83);
  \draw[blue!60!black,line width=2.5pt] (0:1.83) arc (0:67:1.83);
  \draw[blue!60!black,line width=2.5pt] (180:1.83) arc (180:239:1.83);
  \fill[orange!16] (0,0) circle (.38);
  \draw[dashed,black!60] (0,0) circle (.38);
  \draw[black!65,line width=.85pt] (67:1.83) .. controls (.78,1.18) and (-.48,1.04) .. (-.11,.37)
       .. controls (.04,.12) and (.39,.20) .. (.57,.28)
       .. controls (1.02,.51) and (1.48,.30) .. (0:1.83);
  \draw[black!65,line width=.85pt] (239:1.83) .. controls (-.70,-1.04) and (.23,-.96) .. (.14,-.39)
       .. controls (.09,-.14) and (-.27,-.17) .. (-.50,-.27)
       .. controls (-1.05,-.56) and (-1.49,-.28) .. (180:1.83);
  \foreach \a in {0,67,180,239} \fill (\a:1.83) circle (.048);
  \fill (0,0) circle (.034);
  \node[right,inner sep=1.1pt] at (.038,-.018) {$0$};
  \node[right] at (1.86,0) {$1$};
  \node[left] at (-1.86,0) {$-1$};
  \node[above right] at (67:1.84) {$e^{iZ_1}$};
  \node[below left] at (239:1.84) {$e^{i(\pi+Z_2)}$};
  \node[blue!60!black] at (32:2.07) {$A$};
  \node[blue!60!black] at (210:2.07) {$B$};
\end{tikzpicture}
\caption{A quadrilateral with alternating boundary colors. The thick arcs are the two open banks $A,B$. The thin interior curves show one pairing in which both interfaces reach a small disk about the source. The four-arm survival exponent is $5/4$. Rescaling the density contributes $-5/48$ to the exponent of the mixed response, leaving $55/48$ in the radial recurrence of Section~\ref{sec:renewal}.}
\label{fig:fourtip}
\end{figure}

Write $Z=(Z_1,Z_2)$ for this angular state and $F$ for the inverse uniformizing map, with physical lengths divided by the current conformal radius and axes rotated so that $F(0)=0$ and $F^\prime(0)=1$. At time $t$ write $F_t$ for the updated normalized map. Let $\alpha$ be either of the two noncrossing link patterns, let
$p_\alpha(Z)$ be its probability under the percolation law, and let $G_\alpha(Z)$ be its conditional two-curve Green function, the leading coefficient of the probability that both interfaces visit a small disk about the source \cite[Theorem~1.1]{Zhan}.  At the percolation parameter,
Cardy's factor cancels the hypergeometric denominator in the conditional
Green function.  With a common positive normalization of the Green
functions, the four-tip calibration of \cite[Section~5.6, (4.13) and (5.24)]{PaperII} is therefore
\begin{equation}\label{eq:pg-common}
 p_\alpha(Z)G_\alpha(Z)=g(Z),\qquad
 g(Z)=\left[
 \sin Z_1\sin Z_2
 \cos\frac{Z_1-Z_2}{2}\right]^{1/3}.
\end{equation}
The omitted constant is common to the two patterns and cancels in every
Radon--Nikodym ratio below.  Equivalently, the full product of the six
boundary chord lengths is
$16\sin Z_1\sin Z_2\cos((Z_1-Z_2)/2)$.

Write $\tau_4$ for the first loss of the four-tip source component.  The
conditional exploration and Zhan's four-sided radial law $Q$ \cite[Sections~3.4 and~4]{Zhan} are related, up to
this time, by
\begin{equation}\label{eq:conditional-rn}
 \mathbb E_\alpha[\mathbf 1_{\{t<\tau_4\}}H]
 =e^{-yt}G_\alpha(Z)
 \mathbb E^{Q}_{Z}
 \left[\frac{H}{G_\alpha(Z_t)}\right],
 \qquad y=\frac54,
\end{equation}
for nonnegative measurable functions of the stopped exploration.  This
is the change of measure on the stopped filtration in \cite[(3.34)--(3.36) and proof of Lemma~5.4]{Zhan}. Integrable signed
functions follow by their positive and negative parts.

Write $Q_tH(Z,F)=\mathbb E^Q_{Z,F}H(Z_t,F_t)$.  Let $H$ be one integrable unconditioned remaining response, measurable from the stopped state and the completion fixed by the exploration. The unconditioned remaining response gives the same function $H$ of the stopped state for both initial link patterns.  Summing over the original link patterns gives
\begin{align}\label{eq:physical-transform}
 &\sum_\alpha p_\alpha(Z)
 \mathbb E_\alpha\left[
  \mathbf 1_{\{t<\tau_4\}}
  H(Z_t,F_t)
 \right]\notag\\
 &\hspace{15mm}=
 e^{-yt}g(Z)\,
 Q_t\left(\frac{H}{g}\right)(Z,F).
\end{align}
Here the common transformed law follows either by applying
\eqref{eq:conditional-rn} to both labelings, or by observing that the
combined transform in each case is by the same function
$p_\alpha G_\alpha=g$.  In the resulting sum of terminal factors,
\[
 \sum_\alpha\frac{1}{G_\alpha(Z_t)}
 =\frac{\sum_\alpha p_\alpha(Z_t)}{g(Z_t)}
 =\frac{1}{g(Z_t)},
\]
which proves \eqref{eq:physical-transform}.  The growth rule uses the same two starts and targets for both link patterns.

The two target images remain opposite. Their common rotation has finite variation given by the radial Loewner vector field at a target. The growth speeds are functions of $Z$ \cite[Section~4]{Zhan}. Two evolutions following the same reduced angular path therefore accumulate the same frame increment. In these coordinates the original averaging circle is carried into the disk by $F^{-1}$, defined on a fixed smaller disk by distortion. A change in $F$ changes that inverse by at most a constant times the change in $F$ in $C^1$ on a slightly larger disk. This follows from the inverse derivative formula and the uniform lower derivative bound there.

\subsection{Dependence on the initial conformal map}

Fix a disk $\{|z|<r_{\rm g}\}$ with $r_{\rm g}>0$ sufficiently small, and measure
normalized germs in $C^1$ on that disk.  All normalized univalent maps
have uniform bounds on a slightly larger fixed disk.  For two such maps
$F,\widetilde F$,
\[
 F(z)-\widetilde F(z)=O(z^2)
\]
there, with a universal constant, because their constant and linear terms
agree.  If both maps are driven for a further time $u$ by the same
angular path, the inverse Loewner map has derivative of modulus
$e^{-u}$ at the source.  Its image of the fixed smaller disk has radius
at most $Ce^{-u}$ by distortion.  Applying the preceding quadratic
estimate and then multiplying by the normalizing factor $e^u$ gives
\begin{equation}\label{eq:germ-reset}
 d(F_u,\widetilde F_u)\le Ce^{-u}d(F,\widetilde F),\qquad u\ge1.
\end{equation}
The difference has a double zero and is bounded by $C d(F,\widetilde F)|z|^2$ on a smaller disk. Applying the Cauchy estimate on a smaller protected disk controls the derivative by the same bound. On a bounded interval the inverse Loewner map is a disk self-map fixing zero. Schwarz's lemma keeps the argument in the chosen disk, and the chain rule bounds its derivative there. Thus $d(F_u,\widetilde F_u)\le C_Td(F,\widetilde F)$ after a fixed buffer of disks is chosen. These are the bounded-block and contracting estimates used below. The phase factors produced by the target frame
have modulus one and are common to the two maps.

This contraction also constructs a stationary germ over a two-sided
stationary angular path.  Start a normalized map at time $-T$ and observe
its normalized germ at time $0$.  For two choices with starting times
earlier than $-T$, their difference at time $0$ is at most $Ce^{-T}$ by
\eqref{eq:germ-reset}.  The limit is measurable, is independent of the
initial normalized map, and is invariant under time shifts.  Denote the
resulting stationary expectation of functions of $(Z,F)$ by $\Pi$.

\subsection{A weighted relaxation estimate}

For the balanced angular process, \cite[Lemma~5.1 and Corollary~5.3]{Zhan}
give the uniform relative-density estimate
\begin{equation}\label{eq:angle-relative}
 |k_t(Z,Z')-\pi(Z')|
 \le C_{t_0}e^{-11t/4}\pi(Z'),\qquad t\ge t_0>0.
\end{equation}
The density in these coordinates is
\begin{equation}\label{eq:angle-pi}
 \pi(Z_1,Z_2)=\frac1{3\pi}
 (\sin Z_1\sin Z_2)^{1/3}(\sin Z_1+\sin Z_2).
\end{equation}
Indeed, the change of variables used in that calculation is
\[
 X=\cos\frac{Z_1+Z_2}{2},\qquad
 Y=\sin\frac{Z_1-Z_2}{2},
\]
with
$1-X^2-Y^2=\sin Z_1\sin Z_2$ and Jacobian
$(\sin Z_1+\sin Z_2)/4$. Substituting these identities in
\cite[(5.12)]{Zhan} gives \eqref{eq:angle-pi}.

Define
\[
 w(Z)=1+g(Z)^{-1},
\]
and let $\mathcal B$ be the class of measurable functions for which
\begin{align}\label{eq:weighted-germ-norm}
 \|H\|_{\mathcal B}
 ={}&\sup_{Z,F}\frac{|H(Z,F)|}{w(Z)}\notag\\
 &+\sup_{Z,F\ne\widetilde F}
 \frac{|H(Z,F)-H(Z,\widetilde F)|}
 {w(Z)d(F,\widetilde F)}<\infty.
\end{align}
From
\eqref{eq:pg-common} and \eqref{eq:angle-pi},
\begin{equation}\label{eq:weight-integrable}
 \frac{\pi(Z)}{g(Z)}
 =\frac2{3\pi}
 \sin\frac{Z_1+Z_2}{2}
 \left(\cos\frac{Z_1-Z_2}{2}\right)^{2/3}.
\end{equation}
In particular, $\pi(w)<\infty$, including at the corners where the
boundary tips collide.

\begin{lemma}[Convergence of the angle and conformal map to equilibrium]
\label{lem:germ-mixing}
For $H\in\mathcal B$ and $t\ge1$,
\begin{equation}\label{eq:germ-mixing}
 \sup_{Z,F}|Q_tH(Z,F)-\Pi H|
 \le Ce^{-11t/15}\|H\|_{\mathcal B}.
\end{equation}
The same estimate holds in the weighted supremum norm
$\|H\|_{w,\infty}=\sup|H|/w$.  At time zero,
$\|H-\Pi H\|_{w,\infty}\le C\|H\|_{\mathcal B}$.
\end{lemma}

\begin{proof}
Split $t=v+u$.  By the common-part coupling of probability measures,
\eqref{eq:angle-relative} permits the angular state at time $v$ to be
coupled with its stationary law so that each failure marginal is
dominated by $Ce^{-11v/4}\pi$.  Conditional on the coupled angles, sample
the two corresponding germs according to their conditional laws.  This
preserves each joint state law.

On successful coupling, drive the two states with the same future
angular path for time $u$.  Their common angular marginal is dominated
by $\pi$ at time $v$ and remains so at time $t$.  Hence
\eqref{eq:germ-reset} and \eqref{eq:weighted-germ-norm} bound the successful
part of the difference by
\[
 C\|H\|_{\mathcal B}e^{-u}\pi(w).
\]
On failure, stationarity propagates the two bounds
$Ce^{-11v/4}\pi$ to the final time.  The absolute-value part of the norm
therefore bounds the failed part by
\[
 C\|H\|_{\mathcal B}e^{-11v/4}\pi(w).
\]

Choose $v=4t/15$ and $u=11t/15$.  The displayed bounds prove
\eqref{eq:germ-mixing} when both subintervals exceed fixed positive
constants.  The remaining bounded time interval is absorbed in $C$
using \eqref{eq:angle-relative} at a fixed positive time and the bounded
germ diameter.  Finally $w\ge1$ gives the weighted version, and
$|\Pi H|\le\|H\|_{\mathcal B}\pi(w)$ proves the assertion at time zero.
\end{proof}

\section{A radial recurrence in a quadrilateral}
\label{sec:renewal}

In this section $\Xi_r$ denotes either $M_r$ or $B_r$.  Both have
total odd parity and obey the matched dilation rule
\begin{equation}\label{eq:packet-dilation}
 \Xi_r(z)=\lambda^x \Xi_{\lambda r}(\lambda z).
\end{equation}
For $B_r$, the running reference length in $L_r$ is essential
for this identity.  In particular, no fixed-reference logarithm is
introduced during a radial rescaling.

Let $F_\beta(r;Z,F)$ be its response to one of the three completions in
\eqref{eq:three-columns}.  For a sufficiently small fixed $\rho_0$, put
\begin{equation}\label{eq:normalized-fourtip-response}
 \rho_m=\rho_0e^{-m},\qquad
 H_m(Z,F)=\frac{F_\beta(\rho_m;Z,F)}{\rho_m^s g(Z)},
 \qquad s=y-x=\frac{55}{48}.
\end{equation}
The dependence on the packet and completion is suppressed only in this
section.  All assertions apply to each of their finitely many choices.

\begin{lemma}[Exact radial block identity]
\label{lem:exact-fourtip-recurrence}
The normalized responses satisfy
\begin{equation}\label{eq:exact-fourtip-recurrence}
 H_{m+1}=Q_1H_m+e_m.
\end{equation}
Here $e_m$ is the normalized response on paths which leave the
four-tip sector during the next unit of radial time.  Moreover,
\begin{equation}\label{eq:exit-size}
 \|H_0\|_{\mathcal B}\le C,\qquad
 \|e_m\|_{\mathcal B}\le Ce^{-qm},
 \qquad q=\frac{17}{48}.
\end{equation}
If the one-arc coefficient in Lemma~\ref{lem:onearc-asymptotic} is $a_{\Xi}$,
then
\begin{equation}\label{eq:exit-expansion}
 e_m=e^{-qm}e_*+\delta_m,
 \qquad
 \|\delta_m\|_{\mathcal B}
 \le Ce^{-(q+1/40)m},
\end{equation}
where $e_*$ is independent of the initial normalized germ and is $a_{\Xi}$
times a profile depending only on the chosen completion and the fixed
starting radius $\rho_0$.
\end{lemma}

\begin{proof}
Choose $\rho_0$ so small that the source circle and its regulator disks
remain protected during one unit of radial time.  This choice is uniform because the source component has conformal radius at least $e^{-1}$
until the end of that block, and Koebe's theorem supplies a fixed
Euclidean protecting disk.  Thus the stopped exploration does not query
the local source regulators.

On a surviving path the factor $e^{-y}$ comes from \eqref{eq:physical-transform}, and rescaling the remaining domain by $e$ contributes $e^x$ by \eqref{eq:packet-dilation}.  Dividing by the normalization in
\eqref{eq:normalized-fourtip-response} leaves
\[
 e^{s+x-y}=1.
\]
Consequently the paths that survive contribute $Q_1H_m$ and those that exit contribute $e_m$. Adding the two proves \eqref{eq:exact-fourtip-recurrence}.  

At a four-tip exit time $\tau\le1$, the remaining source component has
at most two active tips.  By parity its response either vanishes or comes from one open bank carrying the odd mark. The exterior then acts by the same contraction for every local packet, since the transcript fixes its completion.  The one-arc bound of
Lemma~\ref{lem:onearc-asymptotic} and the bounded rescaling during the
block give an exit response of size $C\rho_{m+1}^{p}$, where
$p=3/2$.  After division by $\rho_{m+1}^s g(Z)$ this is bounded by
$C\rho_{m+1}^q w(Z)$.

For the germ-Lipschitz seminorm, the canonical exploration law depends
on $Z$ but not on the initial conformal map.  Apply
Lemma~\ref{lem:germ-shape} to the two resulting one-arc source curves,
using that a bounded radial block changes their germ distance by at
most a fixed factor.  Its bound is
$C\rho_{m+1}^{q+1/40}w(Z)$ after division by
$\rho_{m+1}^s g(Z)$.  This proves
the estimate for $e_m$ in \eqref{eq:exit-size}.  The fixed-radius Ward
bound of Lemma~\ref{lem:ward-regularity} proves the assertion for $H_0$.

For the leading term, write the one-arc asymptotic as
$a_{\Xi} r^p\phi_1$ plus its uniform remainder.  Its contribution at exit
time $\tau$ is
\[
 a_{\Xi}\rho_{m+1}^{p}e^{(x+p)\tau}\phi_1,
\]
using the same exterior completion.  The expectation of this
expression, divided by $\rho_{m+1}^s g(Z)$, is
$e^{-qm}e_*$.  Its angular profile and its completion depend only on the
canonical exploration, so $e_*$ is independent of $F$ and is linear in
$a_{\Xi}$.  The weighted supremum bound on $\delta_m$ follows from the one-arc remainder estimate.  The leading term has zero germ-Lipschitz
seminorm, and the preceding shape estimate gives the same rate for the
seminorm of $\delta_m$.  This proves \eqref{eq:exit-expansion}.
\end{proof}

\begin{proposition}[The stationary coefficient and first radial correction]
\label{prop:fourtip-resolvent}
There is a constant
\begin{equation}\label{eq:critical-amplitude-series}
 K_\beta=\Pi H_0+\sum_{j=0}^{\infty}\Pi e_j
\end{equation}
such that $H_n\to K_\beta$ in weighted supremum norm.  More precisely,
\begin{equation}\label{eq:resolvent-asymptotic}
 H_n=K_\beta+e^{-qn}h_*+
 O_{w,\infty}\bigl(e^{-(q+1/40)n}\bigr),
\end{equation}
where
\begin{equation}\label{eq:resolvent-series}
 h_*=e^q\sum_{k=0}^{\infty}e^{qk}(Q_1^k-\Pi)e_*
 -\frac{\Pi e_*}{1-e^{-q}}.
\end{equation}
The series converges in weighted supremum norm and depends linearly on
$e_*$.  
\end{proposition}

\begin{proof}
By \eqref{eq:exit-size} and $\pi(w)<\infty$, the scalar series in
\eqref{eq:critical-amplitude-series} converges absolutely.  Iterating
\eqref{eq:exact-fourtip-recurrence} and subtracting that series gives
\begin{align}\label{eq:centered-renewal}
 H_n-K_\beta
 ={}&(Q_1^n-\Pi)H_0
 +\sum_{j=0}^{n-1}(Q_1^{n-1-j}-\Pi)e_j
 -\sum_{j=n}^{\infty}\Pi e_j.
\end{align}
Lemma~\ref{lem:germ-mixing} applies to every positive-lag term.  For the
zero-lag term, its time-zero weighted bound applies instead.  Thus
\eqref{eq:exit-size} first gives $H_n-K_\beta=O_{w,\infty}(e^{-qn})$.

Substitute \eqref{eq:exit-expansion} into
\eqref{eq:centered-renewal}.  Multiplying the leading convolution by
$e^{qn}$ and writing $k=n-1-j$ gives
\[
 e^q\sum_{k=0}^{n-1}e^{qk}(Q_1^k-\Pi)e_*.
\]
Because $11/15>q$, the decay of $Q_1^k-\Pi$ dominates the factor $e^{qk}$, and the series converges.  The leading stationary tail is
\[
 -e^{qn}\sum_{j=n}^{\infty}e^{-qj}\Pi e_*
 =-\frac{\Pi e_*}{1-e^{-q}}.
\]
These two expressions give \eqref{eq:resolvent-series}.

The remaining convolution is bounded, before normalization, by
\[
 C\sum_{j=0}^{n-1}
 e^{-(11/15)(n-1-j)}e^{-(q+1/40)j}.
\]
Since
\[
 \frac{11}{15}-q=\frac{91}{240}>\frac1{40},
\]
this is at most $Ce^{-(q+1/40)n}$.  The initial-data term, the omitted
leading-series tail, and the stationary remainder tail satisfy the same
bound.  This proves \eqref{eq:resolvent-asymptotic}.
\end{proof}

Algebraically, \eqref{eq:resolvent-series} satisfies
\[
 (e^{-q}I-Q_1)h_*=e_*.
\]
Absolute convergence follows from $11/15>q$.

To pass from radii on a geometric sequence to every sufficiently small radius, let its starting radius $\rho_0$ range over one compact multiplicative interval. The preceding estimates are uniform on this interval. The leading exit coefficient in \eqref{eq:exit-expansion} is $\rho_0^q$ times a common profile, and the factor $\rho_0^q$ cancels on restoring the $r^{-p}$ normalization. To compare the critical constants for two choices of $\rho_0$, apply the exact block identity for the fractional time between the starting radii. As the common small scale tends to zero the exit contribution is $O(r^q)$, while $Q_t$ preserves constants, so the two choices have the same critical constant.

\begin{lemma}[Detection of the leading coefficient in a quadrilateral]
\label{lem:fixed-test-cancellation}
Fix one of the three boundary completions and a nondegenerate balanced
quad.  If its response satisfies
\[
 F_\beta(r;Z,F)=o(r^s),
\]
then $K_\beta=0$.  In particular, a finite $r^{-p}$ limit for that
fixed response implies this cancellation.  If only a linear combination
of the boundary completions is accessible to the test, the conclusion
holds only for the corresponding linear combination of their amplitudes.
\end{lemma}

\begin{proof}
Restoring the normalization in
\eqref{eq:resolvent-asymptotic} gives
$r^{-s}F_\beta(r;Z,F)\to g(Z)K_\beta$.  In the interior angular
state space $g(Z)>0$, and $p>s$.  This proves all assertions by
linearity.  To use a distributional test with a moving center, one also needs positivity on a set of positive area. Proposition~\ref{prop:critical-cancellation} supplies that step.
\end{proof}

\section{Expansion on an arbitrary observation circle}
\label{sec:completion}

We now put back the parts of the exploration outside the first quadrilateral. The number of connections there is unrestricted. A long delay before the first four-tip domain appears requires six arms, whose probability controls the accumulated error.

\subsection{Balancing the four marked points}

The balanced parametrization imposes no separation hypothesis on an
initial quad.  Label its four tips cyclically by $1,2,3,4$, choose
targets $\{2,4\}$ and starts $\{1,3\}$, and grow the start in the
shorter arc between the two targets.  Both noncrossing pairings connect
each chosen start to a chosen target. Therefore this exploration need
not be conditioned on a link pattern.

Before the four-tip component is lost, write $a,b>0$ for the two angular
distances from that start to the targets, with $a+b=\Delta\le\pi$.
The radial Loewner equation gives
\begin{equation}\label{eq:balancing-startup}
 \frac{d\Delta}{dt}
 =\cot(a/2)+\cot(b/2)
 \ge2\cot(\Delta/4)\ge2.
\end{equation}
Consequently the targets become opposite or the exploration leaves the four-tip sector within time $\pi/2$.  The source conformal radius remains at
least $e^{-\pi/2}$ times its initial value.  On survival, the domain
Markov property gives the unconditioned quadrilateral law and the
balanced estimate applies.  On exit, the one-arc estimate applies.
The same norm-one completion restores all exterior labels.

The survival and exit estimates thus combine with their original probabilities, so the bounds on the response and its coefficients are uniform over the initial four-tip geometry.

\subsection{The contribution from six or more tips}

Start the protected exploration of \cite[Lemma~8.1 and Theorem~8.4]{StressPaper} at a fixed small fraction of $d$. Halve the protecting radius while more than four tips remain, continuing the stored prefixes with their original frontier labels. At each cut a prefix stops before its next query in the protected disk. Thus all decisions up to that cut are measurable outside the disk. A transcript $H$ ending at the first cut with at most four tips fixes the remaining marked domain and a linear completion $J_H$ back to the original frontier. The unexplored cells have the product law and $\|J_H\|_{1\to1}\le1$. In comparing source radii we use this same stopped experiment for every source lying inside the protected disk.

For finitely many fixed cuts, the passage to continuum local responses can be made before summing over transcripts. First keep the source regulators positive. The tip separation and compactness argument in \cite[Theorem~8.4(ii)--(iii)]{StressPaper} uses the labeled prefixes from the original frontier and their access edges at the current protecting circle. These are preserved when a frozen prefix is continued to the next cut. On a compact family of marked domains, Theorem~\ref{thm:marked} gives convergence of each partition weight uniformly. Since the number of partitions at reduction is bounded, the sum of the absolute coordinate errors tends to zero. On the complement we bound the norm by the raw source norm at the fixed radii times the probability of that complement. Compact exhaustion makes this contribution arbitrarily small, also after applying $J_H$. Finally \eqref{eq:old-row-bounds} and \eqref{log:eq:L-rate} allow the source regulators to be removed on their own cuts. All these comparisons use the same exterior completion at each mesh.

If the first reduction is at dyadic scale $t$ below the initial cut, at least six distinct interface prefixes still reach the preceding cut $2t$ from the original frontier. Their disjoint crossing segments in the buffered annulus from $O(t)$ to a fixed fraction of $d$ divide it into sectors. The bank of a segment on the inside of a sector supplies a monochromatic crossing there. Choosing one in each of six sectors gives disjoint arms, and the colors can be chosen mixed since the two banks of every interface have opposite colors. The argument uses the sampled part of the annulus, inside the prescribed frontier. The polychromatic six-arm bound \cite[Theorem~4]{SmirnovWerner}, with fixed-ratio extension \cite[Propositions~16--17]{Nolin}, gives $C_\zeta(t/d)^{35/12-\zeta}$ for the probability of this shell under the original law. The initial shell has probability at most one and $t\asymp d$. Weighting a local remainder of order $r^{p+\varepsilon}$ by the shell probability gives the bound
\begin{equation}\label{eq:global-error-shell}
 C r^{p+\varepsilon}t^{-(x+p+\varepsilon)}
 \left(\frac td\right)^{35/12-\zeta},
 \qquad \varepsilon=\frac1{40}.
\end{equation}
Configurations with at most four tips from the outset enter at scale comparable to $d$. For those that first reduce later, we sum \eqref{eq:global-error-shell} over the possible reduction scales. The sum is dominated by its largest scale because
\begin{equation}\label{eq:global-margin}
 \frac{35}{12}-x-p-\varepsilon
 =\frac{21}{16}-\frac1{40}
 =\frac{103}{80}>0.
\end{equation}
For $0<\zeta<103/80$ the resulting geometric series is bounded by
\[
 C d^{-x}(r/d)^{p+\varepsilon}.
\]

The part with at least six tips down to scale comparable to $r$ has
raw norm at most $Cr^{-x}$ and contributes at most
\[
 Cr^{-x}(r/d)^{35/12-\zeta}.
\]
After $r^{-p}$ normalization this decays with exponent
$35/12-x-p-\zeta$, which is larger than $\varepsilon$.  The tail of the
coefficient of order $p$ has the same bound, since its local norm at
scale $t$ is at most $Ct^{-(x+p)}$ and the same six-arm probability
applies.  The critical coefficient has local norm at most
$Ct^{-(x+s)}=Ct^{-5/4}$. Its tail is summable because
\[
 \frac{35}{12}-(x+s)=\frac53>0.
\]
After multiplication by $r^s$, its omitted tail is bounded by the same
unresolved six-tip contribution. In both tail estimates the sum over $t\lesssim r$ is geometric. We use the same estimates below for differences of rows on the original frontier.

\begin{proposition}[Completed two-term expansion]
\label{prop:completed-two-term}
For each packet $\Xi_r\in\{M_r,B_r\}$, define the two-scale rows at a
common mesh and cut by
\begin{equation}\label{eq:two-scale-coefficients}
 \begin{split}
 C_{\Xi,r}&=\frac{\Xi_r-2^p\Xi_{r/2}}
 {r^s(1-2^{p-s})},\\
 D_{\Xi,r}&=\frac{\Xi_r-2^s\Xi_{r/2}}
 {r^p(1-2^{s-p})}.
 \end{split}
\end{equation}
They have limits $C_{\Xi},D_{\Xi}$ in the completed-record norm, and
\begin{equation}\label{eq:completed-two-term}
 \left\|\Xi_r-r^s C_{\Xi}-r^p D_{\Xi}\right\|_{d,*}
 \le C d^{-x}(r/d)^{p+1/40}.
\end{equation}
Their norms satisfy
\[
 \|C_{\Xi}\|_{d,*}\le Cd^{-(x+s)},\qquad
 \|D_{\Xi}\|_{d,*}\le Cd^{-(x+p)}.
\]
The row $C_{\Xi}$ is obtained by completing the stationary amplitudes
$K_{\Xi,\beta}$.  In particular, if
\begin{equation}\label{eq:packet-critical-condition}
 K_{\Xi,A}=K_{\Xi,B}=K_{\Xi,J}=0,
\end{equation}
then $C_{\Xi}=0$ and $r^{-p}\Xi_r\to D_{\Xi}$ in the original completed-record
norm.  Condition \eqref{eq:packet-critical-condition} is separate for
$\Xi=M$ and for $\Xi=B$.
\end{proposition}

\begin{proof}
Fix $1/2\le b\le1$ and run one exploration for the four radii $r,r/2,br,br/2$. Stop at the last protecting cut $t\asymp A r$ if no reduction has occurred, where the fixed $A$ is large enough to keep all four source neighborhoods protected. For a resolved history $H$ at scale $t$, consider the local continuum row $F_H(u)$ at radius $u$ in a limiting marked domain of that history. Its coordinates are indexed by the same arc partitions as at finite mesh. On each compact family the preceding convergence permits this substitution simultaneously at the four fixed radii, with an error tending to zero before the radii are sent to zero. After rescaling by $t$, the one-arc expansion of Lemma~\ref{lem:onearc-asymptotic} or the quadrilateral expansion \eqref{eq:resolvent-asymptotic} gives
\[
 F_H(u)=u^s A_H+u^p B_H+R_H(u),\qquad
 \|R_H(u)\|_{\var}\le C t^{-x}(u/t)^{p+\varepsilon}.
\]
Here $\|A_H\|_{\var}\le Ct^{-x-s}$ and $\|B_H\|_{\var}\le Ct^{-x-p}$. In the four-tip case these are first estimates for the three responses $F_A,F_B,F_J$. Equation~\eqref{eq:three-inverse} recovers their row with norm bounded by \eqref{eq:three-norm}. The balancing step has bounded radial duration and uses the same stopped domain for all $u$. The fractional-time argument after \eqref{eq:resolvent-asymptotic} makes the two coefficients independent of the choice of starting radius. Thus each of the four expansions uses the same $A_H,B_H$ and the same $J_H$. A one-arc reduction has $A_H=0$, including the limiting boundary conditions of Lemma~\ref{lem:onearc-asymptotic}.

For $v=r,br$, apply \eqref{eq:two-scale-coefficients} to $F_H$ before restoring the exterior. The resulting local rows are exactly
\[
 \begin{aligned}
 C_H(v)&=A_H+
  \frac{R_H(v)-2^pR_H(v/2)}{v^s(1-2^{p-s})},\\
 D_H(v)&=B_H+
  \frac{R_H(v)-2^sR_H(v/2)}{v^p(1-2^{s-p})}.
 \end{aligned}
\]
Since $p-s=q>0$, the denominators have nonzero constant factors. Subtraction at $r$ and $br$ now gives, after applying $J_H$,
\[
 \begin{aligned}
 \|J_H(C_H(r)-C_H(br))\|_{\var}&\le C r^{q+\varepsilon}t^{-(x+p+\varepsilon)},\\
 \|J_H(D_H(r)-D_H(br))\|_{\var}&\le C r^{\varepsilon}t^{-(x+p+\varepsilon)} .
 \end{aligned}
\]
With $\alpha=35/12-\zeta>x+p+\varepsilon$, the sum of the common shell factors is bounded by
\[
 \sum_{t} (t/d)^\alpha t^{-(x+p+\varepsilon)}
 \le \frac{C d^{-(x+p+\varepsilon)}}{1-2^{-(\alpha-x-p-\varepsilon)}} .
\]
On the unresolved event all four raw norms are $O(r^{-x})$. Its probability is $O((r/d)^\alpha)$, so the two normalized differences cost at most $C r^{-x-s}(r/d)^\alpha$ and $C r^{-x-p}(r/d)^\alpha$. The same strict inequality on $\alpha$ bounds these by the resolved sums. The constants are uniform in $b$ and in the exterior test. Summing the comparable-scale bounds along a dyadic chain gives geometric series of ratios $2^{-(q+\varepsilon)}$ and $2^{-\varepsilon}$. A last step with $1/2\le b\le1$ covers arbitrary radii in the protected range. Hence
\begin{equation}\label{eq:coefficient-cauchy}
 \begin{split}
 \|C_{\Xi,r}-C_{\Xi,r'}\|_{d,*}
 &\le Cd^{-(x+s)}
 \bigl[(r/d)^{q+\varepsilon}+(r'/d)^{q+\varepsilon}\bigr],\\
 \|D_{\Xi,r}-D_{\Xi,r'}\|_{d,*}
 &\le Cd^{-(x+p)}
 \bigl[(r/d)^{\varepsilon}+(r'/d)^{\varepsilon}\bigr].
 \end{split}
\end{equation}
For each pair of fixed radii all preceding comparisons involved only finitely many cuts, so the compact exhaustion above applies before taking the mesh upper limit. Completeness now gives $C_\Xi,D_\Xi$. For their norm bounds, the resolved leading rows have shell sums bounded by $C\sum_t(t/d)^\alpha t^{-(x+s)}$ and $C\sum_t(t/d)^\alpha t^{-(x+p)}$, respectively. These are bounded by $C d^{-(x+s)}$ and $C d^{-(x+p)}$. The normalized remainders and the unresolved contribution tend to zero.

The definitions have the exact algebraic identity
\[
 \Xi_r=r^s C_{\Xi,r}+r^pD_{\Xi,r}.
\]
Letting $r'\downarrow0$ in \eqref{eq:coefficient-cauchy} and using
$s+q=p$ now proves \eqref{eq:completed-two-term}.  If
\eqref{eq:packet-critical-condition} holds, every local critical
coefficient is zero. Its absolutely summable completed contribution
and hence $C_{\Xi}$ are zero.
\end{proof}

Under \eqref{eq:packet-critical-condition}, two radii $r,r'$ satisfy
\begin{equation}\label{eq:global-cauchy}
 \left\|r^{-p}\Xi_r-r'^{-p}\Xi_{r'}\right\|_{d,*}
 \le Cd^{-(x+p)}
 \left[(r/d)^{\varepsilon}+(r'/d)^{\varepsilon}\right].
\end{equation}

\subsection{A single coefficient direction}

The one-arc eigenspace at $p=3/2$ is one-dimensional.  Write the two
one-arc coefficients as $a_M\phi_1$ for $M_r$ and $a_B\phi_1$ for
$B_r$.  The exit operation in
Lemma~\ref{lem:exact-fourtip-recurrence} is linear and independent of
the source packet.  Hence their leading forcing terms are
$a_M$ and $a_B$ times the same completion-dependent profile.

By \eqref{eq:resolvent-series}, the resulting four-tip coefficients
have the same proportionality, and the completed exploration preserves
it.  The initial-data term supplies no further coefficient at this
order, because $11/15>17/48$.  Therefore the coefficients $D_M,D_B$
in \eqref{eq:completed-two-term} lie in a common one-dimensional
direction, whether or not their critical coefficients vanish.

Proposition~\ref{prop:critical-cancellation}, proved below, establishes
\eqref{eq:packet-critical-condition} for $M$.  It follows that
$C_M=0$ and that the strong limit $D_M$ of $r^{-p}M_r$ agrees with the
weak insertion $\Psi$ on the separated tests of Paper~II, since both use the same extraction.  Its known
nonzero correlation implies $a_M\ne0$, since $a_M=0$ would force
$D_M=0$ by the resolvent construction.  Consequently
\begin{equation}\label{eq:subleading-proportionality}
 D_B=\frac{a_B}{a_M}\Psi.
\end{equation}
We determine the scalar $a_B/a_M$ in Section~\ref{sec:obstruction}. The term of order $r^s$ has its own coefficient $C_B$.

\section{Cancellation for the scalar field}
\label{sec:critical-M}

Three boundary experiments distinguish the three coordinates of the stationary coefficient for $\Eo$. We apply the scalar null identity to each experiment to show that all three coordinates vanish.

\begin{lemma}[Weak null fusion in a fixed quadrilateral]
\label{lem:fixedquad-weak-fusion}
Fix a simply connected domain with four distinct alternating boundary
tips, and one of the boundary completions $C_A,C_B,C_J$ of
\eqref{eq:three-columns}.  On a compact source set in its interior,
\begin{equation}\label{eq:fixedquad-weak-fusion}
 \langle M_r(z)C_\beta\rangle=O_{\mathcal D'}(r^{3/2}),
 \qquad \beta\in\{A,B,J\}.
\end{equation}
The distributional tests act on $z$.  The domain, its tips, and the
exterior completion remain fixed when these derivatives are taken.
\end{lemma}

\begin{proof}
First keep the two insertion coordinates separated and hold the density
coordinate fixed during scalar localization.  The
localization proof of the scalar null identity in
\cite[Propositions~8.2--8.3 and Theorem~9.1]{PaperII} applies with this boundary completion.
Indeed, on a fixed protected source patch its transcript is independent
of the scalar coordinate.  On a transcript with at most six active tips,
the conditional null identity is an identity for the entire finite
boundary-partition response.  Each of $C_A,C_B,C_J$ is a deterministic
linear completion of norm at most one, so it preserves that identity.
The remaining transcripts have at least eight alternating arms.  The
same source and stress-row bounds as in that proof give the tested
remainder
\[
 C_\zeta R^{21/4-\zeta}R^{-5/4-2}
 =C_\zeta R^{2-\zeta}.
\]
We first complete the density through its own fixed cut, so the eight-arm probability is evaluated under the original annular filling law. After integration by parts, all derivatives act on the compact source test. We may therefore send $R$ to zero in the displayed bound and obtain both null equations for this boundary experiment.

Write $w=z+s$ for the density coordinate.  It remains to use
these equations as $s\to0$.  Work on a smaller
source patch and choose a fixed contour $\Gamma$ enclosing the whole
pair.  Set
\[
 H(z,s)=\langle\Eo(z)\Phi(z+s)C_\beta\rangle,
 \qquad P(z,s)=|s|^yH(z,s),
 \qquad C(z)=C_\circ\langle\Phi(z)C_\beta\rangle,
\]
and let $P_n$ be the $n$th angular coefficient of $P$.  For a local
expression $F$, write
\[
 \mathcal JF(z)=\frac1{2\pi i}\oint_\Gamma
                 \frac{T(w)F(z)}{w-z}\,dw,
 \qquad \mathcal A=4\partial_z^2-6\mathcal J.
\]
The finite-tip Ward identity proved in
Lemma~\ref{lem:ward-regularity} permits the contour surrounding the
scalar to be enlarged to $\Gamma$.  The residue at the density is
$-h_\Phi H/s^2+(\partial_sH)/s$.  Thus the scalar null equation becomes
\begin{equation}\label{eq:quad-local-null}
 -\frac23(\partial_z-\partial_s)^2H
 +\frac{h_\Phi}{s^2}H-\frac1s\partial_sH+\mathcal JH=0,
\end{equation}
and likewise in the conjugate variables.

By the leading completed-row estimate \eqref{eq:leading-E},
$P_0-C=O_{\mathcal D'}(r^\gamma)$ and
$P_n=O_{\mathcal D'}(r^\gamma)$ for $n\ne0$.  The same bounds hold
after adding the separated stress on $\Gamma$, by bounded row gluing.
In particular, $\mathcal AP_n=O_{\mathcal D'}(r^\gamma)$ for
$n\ne0$, with a fixed larger source-test seminorm.  Each nonzero
Fourier packet is kept as the angular integral of $P-C$ before taking
its norm.  This is precisely the grouping used in the local contour
construction of \cite[Theorem~4.11 and Sections~13.6--13.7]{PaperII}.

Put $T_r=r\partial_r$ and $p=3/2$.
Substitution in \eqref{eq:quad-local-null} gives
\begin{align}
 (T_r+n)(T_r+n-p)P_n
 &=-r(9-4n-4T_r)\partial_zP_{n-1}
   -r^2\mathcal AP_{n-2},\label{eq:quad-mode-hol}\\
 (T_r-n)(T_r-n-p)P_n
 &=-r(9+4n-4T_r)\partial_{\bar z}P_{n+1}
   -r^2\overline{\mathcal A}P_{n+2}.
 \label{eq:quad-mode-antihol}
\end{align}
These are the Euler equations of \cite[Section~12, (12.5)--(12.11)]{PaperII}, now
with the fixed contour replacing its exterior Ward operator.  For
$P_1$, equation \eqref{eq:quad-mode-antihol} has roots $1,5/2$
and a right side of the form $T_rf+g$, where
$f,g=O_{\mathcal D'}(r^{1+\gamma})$.  Integration in $\log r$
therefore gives
$P_1=a_1r+O_{\mathcal D'}(r^{1+\gamma})$, with the same statement
for $T_rP_1$.  Substitution in \eqref{eq:quad-mode-hol} identifies
$a_1=-5\partial_zC$.  Conjugating the same calculation, we find
\[
 P_{-1}=-5r\partial_{\bar z}C
          +O_{\mathcal D'}(r^{1+\gamma}),\qquad
 T_rP_{-1}=-5r\partial_{\bar z}C
          +O_{\mathcal D'}(r^{1+\gamma}).
\]
We compare these coefficients against a smooth test on a fixed logarithmic-radius window, transferring radial derivatives to that test. Substituting the first modes into \eqref{eq:quad-mode-hol} at $n=0$, we find
\[
 T_r(T_r-p)P_0
   =25r^2\partial_z\partial_{\bar z}C
      +O_{\mathcal D'}(r^{2+\gamma}).
\]
The two homogeneous powers are $1$ and $r^p$.  The leading fusion
fixes the constant term as $C$, and the particular solution is
$O_{\mathcal D'}(r^2)$.  Consequently $P_0-C$ is
$O_{\mathcal D'}(r^p)$, proving \eqref{eq:fixedquad-weak-fusion}.
All cutoff limits have been taken at fixed $s$ before this final
collision limit.
\end{proof}

\begin{proposition}[Cancellation of the three $M$ amplitudes]
\label{prop:critical-cancellation}
For the angular average $M$ associated with $\Eo$, the constants in
\eqref{eq:critical-amplitude-series} satisfy
\begin{equation}\label{eq:M-critical-zero}
 K_A^M=K_B^M=K_J^M=0.
\end{equation}

\end{proposition}

\begin{proof}
Fix a nondegenerate quadrilateral as in
Lemma~\ref{lem:fixedquad-weak-fusion}.  The first term of
Proposition~\ref{prop:fourtip-resolvent}, transported to a variable
source point in a compact interior set, is
\begin{equation}\label{eq:M-critical-test}
 r^{-s}\langle M_r(z)C_\beta\rangle
 \longrightarrow K_\beta^M\,\mathcal G_D(z),
 \qquad s=y-x=\frac{55}{48}.
\end{equation}
To justify this statement also for a moving source, first divide lengths by $d_z=\crad_D(z)$. Let $\sigma$ be the balancing time of \eqref{eq:balancing-startup} and let $S$ be survival to that time. Conditional on $S$, the four labels survive in their cyclic order. On exit before balancing the response is $O(r^p)$ by the one-arc estimate. The Markov decomposition thus gives
\[
 \mathcal G_D(z)=d_z^{-y}\,\mathbb E_z[
                  \mathbf1_S e^{y\sigma}g(Z_\sigma)].
\]
The formula includes $\sigma=0$ for a balanced configuration. The error after division by $r^s$ is locally uniform since $\sigma\le\pi/2$ and $g\,w=1+g$ is bounded. Take a disk quadrilateral whose four separated angles are balanced at its center. On a small neighborhood of the center the balancing time on survival is at most the initial deviation from opposition divided by two, by \eqref{eq:balancing-startup}. There is positive probability that the driver stays in a small angular interval up to that time. Before a collision its law is locally absolutely continuous with respect to Brownian driving (ordinary radial driving here), and on this event all four angles stay separated by continuity of the Loewner flow. Hence the displayed integrand is positive on an event of positive probability throughout that neighborhood. Local boundedness and this positivity suffice for distributional testing.

Since $p>s$, equation \eqref{eq:fixedquad-weak-fusion} says that
the left side tends to zero as a source distribution.  Pair with a
nonnegative, nonzero smooth test supported in that compact set.
The integral of $\mathcal G_D$ is positive, so $K_\beta^M=0$.
Apply this argument separately to the three fixed completions.

\end{proof}

The proof uses the null equation at the scalar being fused with the
density.  A null equation at a different, separated $\Eo$ insertion
does not reproduce it for $L_r\Phi$.  Thus
\eqref{eq:M-critical-zero} supplies no cancellation of $K_\beta^B$.

\section{The subleading field and the stationary logarithmic coefficient}
\label{sec:obstruction}

Tests at two different radii distinguish the two powers of $r$. To identify the coefficient at order $r^{3/2}$ we also need a distant field with a nonzero pairing. The field $\Psi$ itself supplies that test.

\subsection{Identification of the two coefficients}

Proposition~\ref{prop:completed-two-term} constructs two terms in the
original norm for each packet.  Write them as
\begin{equation}\label{eq:two-term-identification-start}
 \Xi_r=r^sC_{\Xi}+r^pD_{\Xi}
          +O_{d,*}\bigl(d^{-x}(r/d)^{p+1/40}\bigr),
 \qquad s=\frac{55}{48},\quad p=\frac32,
\end{equation}
with the dimensional factors for each coefficient understood as in
that proposition.  For $M$, Proposition~\ref{prop:critical-cancellation} eliminates the first coefficient, so $r^{-p}M_r$ converges in norm to $D_M$. Its pairings with the separated fields of Paper~II converge to the corresponding pairings of $\Psi$, since Paper~II defines $\Psi$ by this same limit. We therefore write $\Psi$ for $D_M$ on the complete record.

The series \eqref{eq:resolvent-series} depends linearly on the one-arc exit coefficient. Returning to the observation circle preserves that linearity, so all the $D_{\Xi}$ lie in the same one-dimensional subspace. We know one nonzero element of it, namely $D_M=\Psi$, whose two-point function is \eqref{eq:psi-two-point}. We can therefore write $D_B=c\Psi$ for some scalar $c$.

Pair \eqref{eq:two-term-identification-start} for $B$ with a
fixed separated $\Psi$.  This is an admissible bounded completion
by the strong $M$ construction just obtained.  Dividing first by
$r^s$ and using \eqref{eq:B-Psi-detector} gives
\[
 \langle C_B(z)\Psi(v)\rangle=0.
\]
Once this pairing vanishes, division by $r^p$ shows that $\langle D_B(z)\Psi(v)\rangle=0$ as well. This pairing equals $c\langle\Psi(z)\Psi(v)\rangle$, so \eqref{eq:psi-two-point} forces $c=0$. Since $a_M\ne0$, relation \eqref{eq:subleading-proportionality} also forces $a_B=0$ in the one-arc projection.  

\begin{theorem}[Mixed fusion in the complete-record norm]
\label{thm:identified-two-term}
The centered angular average $M_r$ for $\Eo$ satisfies
\begin{equation}\label{eq:strong-M-identified}
 \|M_r-r^p\Psi\|_{d,*}
      \le Cd^{-x}(r/d)^{p+1/40}.
\end{equation}
For the logarithmic field of Theorem~\ref{log:construction}, there is a scalar odd coefficient
$\Omega=C_B$ of scaling dimension $x+s=y=5/4$ such that
\begin{align}
 \|B_r-r^s\Omega\|_{d,*}
    &\le Cd^{-x}(r/d)^{p+1/40},\label{eq:strong-B-with-Omega}\\
 \|N_r-r^s\Omega-a_Lr^p\Psi\|_{d,*}
    &\le Cd^{-x}(r/d)^{p+1/40}.
 \label{eq:strong-N-with-Omega}
\end{align}
The scaling dimension refers to the dilation rule for this
coefficient.  Its norm at cut $d$ is bounded by $Cd^{-5/4}$, by Proposition~\ref{prop:completed-two-term}.  In particular, the full-record estimate
with $B_r=O(r^{p+1/40})$ holds exactly when $\Omega=0$.
\end{theorem}

\begin{proof}
The preceding comparisons identify both coefficients in
\eqref{eq:two-term-identification-start}.  
By the dilation rule \eqref{eq:packet-dilation} the first coefficient has degree $x+s=y$, and substituting $N=B+a_LM$ proves \eqref{eq:strong-N-with-Omega}. To see uniqueness, subtract two proposed expansions and divide their difference by $r^s$. The term of order $r^p$ vanishes in the limit because $p>s$, so the first coefficients agree. Dividing the remaining difference by $r^p$ identifies the second coefficients, since the remainder divided by $r^p$ still tends to zero in the original norm.
In particular,
\begin{align}
 \|r^{-s}B_r-\Omega\|_{d,*}
 &\le Cd^{-5/4}(r/d)^{91/240},\label{eq:Omega-limit}\\
 \sup_{1/2\le b\le1}\|M_r-b^{-p}M_{br}\|_{d,*}
 &\le Cd^{-x}(r/d)^{61/40}.\label{eq:strong-M-comparable}
\end{align}
The exponent in the first bound is $61/40-s=91/240$. For the second we subtract the expansions at $r$ and $br$ after multiplying the latter by $b^{-p}$, so their $\Psi$ terms cancel.
\end{proof}

\subsection{Disjoint insertions and the stationary coefficient}
We may apply the norm estimate in several disjoint disks. At disk $i$ of radius $d_i$ put $X_i=r_i^{-3/2}M_{r_i}$. Theorem~\ref{thm:identified-two-term} gives $\|X_i-\Psi_i\|_{d_i,*}\le C d_i^{-77/48}(r_i/d_i)^{1/40}$ and $\|X_i\|_{d_i,*}+\|\Psi_i\|_{d_i,*}\le C d_i^{-77/48}$. Expand the difference of the tensor products by changing one factor at a time. After any joint completion its norm is bounded by
\[
 C_m\left(\prod_{i=1}^m d_i^{-77/48}\right)
       \sum_{i=1}^m(r_i/d_i)^{1/40}.
\]
Since the right-hand side is a sum of single-disk errors, the radii may tend to zero independently at fixed distinct centers. Pairing with separated fields recovers \cite[Theorem~4.11]{PaperII}.

The vanishing of $\langle\Omega(z)\Psi(v)\rangle$ does not determine the signed measure $\Omega$. A simple example explains the issue. On the partitions of three named sites the nonzero row
\[
 \delta_{123}-\delta_{12|3}-\delta_{13|2}-\delta_{23|1}
       +2\delta_{1|2|3}
\]
has zero mass and zero pair-sign moments. Since the independent symmetric block signs also have vanishing odd moments, every three-sign test integrates to zero against this row. Here $\delta_\pi$ denotes the unit mass on the indicated partition. For the percolation coefficient, it would suffice to exhibit fixed boundary experiments of weak order $o(r^{55/48})$ whose completion weights span the surviving stationary coordinates. Equivalently one could establish cancellation directly in the series \eqref{eq:critical-amplitude-series}.

\section{Conclusion}
Closing a disk defines the scalar field $E^\circ$. In a density collision the same field occurs because each annulus in which the two clusters can first connect contributes to its logarithmic coefficient. The annular covariance estimate establishes the strict positivity of the signed mixing coefficient in this normalization. Comparison with a pivotal site in a square gives the microscopic sign pair the positive normalization \eqref{eq:micro-k} along the full mesh sequence. The finite part $L_\ell$ carries the disk response into collisions with a third density and into the limit of two pairs shrinking at unrelated rates.

For the mixed collision, one can now distinguish the two open banks of a quadrilateral all the way back to the original observation circle. On that circle the first correction for $E^\circ$ is $r^{3/2}\Psi$ for every bounded exterior test. The corresponding logarithmic fusion has the same subleading field with the coefficient fixed by \eqref{eq:log-threepoint-Psi}. A possible additional contribution is entirely contained in the three quadrilateral amplitudes of $\Omega$ in Section~\ref{sec:obstruction}.
\appendix
\section{Use of generative AI}
The author conceived the research program before using generative AI. ChatGPT 6 (OpenAI) assisted extensively with proof strategies, mathematical arguments, calculations, and the drafting and revision of the manuscript. The author used Claude Fable 5.2 Max (Anthropic) for partial checks of selected arguments and calculations. The author takes responsibility for the manuscript.

\end{document}